\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Frobenius Compactness and Exponential Closedness for the Carlitz Exponential (Version 2)},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 2, December 23, 2026},
  hypertexnames=false
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Fbar}{\overline{\mathbb{F}}_q}
\newcommand{\Ci}{\mathbb{C}_\infty}
\newcommand{\ki}{k_\infty}
\newcommand{\kbar}{\overline{k}}
\newcommand{\pit}{\tilde{\pi}}
\newcommand{\Ga}{\mathbb{G}_a}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cM}{\mathscr{M}}
\newcommand{\Ahat}{\widehat{A}}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Div}{Div}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Trop}{Trop}
\DeclareMathOperator{\rec}{rec}
\DeclareMathOperator{\aff}{aff}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\comp}{comp}

\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\divv}{div}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Sym}{Sym}
\usepackage{mathrsfs}

\title[Frobenius compactness and exponential closedness]{Frobenius
Compactness and Exponential Closedness for the Carlitz Exponential}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{Version 2, December 23, 2026}


\begin{document}

\begin{abstract}
Let $\Fq$ be a finite field, $k=\Fq(\theta)$, let $\Ci$ be the completion
of an algebraic closure of $\Fq((1/\theta))$, and let $e_C$ be the Carlitz
exponential.  We formulate a compactness principle for equations in which a
Frobenius power dominates: an algebraic form (a valuative boundary bound
that makes a projection proper) and an analytic form (a finite free
presentation over a Tate algebra in which the equations are perturbations of
Frobenius powers).
As a test of the principle we recover, with proofs that use it at the
decisive step, Lang's theorem on torsors under smooth connected algebraic groups
over finite fields, the existence theorem of abelian class field theory for
curves over finite fields without global class field input, Hayes's explicit
class field theory for $\Fq(T)$, and the Galois action on Drinfeld--Heegner
points in the maximal-order case.  We then apply it to Zilber's
existential closedness problem for $(\Ci,e_C)$.  We prove that graph points
of $e_C$ are Zariski dense on every irreducible variety of critical
dimension whose input projection is dominant; we prove two tropical
existence theorems, one under a finite test on recession fans and one for
tropical complete intersections, together with analytic lifting at
transverse points; and, using the Schanuel-type property of the Carlitz
exponential conjectured by Denis and proved in \cite{Bak26}, we prove strong exponential closedness
for hypersurfaces over free input curves in $\Ga^n$, $n\ge2$, whose leading
output form satisfies a transversality condition, for an arbitrary-dimensional class defined by a
residual shell test, and genericity over $\kbar$ for every free variety of
critical dimension whose input projection is a curve.  Finally we prove
that existential closedness for $e_C$ implies its dense form.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

\subsection{Setting}
Let $\Fq$ be a finite field with $q$ elements and characteristic $p$, let
$A=\Fq[\theta]$, $k=\Fq(\theta)$ and $\ki=\Fq((1/\theta))$, normalize
$|\theta|=q$, and let $\Ci$ be the completion of an algebraic closure of
$\ki$.  The Carlitz exponential
\[
  e_C(z)=\sum_{h\ge0}\frac{z^{q^h}}{D_h},\qquad
  D_0=1,\quad D_h=(\theta^{q^h}-\theta)D_{h-1}^{\,q},
\]
is an entire $\Fq$-linear function on $\Ci$ with kernel $A\pit$, and
$e_C(az)=C_a(e_C(z))$ for $a\in A$, where $C_\theta(Y)=\theta Y+Y^q$ is the
Carlitz module \cite{Car35,Gos96,Tha04}.
The pair $(\Ci,e_C)$ is the function-field counterpart of
$(\mathbb C,\exp)$.

For $(\mathbb C,\exp)$, Zilber conjectured that the complex exponential field
is the unique model of size continuum of a quasiminimal theory built from
Schanuel's conjecture and an \emph{existential closedness} axiom, and he
constructed the models (pseudo-exponentiation) \cite{Zil05}.
The existential closedness axiom asks that every \emph{free} and
\emph{rotund} variety of the critical dimension meet the graph of the
exponential, and its strong form asks for an intersection point generic
over any prescribed finite set of parameters; see Kirby \cite{Kir10,Kir13}
and Bays--Kirby \cite{BK18} for the formalism.
Existence results for $\exp$ include those of Brownawell--Masser \cite{BM17},
Mantova and Zannier \cite{MZ16}, Aslanyan--Kirby--Mantova \cite{AKM23}, and
the tropical method of Gallinaro \cite{Gal23}, on which part of the present
work is modelled.
To our knowledge, existential closedness has not previously been studied for
the Carlitz exponential or for other Drinfeld exponentials.

This paper studies the same questions for $(\Ci,e_C)$.  The notions of
freeness, rotundity and genericity are recalled in
Section~\ref{sec:prelim}; in them the integers of the classical setting are
replaced by $A$, acting on inputs by multiplication and on outputs through
the Carlitz module.

\subsection{Frobenius compactness}
The common mechanism of the paper is the following.  When a Frobenius power
dominates an equation, the equation can be presented so that it is a small
perturbation of independent Frobenius powers, and existence of a solution
then follows by a compactness argument rather than by construction.  We
isolate two forms of this in Theorem~\ref{thm:FC}(a) and~(b): an algebraic form, in
which a valuative inequality of the shape $Qh\le ah+b$ with $Q>a+b$ shows
that no arc can escape to a boundary, so that a projection is proper; and
an analytic form, in which equations that are perturbations of
$z_1^{Q_1},\dots,z_n^{Q_n}$ in operator norm on a finite free module over a
Tate algebra define a finite free algebra of the predicted rank.  Part~(c)
of that theorem records a profinite form, which allows a bounded loss in a
compact dual; it is not used in this paper.

The principle is not a blanket implication from Frobenius to existence:
properness together with a degree advantage of Frobenius does not force a
fixed point (Example~\ref{ex:F3}), and the existence of a presentation of
the required kind is the substance of each application.

Before applying the principle to the exponential we test it on four
classical existence theorems over finite fields and global function fields.
We recover Lang's theorem \cite{Lan56} (Theorem~\ref{thm:lang}); the
existence theorem of abelian class field theory for curves over finite
fields, by Lang covers of generalized Jacobians, without global class field
input and without the Chebotarev density theorem
(Theorem~\ref{thm:cft}); Hayes's explicit class field theory for $\Fq(T)$
\cite{Hay74} (Theorem~\ref{thm:hayes}); and the Galois action on
Drinfeld--Heegner points in the maximal-order case
(Theorem~\ref{thm:heegner}).  These theorems are classical
\cite{Lan56,Ros54,Ser59,Hay74,Dri74};
we give their proofs because each uses the principle at its decisive
step.  In the class field theory the compactness
step is a pole budget for a symmetric transfer into a unipotent group
(Lemma~\ref{lem:pole}), which handles wild ramification.
Existence by patching, over large fields, is a central tool of inverse
Galois theory; see Fried--V\"olklein \cite{FV92} and Pop \cite{Pop96}, and
the survey of Bary-Soroker and Fehm \cite{BSF11}.  The principle used here
is of a different kind: it concerns equations dominated by Frobenius powers.

\subsection{Existential closedness}
\label{subsec:EC}
The first application uses the analytic form directly.

\begin{introthm}[Theorem~\ref{thm:dominant}]
\label{ithm:dominant}
Let $X\subseteq\Ci^{n}\times\Ci^{n}$ be an irreducible algebraic variety of
dimension $n$ whose projection to the first factor is dominant.  Then the
points $(z,e_C(z))$, $z\in\Ci^n$, that lie on $X$ are Zariski dense in $X$.
\end{introthm}

In Section~\ref{sec:trop} we develop the tropical approach.  The
tropicalization of the graph of $e_C$ is an explicit locally finite
balanced complex with infinitely many vertical edges of weights
$q^{h+1}-q^h$ (Proposition~\ref{prop:skeleton}).  We prove that its stable
intersection with the tropicalization of a variety satisfying the
coordinate rank inequalities that follow from rotundity is nonzero under a
finite test on the recession fan (Theorem~\ref{thm:tropA}), and with no
condition at infinity when the tropical variety is a stable complete
intersection (Theorem~\ref{thm:tropB}); the second proof rests on a
colourful intersection theorem for convex piecewise linear functions with
possibly infinitely many slopes (Theorem~\ref{thm:colourful}).  Transverse
tropical intersection points lift to actual graph points
(Proposition~\ref{prop:lift}), so that both theorems give existence in
general position (Corollary~\ref{cor:weak}).

The strong form needs a transcendence input.  We use the Schanuel-type
property of $e_C$ conjectured by Denis, in the form stated by Pellarin
\cite[Conjecture~2.1]{Pel17}: for all $z_1,\dots,z_r\in\Ci$,
\begin{equation}\label{eq:SP-intro}
  \trdeg_k k\bigl(z,e_C(z)\bigr)\ \ge\ \dim_k(kz_1+\dots+kz_r).
  \tag{SP}
\end{equation}
This conjecture of Denis is proved in \cite[Theorem~1]{Bak26}, which is
stated for $k$-linearly independent $z_i$; the general case reduces to that
one (see after Hypothesis~\ref{hyp:SP}).  Todorov states it as
\cite[Corollary~2]{Tod26b}.  The results below that use~\eqref{eq:SP-intro}
assume it as Hypothesis~\ref{hyp:SP}; by \cite[Theorem~1]{Bak26} and the
reduction after Hypothesis~\ref{hyp:SP}, they hold unconditionally.  For Ax--Schanuel-type statements in positive characteristic see Kowalski
\cite{Kow19,Kow24}.
For an
irreducible curve $X\subseteq\Ga^n$ we say that $X$ is \emph{free} if
$a\cdot x$ is nonconstant on $X$ for every nonzero $a\in A^n$.  For
polynomials $P_1,\dots,P_s$ in $Y=(Y_1,\dots,Y_n)$ with highest
homogeneous parts $G_1,\dots,G_s$, condition~\eqref{eq:J} of
Section~\ref{subsec:J} asks that at every common zero $b\neq0$ of the $G_i$
some $dG_i(b)$ be nonzero on the smallest $\Fq$-rational linear subspace
containing $b$.  It holds, for example, for a general homogeneous form of
degree at least $2$ and prime to $p$ (Remark~\ref{rem:J-example}).

\begin{introthm}[Theorem~\ref{thm:B}]
\label{ithm:B}
Let $n\ge2$, let $X\subseteq\Ga^n$ be a free irreducible curve over $\Ci$, and
let $V\subseteq X\times\Ga^n$ be an irreducible variety of dimension $n$,
dominant over $X$, whose generic equation $P(x,Y)=0$ over $\Ci(X)$ has
highest $Y$-form satisfying~\eqref{eq:J}.  Then $V$ contains infinitely many
points $(z,e_C(z))$.  If~\eqref{eq:SP-intro} holds, then for every finitely
generated field $F_0\subseteq\Ci$ over which $V$ is defined, $V$ contains
a point $(z,e_C(z))$ that is generic in $V$ over $F_0$.
\end{introthm}

The proof compares a lower bound $\gg R$ for the number of graph points of
input norm at most $R$, along a sequence of radii, with an upper bound
$O(R^{3/4}(2+\log R)^{B})$ for $R\ge2$ for the number of those that are not
generic.
The upper bound rests on an arithmetic estimate that does not use
\eqref{eq:SP-intro}: a vector of Carlitz combinations
$y=\sum_j C_{a_{j}}(u_j)$ of a fixed $A$-independent tuple $u$ over a
finitely generated field cannot satisfy equations with low-complexity
coefficients and leading forms satisfying~\eqref{eq:J} unless the
coefficients $a_j$ have small degree (Theorem~\ref{thm:heightA}).  It is
proved with an auxiliary Galois group attached to a moving Frobenius scale
(Section~\ref{sec:moving}).  We also prove a higher-dimensional version
under a residual shell test (Theorem~\ref{thm:C}), and genericity over
$\kbar$ for every free variety of critical dimension whose input projection
is a curve, with no condition on the leading form
(Theorem~\ref{thm:D}).  Genericity over an arbitrary countable field cannot
be asked for: the equation $e_C(z)=z$ already has only countably many
solutions (Example~\ref{ex:countable}).

The last result is a formal implication.  Say that $(\Ci,e_C)$ satisfies
existential closedness if every generic, free and rotund datum over a
finitely generated field has a graph point on its locus
(Definition~\ref{def:datum}).

\begin{introthm}[Theorem~\ref{thm:dense}]
\label{ithm:dense}
If $(\Ci,e_C)$ satisfies existential closedness, then it satisfies the dense
form: for every generic, free and rotund datum $(x,y)$ over a finitely
generated field $K_0$ and every polynomial $f$ over $K_0$ with
$f(x,y)\ne0$, there is $z$ with $(z,e_C(z))$ on the locus of $(x,y)$ over
$K_0$ and $f(z,e_C(z))\ne0$.
\end{introthm}

\subsection{Organization}
Section~\ref{sec:prelim} fixes conventions.  Section~\ref{sec:FC} proves
the compactness principle, and Sections~\ref{sec:lang}--\ref{sec:heegner}
the four calibrations.  Section~\ref{sec:dominant} proves
Theorem~\ref{ithm:dominant}, Section~\ref{sec:trop} the tropical results,
Sections~\ref{sec:moving}--\ref{sec:strong} the strong results, and
Section~\ref{sec:dense} Theorem~\ref{ithm:dense}.  Appendix~\ref{app:lf}
extends the intersection calculus of tropical cycles to the locally finite
cycles used in Section~\ref{sec:trop}.

Version~2 writes out the proofs that Version~1.1 gave in condensed form:
the invariance and closedness of condition~\eqref{eq:J}
(Section~\ref{subsec:J}), the intersection calculus for locally finite
cycles (Appendix~\ref{app:lf}), the active normals in the proof of
Theorem~\ref{thm:tropB}, the case $d>n$ of Proposition~\ref{prop:lift},
the leading coefficients in Lemma~\ref{lem:ideal-frob}, the rational points
of generalized Jacobians (Section~\ref{subsec:cft}), the extension of
automorphisms in Lemma~\ref{lem:galois}(c), and the choice of the prime in
Lemma~\ref{lem:lattice}.  The abstract of Versions~1 and~1.1 stated strong
exponential closedness for hypersurfaces over free input curves without the
condition $n\ge2$ of Theorem~\ref{thm:B}; the statement fails for $n=1$
(see the paragraph after Theorem~\ref{thm:B}), and Version~2 adds the
condition.  Lemma~\ref{lem:descend} now states the positivity of the cycle,
which its proof uses and which holds in each application.
As printed in Version~1.1, Proposition~\ref{prop:curvegrowth}(c) did not exclude constant $P$, for which it fails; Version~2 adds $P\in\mathsf L[Y]\setminus\mathsf L$, which its proof and its applications use.
Theorem~\ref{thm:FC}(b), Lemma~\ref{lem:nonperiod},
Proposition~\ref{prop:fewbad}, Theorem~\ref{thm:B}(2) and
Theorem~\ref{thm:C} now state conventions that their proofs used: the units
in Theorem~\ref{thm:FC}(b) are units of the valuation ring, and the counts
are for $R\ge2$.  The abstract now says ``smooth connected algebraic
groups'', as in Theorem~\ref{thm:lang}, and no longer lists the profinite
form of the principle, which this paper does not use.  Version~2 also writes out several shorter steps,
gives precise references and locators, and records the status of
Hypothesis~\ref{hyp:SP} (Section~\ref{sec:intro} and after the hypothesis).
Hypothesis~\ref{hyp:SP} is now cited as a theorem, \cite[Theorem~1]{Bak26};
the statements that assume it are unchanged.  The other numbered statements are
as in Version~1.1; item~\ref{C2} of Section~\ref{sec:prelim} now also
records the Galois groups at finite level.

\section{Conventions}
\label{sec:prelim}

\subsection{Notation}
Throughout, $q$ is a power of the prime $p$, $A=\Fq[\theta]$,
$k=\Fq(\theta)$, $\ki=\Fq((1/\theta))$ with $|\theta|=q$, and $\Ci$ is the
completion of an algebraic closure of $\ki$; we write $\log_q$ for the
logarithm to base $q$.  We write $e=e_C$.  For $a\in A$ the Carlitz action
$C_a$ is the $\Fq$-linear polynomial determined by $C_\theta(Y)=\theta Y+Y^q$
and $C_{ab}=C_a\circ C_b$; it has degree $q^{\deg a}$ and leading
coefficient the leading coefficient of $a$.  A field is \emph{finitely
generated} if it is finitely generated over $\Fq$.

We use the following classical facts; see \cite[\S2.2]{BP20}, and, for the
Carlitz period, \cite[(2.1)]{BP20} and the references given there
(\cite[\S3.2]{Gos96}, \cite[\S2.5]{Tha04}).
\begin{enumerate}[label=(C\arabic*),leftmargin=*]
\item\label{C1} $e$ is entire, $\Fq$-linear and surjective onto $\Ci$,
  $|D_h|=q^{hq^h}$, $e(az)=C_a(e(z))$ for $a\in A$, and $\ker e=\pit A$
  with $|\pit|=q^{q/(q-1)}$.  The map $\ki/A\to\Ci$,
  $z\mapsto e(\pit z)$, is a continuous injective homomorphism whose image is
  the closure of the Carlitz torsion.
\item\label{C2} For $a\ne0$ the torsion $C[a]$ is free of rank one over $A/a$
  and $\Gal(k(C[a])/k)\cong(A/a)^\times$ \cite[\S2.2]{BP20}; passing to the
  limit, the image of $\Gal(k^{\mathrm{sep}}/k)$ on the Carlitz torsion is
  $\Ahat^{\times}$, $\Ahat=\varprojlim A/a$.  If $F\supseteq k$ is finitely
  generated, the image of $\Gal(F^{\mathrm{sep}}/F)$ is
  $\Gal(k(C_{\mathrm{tors}})/k(C_{\mathrm{tors}})\cap F)$; the field
  $k(C_{\mathrm{tors}})\cap F$ is algebraic over $k$ and contained in $F$,
  hence finite over $k$, so the image is a closed subgroup of finite index,
  hence open.
\end{enumerate}
In~\ref{C1}, $|D_h|=q^{hq^h}$ because each of the $h$ factors
$\theta^{q^h}-\theta^{q^j}$ ($j<h$) of $D_h=\prod_{j<h}(\theta^{q^h}-
\theta^{q^j})$ (induction on $h$ from the recursion) has absolute value
$q^{q^h}$, and
$|\pit|=q^{q/(q-1)}$ follows from the product formula for $\pit$
\cite[(2.1)]{BP20}.  The map $z\mapsto e(\pit z)$ is continuous and, since
$\ker e=\pit A$, injective on $\ki/A$; as $\ki=A\oplus\theta^{-1}\Fq[[\theta^{-1}]]$,
the group $\ki/A$ is compact, so the image is closed.  The Carlitz torsion is
$e(\pit k)$, because $e(\pit a^{-1}A)\subseteq C[a]$ has $q^{\deg a}=\#C[a]$
elements, and $k/A$ is dense in $\ki/A$; hence the image is the closure of
the torsion.

For a row $a=(a_1,\dots,a_n)\in A^n$, $x\in\Ci^n$ and $y\in\Ci^n$ we write
$a\cdot x=\sum_j a_jx_j$ and $C_a(y)=\sum_jC_{a_j}(y_j)$; for an $r\times n$
matrix $M$ over $A$ we write $[M](x,y)=(Mx,C_My)$, where the rows of $C_My$
are the $C_{a}(y)$ for the rows $a$ of $M$.  Then
$e(Mz)=C_M(e(z))$ coordinatewise.

\subsection{Freeness, rotundity, genericity}
\begin{definition}\label{def:free}
Let $V\subseteq\Ga^n\times\Ga^n$ be an irreducible variety over $\Ci$, with
coordinates $(x,y)$.
\begin{enumerate}[label=(\roman*)]
\item $V$ has \emph{critical dimension} if $\dim V=n$.
\item $V$ is \emph{free} if for every nonzero $a\in A^n$ neither $a\cdot x$
  nor $C_a(y)$ is constant on $V$; it is \emph{output-free} if no $C_a(y)$,
  $a\ne0$, is constant on $V$.
\item $V$ is \emph{rotund} if $\dim\overline{[M](V)}\ge\rk M$ for every
  $n\times n$ matrix $M$ over $A$.
\item A \emph{graph point} of $V$ is a point $(z,e(z))\in V$, where $e$ is
  applied coordinatewise.
\item If $V$ is defined over a subfield $F\subseteq\Ci$, a point $P\in V$
  is \emph{generic in $V$ over $F$} if $\trdeg_FF(P)=\dim V$.
\end{enumerate}
\end{definition}

Rotundity implies the coordinate rank inequalities
$\dim\pr_{(x_i,y_i)_{i\in I}}V\ge|I|$ for $I\subseteq\{1,\dots,n\}$: take
for $M$ the diagonal projection onto the coordinates in $I$.

The natural genericity requirement is genericity over a finitely generated
field.  Genericity over an arbitrary countable field cannot hold in general.

\begin{example}\label{ex:countable}
Let $n=1$ and $V=\{(x,y):y=x\}$.  It is irreducible, of critical dimension,
free and rotund.  Its graph points are the zeros of $e(z)-z
=\sum_{h\ge1}z^{q^h}/D_h$, a nonzero entire function, which has finitely many
zeros on each closed disc; so they form a countable set $S$.  The field
$F=k(S)$ is countable, every graph point of $V$ is $F$-rational, and none is
generic in $V$ over $F$.
\end{example}

\begin{proof}
For $a\ne0$ the functions $ax$ and $C_a(y)$ are nonconstant on $V$, and
$[M](V)=\{(ax,C_a(x))\}$ is a curve for $M=(a)$, $a\ne0$.
An entire function $f=\sum_jc_jz^j\not\equiv0$ has finitely many zeros on
the disc $|z|\le r$ ($r\in|\Ci^\times|$): rescaling, take $r=1$; since
$|c_j|\to0$ there is a largest $N$ with $|c_N|=\max_j|c_j|$.  If $f(\alpha)=0$
with $|\alpha|\le1$ then $f(z)=(z-\alpha)g(z)$ with
$g=\sum_kb_kz^k$, $b_k=\sum_{j>k}c_j\alpha^{j-k-1}$; one checks
$|b_k|\le\max_j|c_j|$ for all $k$, with equality at $k=N-1$ and strict
inequality for $k\ge N$, so the index for $g$ is $N-1$.  By induction $f$
has at most $N$ zeros on the disc.  Every closed disc lies in one of radius
in $|\Ci^\times|$.
A point $(z,z)$ with $z\in F$ has transcendence degree $0<1$ over $F$.
\end{proof}

\subsection{The transversality condition}
\label{subsec:J}
Let $P_1,\dots,P_s$ be polynomials in $Y=(Y_1,\dots,Y_n)$ over a field
containing $\Fq$, with nonzero highest homogeneous parts $G_1,\dots,G_s$.
For $b\ne0$ in the algebraic closure, let $L_b$ be the smallest linear
subspace defined over $\Fq$ that contains $b$.  Consider the condition
\begin{equation}\label{eq:J}
G_1(b)=\dots=G_s(b)=0,\ b\ne0\ \Longrightarrow\
dG_i(b)|_{L_b}\ne0\ \text{for some } i.
\tag{J}
\end{equation}
It implies
\begin{equation}\label{eq:J-rational}
\{G_1=\dots=G_s=0\}\cap(\Fq^n\setminus\{0\})=\varnothing,
\end{equation}
because for $b\in\Fq^n$ the space $L_b$ is the line through $b$ and Euler's
identity gives $dG_i(b)(b)=(\deg G_i)\,G_i(b)=0$.

Condition~\eqref{eq:J} depends only on the $G_i$.  A linear subspace is
\emph{$\Fq$-rational} if it is spanned by vectors in $\Fq^n$; this notion,
and with it $L_b$, does not depend on the field in which $b$ is taken.  We
use~\eqref{eq:J} in the following equivalent form:
\begin{equation}\label{eq:J-fail}
\text{\eqref{eq:J} fails}\iff
\begin{array}{l}\text{there are an $\Fq$-rational subspace $L$ and
  $b\in L\setminus\{0\}$}\\
  \text{with $G_i(b)=0$ and $dG_i(b)|_L=0$ for all $i$.}\end{array}
\end{equation}
If~\eqref{eq:J} fails at $b$, take $L=L_b$.  Conversely, if $L$ and $b$ are
as on the right, then $L_b\subseteq L$, because $L$ is $\Fq$-rational and
contains $b$; so $dG_i(b)|_{L_b}=0$ for all $i$, and~\eqref{eq:J} fails at
$b$.

Condition~\eqref{eq:J} is preserved by the following three operations.

\emph{Translation.}  The highest homogeneous part of $P_i(Y+c)$ is $G_i$.

\emph{Extension of the field} $F\subseteq F'$ of the coefficients.  As
$\overline F\subseteq\overline{F'}$, condition~\eqref{eq:J} over $F'$
implies it over $F$.  Conversely, suppose that~\eqref{eq:J} fails over $F'$.
By~\eqref{eq:J-fail} there are an $\Fq$-rational $L$ with basis
$v_1,\dots,v_r\in\Fq^n$ and $t\in\overline{F'}{}^r\setminus\{0\}$ such that
$b=\sum_kt_kv_k$ satisfies $G_i(b)=0$ and $dG_i(b)(v_l)=0$ for all $i,l$.
Fix $k_0$ with $t_{k_0}\ne0$.  The polynomials $G_i(\sum_kT_kv_k)$,
$dG_i(\sum_kT_kv_k)(v_l)$ and $1-ST_{k_0}$ of $\overline F[T_1,\dots,T_r,S]$
have a common zero over $\overline{F'}$, so they generate a proper ideal
(an identity $1=\sum_ja_jg_j$ over $\overline F$ would persist over
$\overline{F'}$).  By the Nullstellensatz \cite[Thm.~2.11]{Mil24} they have a
common zero $(t',s')$ over $\overline F$.  Then $b'=\sum_kt'_kv_k\in
L\setminus\{0\}$, as $t'_{k_0}s'=1$, and~\eqref{eq:J-fail} shows
that~\eqref{eq:J} fails over $F$.

\emph{Raising the coefficients to a power of $p$.}  For a polynomial $G$
write $G^{(p)}$ for $G$ with every coefficient raised to the $p$-th power,
and let $\phi(b)=(b_1^p,\dots,b_n^p)$, a bijection of $\overline F{}^n$.
Then $H^{(p)}(\phi(b))=H(b)^p$ for every polynomial $H$, and
$\partial_j(G^{(p)})=(\partial_jG)^{(p)}$, since the exponents lie in
$\Fp$; hence for $v\in\Fq^n$
\[
  dG^{(p)}(\phi(b))\bigl(\phi(v)\bigr)
  =\sum_jv_j^p\,(\partial_jG)(b)^p=\bigl(dG(b)(v)\bigr)^p .
\]
Since $\phi(\sum_kt_kv_k)=\sum_kt_k^p\phi(v_k)$ and $\overline F$ is perfect,
$\phi$ maps the span of $v_1,\dots,v_r\in\Fq^n$ onto the span of
$\phi(v_1),\dots,\phi(v_r)\in\Fq^n$.  So $\phi$ and $\phi^{-1}$ permute the
$\Fq$-rational subspaces, preserving inclusions; hence $\phi(L_b)=
L_{\phi(b)}$, and $dG(b)|_{L_b}=0$ if and only if
$dG^{(p)}(\phi(b))|_{L_{\phi(b)}}=0$.  Together with $G^{(p)}(\phi(b))=
G(b)^p$, this shows that~\eqref{eq:J} holds for $G_1,\dots,G_s$ if and only
if it holds for $G_1^{(p)},\dots,G_s^{(p)}$.  Iterate for powers $p^m$.

\emph{Closedness.}  Fix the degrees $h_i$ of the $G_i$ and let
$c\in\mathbb A^M$ be the vector of their coefficients, over an
algebraically closed field.  By~\eqref{eq:J-fail}, the failure
of~\eqref{eq:J} is the finite union, over the $\Fq$-rational subspaces
$L\ne0$, each with a chosen basis $v_1,\dots,v_r\in\Fq^n$, of the images
under the projection $\mathbb A^M\times\mathbb P^{r-1}\to\mathbb A^M$ of the
closed sets $Z_L$ defined by
\[
  G_i\Bigl(\sum_kT_kv_k\Bigr)=0,\qquad
  dG_i\Bigl(\sum_kT_kv_k\Bigr)(v_l)=0\qquad(1\le i\le s,\ 1\le l\le r),
\]
equations that are polynomial in $c$ and homogeneous in $T$, of degrees
$h_i$ and $h_i-1$.  Each image is closed because $\mathbb P^{r-1}$ is
complete \cite[Def.~7.1 and Thm.~7.22]{Mil24}.  So for fixed degrees the
failure of~\eqref{eq:J} is a closed condition on the coefficients of the
$G_i$.

\begin{remark}\label{rem:J-example}
Let $h\ge2$ with $p\nmid h$.  A general homogeneous form $G$ of degree $h$
over $\Fbar$ (or over any algebraically closed field containing $\Fq$)
satisfies~\eqref{eq:J}: for each of the finitely many $\Fq$-rational
subspaces $L$, the forms whose restriction to $L$ is nonzero with smooth
projective zero locus form a nonempty open set (the restriction map on forms
is surjective and $\sum x_i^h$ is smooth since $p\nmid h$), and at a zero $b$
of such a $G$ the restriction of $dG(b)$ to $L_b$ is nonzero.  Any
polynomial $G(Y)+\sum_{|\nu|<h}a_\nu Y^\nu$ then satisfies~\eqref{eq:J}.
\end{remark}

\subsection{The Schanuel property}
\begin{hypothesis}[SP]\label{hyp:SP}
For every $r\ge1$ and all $z_1,\dots,z_r\in\Ci$,
\[
  \trdeg_kk\bigl(z_1,\dots,z_r,e(z_1),\dots,e(z_r)\bigr)\ \ge\
  \dim_k(kz_1+\dots+kz_r).
\]
\end{hypothesis}

For $k$-linearly independent $z_i$ this is \cite[Conjecture~2.1]{Pel17}; the
general case reduces to it by passing to a basis of $kz_1+\dots+kz_r$
contained in $\{z_i\}$, since for $c\in k$ the value $e(cz)$ is algebraic
over $k(e(z))$ by the Carlitz division equations and the additivity of $e$;
this is also the remark after \cite[Theorem~1]{Bak26}.
When every $e(z_i)$ is algebraic over $k$, Hypothesis~\ref{hyp:SP} holds:
the $z_i$ in a $k$-basis of $kz_1+\dots+kz_r$ are then algebraically
independent over $\kbar$ by Papanikolas's theorem on Carlitz logarithms
\cite[Theorem~1.2.6]{Pap08}, proved with the criterion of Anderson,
Brownawell and Papanikolas \cite{ABP04}.  In particular $\pit$, for which
$e(\pit)=0$, is transcendental over $k$; this is a theorem of Wade
\cite{Wad41}.  In general, Hypothesis~\ref{hyp:SP} holds by
\cite[Theorem~1]{Bak26} and the reduction at the start of this paragraph.  No result of this paper
uses Hypothesis~\ref{hyp:SP} unless its statement says so.

\section{The compactness principle}
\label{sec:FC}

\begin{theorem}[Frobenius compactness]
\label{thm:FC}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \textup{(Algebraic form.)}  Let $Y$ be an integral variety over an
  algebraically closed field of characteristic $p$, let $U$ be an open
  subvariety of a proper variety $\overline U$, and let $Z\subseteq U\times
  Y$ be closed.  Suppose that the projection $Z\to Y$ is dominant, and that
  real numbers $a,b\ge0$ and $Q>a+b$ have the following property: for every
  discrete valuation ring $R$ and every morphism $\gamma\colon\operatorname{Spec}
  R\to\overline U\times Y$ that maps the generic point into $Z$ and the
  closed point into $(\overline U\setminus U)\times Y$ there is, possibly
  after replacing $R$ by a finite extension, an integer $h\ge1$ with
  \begin{equation}\label{eq:FCA}
    Qh\le ah+b .
  \end{equation}
  Then $Z\to Y$ is proper and surjective.
\item \textup{(Analytic form.)}  Let $K$ be a complete non-archimedean field
  of characteristic $p$, let $R=K\langle z_1,\dots,z_n\rangle$, and let $B$
  be a finite free commutative $R$-algebra of nonzero rank, with the maximum
  norm in a fixed $R$-basis.  Let $Q_1,\dots,Q_n$ be powers of $p$
  \textup{(}$1$ allowed\textup{)} and let $f_1,\dots,f_n\in B$ satisfy
  \begin{equation}\label{eq:FCB}
    \|m_{f_i}-z_i^{Q_i}\,I\|<1\qquad(1\le i\le n)
  \end{equation}
  as operators on $B$, where $m_f$ is multiplication by $f$.  Then the
  homomorphism $K\langle w_1,\dots,w_n\rangle\to B$, $w_i\mapsto f_i$, makes
  $B$ a finite free $K\langle w\rangle$-module of rank
  $\rk_R(B)\prod_iQ_i$.  In particular every point of the closed unit
  polydisc has a preimage in the affinoid space of $B$ over the completion
  of an algebraic closure of $K$.  The same holds after invertible linear
  changes of the source and target coordinates over the valuation ring and
  rescaling of the equations by units of the valuation ring of $K$.
\item \textup{(Profinite form.)}  Let $H$ be a compact group, and for $i$
  in an index set $I$ let $D_i$ be a finite abelian group of exponent
  dividing $p^{n_i}$, with a homomorphism
  $\psi_i\colon D_i\to\Hom_{\mathrm{cont}}(H,\mathbb Z/p^{n_i})$.  Let
  $\mathrm{ev}_i\colon H\to D_i^\vee=\Hom(D_i,\mathbb Z/p^{n_i})$ be
  $\mathrm{ev}_i(h)(d)=\psi_i(d)(h)$.  Suppose $p^b\ker\psi_i=0$ for one
  $b\ge0$ and all $i$.  Then $\mathrm{ev}_i(H)\supseteq p^bD_i^\vee$ for
  every $i$.  Moreover, let $\chi_i\in p^bD_i^\vee$ and
  $S_i=\mathrm{ev}_i^{-1}(\chi_i)$; if for every finite $J\subseteq I$ there
  is $j\in I$ with $S_j\subseteq\bigcap_{i\in J}S_i$, then
  $\bigcap_{i\in I}S_i\neq\varnothing$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $\overline Z$ be the closure of $Z$ in $\overline U\times Y$.  Since
$Z$ is closed in $U\times Y$ we have $Z=\overline Z\cap(U\times Y)$, so $Z$
is open in $\overline Z$.  If $P\in\overline Z\setminus Z$, there is a
discrete valuation ring $R$ and a morphism $\operatorname{Spec}R\to\overline
Z$ mapping the generic point into $Z$ (to a generic point of a component of
$\overline Z$ through $P$; it lies in $Z$, which is open and dense in
$\overline Z$) and the closed point to $P$ \cite[Tag~054F]{Stacks};
its closed point lies in $(\overline U\setminus U)\times Y$.  The
hypothesis gives $h\ge1$ with $Qh\le ah+b$, so $(Q-a)h\le b<Q-a$, which is
impossible.  Hence $Z=\overline Z$ is closed in $\overline U\times Y$, and
$Z\to Y$ is proper because $\overline U$ is.  Its image is closed and, by
dominance, dense in the irreducible $Y$; so it is $Y$.

(b) The multiplication operators $m_{f_i}$ have norm at most $1$, by
\eqref{eq:FCB} and $\|z_i^{Q_i}\|=1$, so $c\mapsto c(f)$ is a well-defined
continuous homomorphism $K\langle w\rangle\to B$.  Let $e_1,\dots,e_d$ be
the chosen basis of $B$, let $\mathcal I=\{\alpha\in\mathbb Z^n:0\le
\alpha_i<Q_i\}$, and define
\[
  \Phi_f\colon\bigoplus_{\alpha\in\mathcal I,\ 1\le j\le d}K\langle w\rangle
  \longrightarrow B,\qquad
  (c_{\alpha j})\longmapsto\sum_{\alpha,j}z^\alpha c_{\alpha j}(f)\,e_j ,
\]
with the maximum norm on the source.  For $f_i=z_i^{Q_i}$ the map $\Phi_0$ is
an isometric bijection: $R=K\langle z\rangle$ is free over
$K\langle z_1^{Q_1},\dots,z_n^{Q_n}\rangle$ on the monomials $z^\alpha$,
$\alpha\in\mathcal I$, and the Gauss norm of $\sum_\alpha z^\alpha
c_\alpha(z^{Q})$ is $\max_\alpha\|c_\alpha\|$ because distinct pairs
$(\alpha,\beta)$ give distinct monomials $z^{\alpha+Q\beta}$.  Let
$\epsilon<1$ bound the left side of \eqref{eq:FCB}.  For a monomial $w^\beta$
the telescoping identity for products of commuting operators of norm at most
$1$ gives $\|m_{f^\beta}-m_{z^{Q\beta}}\|\le\epsilon$, hence
$\|m_{c(f)}-m_{c(z^Q)}\|\le\epsilon\|c\|$ for every $c\in K\langle w\rangle$,
and $\|\Phi_f-\Phi_0\|\le\epsilon$.  Therefore
$\Phi_0^{-1}\Phi_f=1+\Phi_0^{-1}(\Phi_f-\Phi_0)$ is invertible by the
Neumann series, and $\Phi_f$ is bijective.  Since
$\Phi_f(w_ic)=f_i\Phi_f(c)$, $\Phi_f$ is an isomorphism of
$K\langle w\rangle$-modules, which proves the rank formula.
For the second statement let $\mathbf C$ be the completion of an algebraic
closure of $K$.  It is algebraically closed: if $P\in\mathbf C[X]$ is monic
of degree $m\ge1$, choose monic $P_\nu\in\overline K[X]$ whose coefficients
differ from those of $P$ by at most $\delta_\nu\to0$; all roots of all
$P_\nu$ lie in a disc $|x|\le\varrho$ with $\varrho\ge1$; for a root $a_\nu$ of $P_\nu$ we have
$|P_{\nu+1}(a_\nu)|=|(P_{\nu+1}-P_\nu)(a_\nu)|\le\varrho^m\max(\delta_\nu,
\delta_{\nu+1})=:\eta_\nu$, and $P_{\nu+1}(a_\nu)$ is the product of the
$a_\nu-b$ over the roots $b$ of $P_{\nu+1}$, so some root $a_{\nu+1}$ of
$P_{\nu+1}$ has $|a_{\nu+1}-a_\nu|\le\eta_\nu^{1/m}$; the sequence $(a_\nu)$
is Cauchy and its limit is a root of $P$.  Put $R_{\mathbf C}=\mathbf
C\langle z_1,\dots,z_n\rangle$ and $B_{\mathbf C}=B\otimes_RR_{\mathbf C}$,
a commutative $R_{\mathbf C}$-algebra, free on the same basis
$e_1,\dots,e_d$.  In this basis $m_{f_i}$ and $z_i^{Q_i}I$ have the same
matrices over $R$ as before.  For the maximum norm, the operator norm of a
matrix $(a_{jl})$ over $R$, or over $R_{\mathbf C}$, is
$\max_{j,l}\|a_{jl}\|$: it is at most this by the ultrametric inequality,
and the value is attained at a basis vector; and the Gauss norm of
$R_{\mathbf C}$ restricts to that of $R$.  Hence~\eqref{eq:FCB} holds for
$B_{\mathbf C}$ over $\mathbf C$, and what was proved, applied over $\mathbf
C$, shows that $B_{\mathbf C}$ is finite free over $\mathbf C\langle
w\rangle$ of rank $\rk_R(B)\prod_iQ_i>0$.  For $c\in\mathbf C^n$ with
$\max_i|c_i|\le1$, the fibre $B_{\mathbf C}\otimes_{\mathbf C\langle
w\rangle}\mathbf C$ at $w=c$ is a $\mathbf C$-algebra of dimension
$\rk_R(B)\prod_iQ_i>0$; a maximal ideal of it has residue field finite over
$\mathbf C$, hence equal to $\mathbf C$.  The resulting $\mathbf C$-algebra
homomorphism $B_{\mathbf C}\to\mathbf C$ sends $f_i$ to $c_i$; it is a
point over $\mathbf C$ of the affinoid space of $B$ lying above $c$.  (Points
over finite extensions $K'$ of $K$ are the special case $c\in K'^n$.)  For the last
sentence, apply what was proved in the new coordinates: an invertible
linear change of coordinates over the valuation ring is an isometric
automorphism of the Tate algebra, and multiplying $f_i$ by a unit $u$ of
norm one changes $w_i\mapsto f_i$ by the automorphism $w_i\mapsto uw_i$.

(c) The map $\mathrm{ev}_i$ is a continuous homomorphism, since each
$\psi_i(d)$ is one.  Its image $I_i$ is a subgroup of $D_i^\vee$ whose
annihilator in $D_i$ is $\ker\psi_i$.  By duality of finite abelian groups
of exponent dividing $p^{n_i}$, $I_i=(\ker\psi_i)^{\perp}$.  An element
$p^b\chi$ of $p^bD_i^\vee$ satisfies $(p^b\chi)(d)=\chi(p^bd)=0$ for
$d\in\ker\psi_i$, so $p^bD_i^\vee\subseteq I_i$.  The sets $S_i$ are closed
in $H$ and nonempty by what was just shown.  Given a finite $J$, choose $j$
as in the hypothesis; then $\bigcap_{i\in J}S_i\supseteq S_j\ne\varnothing$.
The family $(S_i)$ therefore has the finite intersection property, and
compactness of $H$ gives a common point.
\end{proof}

As stated, part~(a) is the valuative criterion of properness: since $Q>a+b$, no $h\ge1$ satisfies~\eqref{eq:FCA}, so the hypothesis says that no arc of the stated kind exists. Its content lies in deriving~\eqref{eq:FCA} from the equations; in the proof of Theorem~\ref{thm:lang}, $h$ is the order of the arc along the boundary and Frobenius multiplies it by $q$. Part~(c) is not used in this paper.

When $b=0$ and the $D_i^\vee$ form an inverse system over a directed set
with $\mathrm{ev}_i$ compatible with the transition maps, the hypothesis
of~(c) holds for every compatible family $(\chi_i)$, and~(c) says that $H$
maps onto $\varprojlim_iD_i^\vee$.

The certificate in~(a) is indispensable: properness and a degree advantage
of Frobenius do not by themselves produce a fixed point.

\begin{example}\label{ex:F3}
Let $X$ be the smooth projective curve over $\mathbb F_3$ with affine model
$Y^2=-1-(X^3-X)^2$.  Then $X(\mathbb F_3)=\varnothing$.  Hence the graph of
the $3$-power Frobenius endomorphism $F$ of $X$, of degree $3$, does not meet
the diagonal, although $X$ is proper.
\end{example}

\begin{proof}
Over $\mathbb F_9$, $(X^3-X)^2=-1$ means $X^3-X=\pm i$ with $i^2=-1$; the
polynomials $X^3-X\mp i$ are separable (their derivative is $-1$) and
coprime, so the right side is squarefree of degree $6$, and $X$ is smooth of
genus $2$ with two points at infinity, which are rational exactly when the
leading coefficient $-1$ is a square in $\mathbb F_3$.  It is not.  For
$X\in\mathbb F_3$ we have $X^3=X$, so $Y^2=-1$, which has no solution in
$\mathbb F_3$.  A fixed point of $F$ is an $\mathbb F_3$-rational point.
\end{proof}

\section{Lang's theorem}
\label{sec:lang}

\begin{theorem}[Lang \cite{Lan56}]\label{thm:lang}
Let $G$ be a smooth connected algebraic group over $\Fq$ and $F$ its
$q$-power Frobenius endomorphism.  The Lang map $L\colon G\to G$,
$L(x)=x^{-1}F(x)$, is finite, \'etale and surjective.  Consequently every
$G$-torsor over $\Fq$ has an $\Fq$-rational point.
\end{theorem}

We use three standard inputs, none of which contains Lang's theorem:
(i) the Chevalley--Rosenlicht structure theorem: over the perfect field
$\Fq$, $G$ has a connected normal affine subgroup $H$, defined over $\Fq$,
with $G/H$ an abelian variety \cite[Theorem~1.1]{Con02} (see also
\cite{Che60,Ros56});
(ii) an affine algebraic group over $\Fq$ has a faithful finite-dimensional
representation over $\Fq$ \cite[Theorem~4.9, Corollary~4.10]{Mil17};
(iii) associated bundles $\overline H\times^HG$ exist: $\overline H$ is an
$H$-stable closed subscheme of $\mathbb P(W)$, $W=\End(V)\oplus\Fq$,
on which $H$ acts linearly; the locally free sheaf $W\times^HG$ on
$H\backslash G$ and its closed subscheme $\overline H\times^HG\subseteq
\mathbb P(W\times^HG)$ are obtained by fpqc descent of quasi-coherent sheaves
along the $H$-torsor $G\to H\backslash G$ \cite[Tag~023T]{Stacks}
(over an algebraically closed field see also \cite[Proposition~4]{Ser58});
no section and no rational point of a torsor is used.

\begin{proof}
\emph{The compactification.}  We construct a proper variety $\overline G$
over $\Fq$ containing $G$ as a dense open subvariety and carrying a right
action of $G$ extending right multiplication.  If $G$ is affine, embed it in
$\GL(V)$ by a faithful representation over $\Fq$ and let $\overline G$ be
its closure in $\mathbb P(\End(V)\oplus\Fq)$; right multiplication on
$\End(V)$ extends the action.  Since $\GL(V)$ is open in this projective
space and $G$ is closed in $\GL(V)$, we have $\overline G\cap\GL(V)=G$.  In
general, compactify the affine subgroup $H$ of~(i) in this way, with its
two-sided action, and put $\overline G=\overline H\times^HG$, where $H$ acts
on $\overline H\times G$ by $h\cdot(x,g)=(xh^{-1},hg)$; the right action of
$G$ is $(x,g)\cdot g'=(x,gg')$.  It is proper over the abelian variety
$H\backslash G$ with fibre $\overline H$, hence proper.  \'Etale-locally
on $H\backslash G$ the pair $(\overline G,G)$ is $(\overline H,H)$ times the
base, and $H$ is open and dense in the reduced and irreducible $\overline H$;
so $\overline G$ is a variety and $G$ is dense in it.  Everything is
defined over $\Fq$.  Let $\cI$ be the ideal sheaf of the reduced boundary
$\partial=\overline G\setminus G$.

\emph{Invariance of the boundary ideal.}  The automorphism
$\psi(x,g)=(xg,g)$ of $\overline G\times G$ maps the reduced closed
subscheme $\partial\times G$ to itself, because the action preserves $G$
and hence $\partial$.  The subscheme $\partial\times G$ is reduced since
$G$ is smooth over a perfect field, so its ideal is the pull-back of $\cI$
under either projection, and $a^*\cI=\mathrm{pr}_1^*\cI$ for the action
morphism $a$.  Consequently, for a discrete valuation ring $R$, a morphism
$x\colon\operatorname{Spec}R\to\overline G$ and $g\in G(R)$, the arcs $x$ and
$xg$ satisfy $v((xg)^*\cI)=v(x^*\cI)$, where $v$ is the valuation of $R$ and
$v(x^*\cI)$ is the least valuation of a local generator.

\emph{Frobenius multiplies the boundary order by $q$.}  Since $\overline G$
and $\partial$ are defined over $\Fq$, the ideal $\cI$ is generated locally
by functions defined over $\Fq$, and the $q$-power Frobenius $F$ of
$\overline G$, which extends that of $G$, satisfies $F^*\cI=\cI^{[q]}$.
Hence $v(F(x)^*\cI)=q\,v(x^*\cI)$.

\emph{Application of Theorem~\ref{thm:FC}(a).}  Work over $\Fbar$.  Let
$U=G$, $\overline U=\overline G$, $Y=G$ and
$Z=\{(x,g)\in G\times G:F(x)=xg\}$, which is closed in $U\times Y$; the
projection $Z\to Y$ is $x\mapsto L(x)$ read through the isomorphism
$Z\cong G$, $(x,g)\mapsto x$.  The variety $G$ is smooth and connected,
hence irreducible.  The differential of $F$ vanishes, so $dL$ is an
isomorphism at every point; thus $L$ is \'etale, hence open, and its image
is dense.  Let $\gamma=(x,g)\colon\operatorname{Spec}R\to\overline G\times G$
map the generic point into $Z$ and the closed point into
$\partial\times G$, and put $h=v(x^*\cI)$, a positive integer.  Since
$\overline G$ is separated, $F(x)=xg$ as arcs, so
$qh=v(F(x)^*\cI)=v((xg)^*\cI)=h$.  This is~\eqref{eq:FCA} with $Q=q$,
$a=1$, $b=0$, and $Q>a+b$.  By Theorem~\ref{thm:FC}(a), $L$ is proper and
surjective; being proper and quasi-finite it is finite, and it is \'etale.

\emph{Torsors.}  Let $P$ be a right $G$-torsor over $\Fq$, choose
$z\in P(\Fbar)$ and write $F(z)=zg$ with $g\in G(\Fbar)$.  Choose $y$ with
$L(y)=g$ and put $x=y^{-1}$; then $xF(x)^{-1}=y^{-1}F(y)=g$, so
$F(zx)=zgF(x)=zx$, and $zx\in P(\Fq)$.
\end{proof}

The compactification is used only for properness, and no torsor is
trivialized over $\Fq$ before the last step.  The classical proofs proceed
instead by comparing dense orbits \cite{Lan56,Ste68}.

\section{Abelian extensions of function fields}
\label{sec:cft}

\subsection{A pole budget for transfers}
\begin{lemma}[Unipotent pole budget]\label{lem:pole}
Let $C_0$ be a smooth projective curve over an algebraically closed field
$\kappa$, $U\subseteq C_0$ a nonempty open subset, and $f\colon U\to J$ a
morphism to a connected commutative affine algebraic group.  Fix a faithful
representation of $J$ and a decomposition into simultaneous generalized
weight blocks, in each of which an element $j$ acts as $\chi_\beta(j)\,
u_\beta(j)$ with $\chi_\beta$ a character and $u_\beta(j)$ upper
unitriangular; let $l$ be the largest block size.  Suppose that at each
$x\in C_0\setminus U$ every entry of every $u_\beta\circ f$ has pole order at
most $b_x$.  If $g\in\kappa(C_0)$ is nonconstant and
\begin{equation}\label{eq:pole}
  \ord_x(g-1)>(l-1)\,b_x\qquad(x\in C_0\setminus U),
\end{equation}
then the transfer $N(t)=\prod_{P\in g^{-1}(t)}f(P)^{m_P(t)}$, with
scheme-theoretic multiplicities $m_P(t)$, is constant on
$\mathbb P^1\setminus\{1\}$, and
\begin{equation}\label{eq:transfer}
  \prod_{P\in U}f(P)^{\ord_P(g)}=1
\end{equation}
in the group law of $J$.
\end{lemma}

\begin{proof}
By~\eqref{eq:pole}, $g(x)=1$ for every $x\notin U$, so the fibres of $g$
over $\mathbb P^1\setminus\{1\}$ lie in $U$.  Composing the fibre map
$\mathbb P^1\setminus\{1\}\to\Sym^d(U)$, $d=\deg g$, with the morphism
$\Sym^d(U)\to J$ induced by $f$ (which exists since $J$ is commutative)
shows that $N$ is a morphism; it needs no separability of $g$.  Each
$\chi_\beta\circ N$ is an invertible regular function on
$\mathbb P^1\setminus\{1\}\cong\mathbb A^1$, hence constant.  Fix a block
$\beta$ and consider the entries of $u_\beta(N(t))=\prod_P
u_\beta(f(P))^{m_P(t)}$ near $t=1$.  Let $v$ be a valuation on an
algebraically closed field containing $\kappa(t)$, trivial on $\kappa$, with $v(t-1)=1$.  A point
$P_t$ of the generic fibre that specializes to a missing point $x$ has
local parameter of valuation $1/\ord_x(g-1)$, so every entry of
$u_\beta(f(P_t))$ has valuation at least $-b_x/\ord_x(g-1)$; a point that
specializes into $U$ gives integral entries.  An entry of a product of upper
unitriangular $l\times l$ matrices is a sum of products of at most $l-1$
strictly upper-triangular entries, because each such entry is a strict step
in the chain of indices.  Hence each entry of $u_\beta(N(t))$ has valuation
greater than $-1$ by~\eqref{eq:pole}.  The entry is a rational function of
$t$, so its valuation is its order at $t=1$, an integer; it is therefore
regular at $t=1$.  The extended matrix has constant nonzero determinant, the
product of the constants $\chi_\beta\circ N$ raised to the block sizes, so it
lies in the general linear group of the representation, in which $J$ is
closed.  Thus $N$ extends to a morphism $\mathbb P^1\to J$, which is
constant because $J$ is affine.  Comparing $N(0)$ and $N(\infty)$
gives~\eqref{eq:transfer}.
\end{proof}

The budget involves the length $l-1$ of a unitriangular chain, not the
number of points in a fibre.

\subsection{Existence of class fields}
\label{subsec:cft}
Let $C_0$ be a smooth projective geometrically connected curve over $\Fq$
and $K_0=\Fq(C_0)$.  For an effective divisor $D$ with support $|D|$, put
$U_D=C_0\setminus|D|$ and let $P_D$ be the group of divisors $\divv(g)$ of
functions $g\in K_0^\times$ with $g\equiv1\bmod D$, that is,
$\ord_x(g-1)\ge\ord_x(D)$ for $x\in|D|$.  For a finite abelian extension
$L/K_0$ unramified over an open set $U$, $\mathrm{Frob}_L\colon\Div(U)\to
\Gal(L/K_0)$ denotes the Frobenius map.

\begin{proposition}\label{prop:modulus}
Let $L/K_0$ be a finite abelian extension with group $A_0$.  There is an
effective divisor $D$ such that $L/K_0$ is unramified over $U_D$ and
$\mathrm{Frob}_L$ vanishes on $P_D$.
\end{proposition}

\begin{proof}
Let $H$ be the algebraic group of units of the group algebra
$\Fq[A_0]$, $H(R)=(R\otimes\Fq[A_0])^\times$.  It is smooth, commutative and
affine, and connected: over $\Fbar$ the algebra is a product of local
Artin algebras, whose unit groups are products of a torus and a group of
principal units isomorphic as a variety to an affine space.  The constant
group $A_0$ embeds in $H(\Fq)$, and $J=H/A_0$; the quotient map $H\to J$ is
finite \'etale, also when $p$ divides $|A_0|$, because $A_0$ is constant.

The extension $L$ is an $A_0$-torsor over $K_0$.  Its push-out to $H$ is
trivial: with $B=K_0\otimes\Fq[A_0]$ and $\pi\colon\operatorname{Spec}B\to
\operatorname{Spec}K_0$, $H_{K_0}=\pi_*\mathbb G_m$, so
$H^1(K_0,H)=H^1(\operatorname{Spec}B,\mathbb G_m)=\Pic(B)$
\cite[Tags~03QP, 03P8]{Stacks}, and $\Pic(B)=0$ because $B$ is Artinian,
hence semi-local \cite[Tag~02M9]{Stacks}.  By the exact sequence $J(K_0)\to
H^1(K_0,A_0)\to H^1(K_0,H)$, the torsor is the fibre of $H\to J$ over a point
of $J(K_0)$; spreading out, there are a nonempty open $U$ and a morphism
$f\colon U\to J$ such that over $U$ the cover is the pull-back of $H\to J$.

Define $\partial\colon J(\Fq)\to A_0$ by $\partial(j)=h^{-1}F(h)$ for any
$h\in H(\Fbar)$ over $j$.  It is well defined, because $h^{-1}F(h)$ lies over
$j^{-1}F(j)=1$ and changing $h$ by $a\in A_0=A_0(\Fq)$ does not change it; it
is a homomorphism since $H$ is commutative; and it is surjective by
Theorem~\ref{thm:lang} for $H$.  For a closed point $P\in U$ of degree $d$,
a geometric point $\bar P$ over it and $h$ over $f(\bar P)$, the Frobenius
element is $h^{-1}F^d(h)$, and
\begin{equation}\label{eq:frob-lang}
  \mathrm{Frob}_L(P)=\partial\Bigl(\prod_{i=0}^{d-1}F^i\bigl(f(\bar P)\bigr)\Bigr),
\end{equation}
because the lift $\prod_iF^i(h)$ of the product telescopes to
$h^{-1}F^d(h)$.

Apply Lemma~\ref{lem:pole} over $\Fbar$ and choose $D$ with
$|D|=C_0\setminus U$ and $\ord_x(D)>(l-1)b_{\bar x}$ for every geometric
point $\bar x$ over $x$.  Let $g\equiv1\bmod D$.  If $g$ is constant then
$\divv g=0$.  Otherwise, grouping the geometric points of $U$ by closed points and
using $f(F^i\bar P)=F^if(\bar P)$, \eqref{eq:transfer} says that
$\prod_P\bigl(\prod_{i<\deg P}F^if(\bar P)\bigr)^{\ord_P(g)}=1$ in $J(\Fq)$.
Applying $\partial$ and~\eqref{eq:frob-lang} gives
$\mathrm{Frob}_L(\divv g)=1$.
\end{proof}

\begin{lemma}\label{lem:split}
A finite Galois extension $M$ of a global function field $K$ with constant
field $\Fq$, in which all but finitely many places of $K$ split completely,
is trivial.
\end{lemma}

\begin{proof}
We use Weil's theorem: a smooth projective geometrically connected curve
$X$ of genus $g$ over $\Fq$ satisfies $|\#X(\mathbb F_{q^m})-(q^m+1)|\le
2gq^{m/2}$ \cite{Wei48}, \cite[p.~234, (1)--(4), and \S III]{Bom74};
in particular it has closed points of every sufficiently large degree: if
$N_d$ is the number of closed points of degree $d$, then
$dN_d=\sum_{e\mid d}\mu(d/e)\#X(\mathbb F_{q^e})\ge q^d-(2g+1)q^{d/2}
-\sum_{e\le d/2}(q^e+1+2gq^{e/2})>0$ for $d$ large.  Let
$\mathbb F_{q^r}$ be the constant field of $M$.  A place of degree $d$ splits
completely in the constant extension of degree $r$ only if $r\mid d$; places
of large degree prime to $r$ exist, so $r=1$.  Then $M$ is the function field
of a smooth projective geometrically connected curve $X'$ with a cover
$X'\to X$ of degree $n=[M:K]$.  A closed point of $X$ of degree $e\mid m$
that splits completely contributes $e$ points to $X(\mathbb F_{q^m})$ and
$ne$ points to $X'(\mathbb F_{q^m})$; the finitely many exceptional closed
points contribute $O(1)$.  Hence $\#X'(\mathbb F_{q^m})=n\,\#X(\mathbb
F_{q^m})+O(1)$, and Weil's theorem for $X$ and $X'$ gives $n=1$.
\end{proof}

We use the generalized Jacobians of Rosenlicht and Serre
\cite{Ros54}, \cite[Ch.~V]{Ser59} (for an exposition in the language of
schemes see \cite[Proposition~3.3.3 and Theorem~3.5.3]{Liu22}):
for an effective divisor $D$ on $C_0$, the generalized Jacobian $J_D$ is a
smooth connected commutative algebraic group over $\Fq$, and, with
$\Gamma=\Gal(\Fbar/\Fq)$, $\overline U_D=U_D\otimes\Fbar$ and $P_D(\Fbar)$
the group of divisors of functions $g\in\Fbar(C_0)^\times$ with $g\equiv1
\bmod D$, the map $\Div^0(\overline U_D)\to J_D(\Fbar)$ taking a divisor of
degree zero to its class is a $\Gamma$-equivariant surjection with kernel
$P_D(\Fbar)$.  Hence $J_D(\Fq)=J_D(\Fbar)^\Gamma$ is the group
$\Div^0(U_D)/P_D$ of degree-zero divisors on $U_D$ modulo $P_D$.

To see this, take $\Gamma$-invariants (continuous cohomology of the
profinite group $\Gamma$ with discrete coefficients) in
$0\to P_D(\Fbar)\to\Div^0(\overline U_D)\to J_D(\Fbar)\to0$.  First,
$\Div^0(\overline U_D)^\Gamma=\Div^0(U_D)$.  Second,
$P_D(\Fbar)^\Gamma=P_D$: if $\divv g$ is $\Gamma$-invariant, then
$\sigma g=c_\sigma g$ with $c_\sigma\in\Fbar^\times$; if $D\ne0$, then
$\sigma g\equiv1\bmod D$ as $D$ is defined over $\Fq$, so $c_\sigma=\sigma g/g\equiv1\bmod D$, which forces $c_\sigma=1$, and if $D=0$, then
$(c_\sigma)$ is a cocycle and Hilbert's Theorem~90 gives $b\in\Fbar^\times$
with $c_\sigma=\sigma(b)/b$; in either case $g/b$ (with $b=1$ if $D\ne0$)
lies in $\Fbar(C_0)^\Gamma=K_0$, has the same divisor and is $\equiv1\bmod
D$.  Third, $H^1(\Gamma,P_D(\Fbar))=0$, so that $\Div^0(U_D)\to J_D(\Fq)$ is
onto.  The extension $\Fbar(C_0)/K_0$ is Galois with group $\Gamma$, since
$C_0$ is geometrically connected, so $H^1(\Gamma,\Fbar(C_0)^\times)=0$ by
Hilbert's Theorem~90.  If $D=0$, then $P_0(\Fbar)=\Fbar(C_0)^\times/
\Fbar^\times$, and $H^2(\Gamma,\Fbar^\times)=\mathrm{Br}(\Fq)=0$ gives
$H^1(\Gamma,P_0(\Fbar))=0$.  If $D\ne0$, a constant that is $\equiv1\bmod
D$ is $1$, so $P_D(\Fbar)$ is isomorphic to the group $\mathcal G$ of
$g\in\Fbar(C_0)^\times$ with $g\equiv1\bmod D$.  Let $\mathcal E$ be the
group of $g\in\Fbar(C_0)^\times$ that are units at every point of $|D|$, and
$\cO_D$ the ring of functions on the subscheme $D$.  By the approximation
theorem the sequences
\[
  0\to\mathcal G\to\mathcal E\to(\cO_D\otimes\Fbar)^\times\to0,\qquad
  0\to\mathcal E\to\Fbar(C_0)^\times\to\textstyle\bigoplus_{\bar x}\mathbb
  Z\to0,
\]
the second given by the orders at the geometric points $\bar x$ of $|D|$,
are exact, and on $\Gamma$-invariants the maps $\mathcal E^\Gamma\to
\cO_D^\times$ and $K_0^\times\to\bigoplus_{x\in|D|}\mathbb Z$ are onto.  The
second sequence and $H^1(\Gamma,\Fbar(C_0)^\times)=0$ give
$H^1(\Gamma,\mathcal E)=0$, and then the first gives $H^1(\Gamma,\mathcal
G)=0$.  (The identification uses Hilbert's Theorem~90, the approximation theorem and, for $D=0$, $\mathrm{Br}(\Fq)=0$; it uses no class field theory.)  By Weil's theorem there are closed
points of $U_D$ of coprime degrees, hence a divisor $D_0\in\Div(U_D)$ of
degree one.  Let $a_D\colon U_D\to J_D$, $P\mapsto[P-D_0]$, be the Abel map.

\begin{theorem}\label{thm:cft}
Let $D$ be an effective divisor on $C_0$ and $m\ge1$.  Let $M_{D,m}$ be the
cover of $U_D$ obtained by pulling back the Lang isogeny $J_D\to J_D$,
$x\mapsto F(x)-x$, along $a_D$ and composing with the constant extension of
degree $m$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $M_{D,m}$ is connected, Galois over $K_0$ with group
  $J_D(\Fq)\times\mathbb Z/m$, unramified over $U_D$, and
  $\mathrm{Frob}(P)=([P-\deg(P)D_0],\ \deg P\bmod m)$ for closed points
  $P\in U_D$.
\item Every finite abelian extension of $K_0$ is contained in $M_{D,m}$ for
  some $D$ and $m$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By Theorem~\ref{thm:lang} the Lang isogeny is finite \'etale and
surjective, with kernel $J_D(\Fq)$ acting by translation, so its pull-back is
a $J_D(\Fq)$-torsor over $U_D$.  For a closed point $P$ of degree $d$ and $x$
over $a_D(\bar P)$, $F^d(x)-x=\sum_{i<d}F^i(a_D(\bar P))=[P-dD_0]$, since
$D_0$ is rational.  The map $\Div(U_D)\to J_D(\Fq)\times\mathbb Z/m$,
$E\mapsto([E-\deg(E)D_0],\deg E\bmod m)$, is onto: degree-zero divisors give
$J_D(\Fq)$ and $D_0$ gives $(0,1)$.  The stabilizer of a connected component
of the torsor contains every Frobenius element, so it is the whole group,
and the torsor is connected.

(b) Let $L$ have group $A_0$ and take $D$ as in
Proposition~\ref{prop:modulus}.  The map $\Div(U_D)\to J_D(\Fq)\times\mathbb
Z$, $E\mapsto([E-\deg(E)D_0],\deg E)$, is onto with kernel $P_D$, so
$\mathrm{Frob}_L$ induces a homomorphism $J_D(\Fq)\times\mathbb Z\to A_0$;
let $m$ be the order of the image of $(0,1)$.  Then
$\mathrm{Frob}_L=\varphi\circ\mathrm{Frob}_{M}$ on $\Div(U_D)$ for
$M=M_{D,m}$ and a homomorphism $\varphi\colon\Gal(M/K_0)\to A_0$.  The
subgroup of $A_0$ generated by Frobenius elements fixes a subextension of
$L$ in which almost all places split completely, so by
Lemma~\ref{lem:split} it is $A_0$, and $\varphi$ is onto.  Let $M'$ be the
fixed field of $\ker\varphi$, with group identified with $A_0$ by $\varphi$.
In the compositum $LM'$, with group $\Gamma'\subseteq A_0\times A_0$, every
Frobenius element over $U_D$ lies in the diagonal $\Delta$; the fixed field
of $\Gamma'\cap\Delta$ is split at almost all places, so
$\Gamma'\subseteq\Delta$ by Lemma~\ref{lem:split}, and $L=LM'=M'\subseteq M$.
\end{proof}

This is the geometric class field theory of Lang, Rosenlicht and Serre
\cite{Lan56,Ros54,Ser59};
the proof above uses Theorem~\ref{thm:lang} and Lemma~\ref{lem:pole} at
the decisive steps and no global class field theory.  Lemma~\ref{lem:pole}
replaces Rosenlicht's modulus theorem.

\subsection{Explicit class fields over the rational function field}
\label{subsec:hayes}
Let $K_0=\Fq(T)$ and $A_T=\Fq[T]$, and let $C$ denote the Carlitz module
for $A_T$, $C_T=T+\tau$ with $\tau c=c^q\tau$.  Put $S=T^{-1}$, let
$C^{(S)}$ be the Carlitz module for $\Fq[S]$, and let $K_m^+$ be the fixed
field of the scalars $\Fq^\times\subseteq(\Fq[S]/S^m)^\times$ in
$K_0(C^{(S)}[S^m])$.

\begin{theorem}[Hayes \cite{Hay74}]\label{thm:hayes}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For monic $a\in A_T$ of positive degree, $C[a]\cong A_T/a$ as
  $A_T$-modules, $\Gal(K_0(C[a])/K_0)\cong(A_T/a)^\times$, and the Frobenius
  at a monic irreducible $P\nmid a$ acts on $C[a]$ as $C_P$.
\item $K_0^{\mathrm{ab}}=\Fbar\cdot\bigcup_{a}K_0(C[a])\cdot
  \bigcup_{m\ge1}K_m^+$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: torsion as a Lang solution.}  Let $a$ be monic of degree
$d>0$, $R_a=\Fq[t]/a(t)$ and $H_a=R_a^\times$ as an algebraic group over
$\Fq$; it is smooth and connected.  The element $t-T$ is a unit of
$R_a\otimes A_T[1/a]$, since its norm is $\pm a(T)$.  By
Theorem~\ref{thm:lang} there is $\lambda\in H_a(K_0^{\mathrm{sep}})$ with
\begin{equation}\label{eq:lang-hayes}
  F(\lambda)=(t-T)\lambda,
\end{equation}
where $F$ raises coefficients to the $q$-th power and fixes $t$.  Let
$\ell\colon R_a\to\Fq$ be the coefficient of $t^{d-1}$ in the standard
representative, extended linearly; the pairing $(u,v)\mapsto\ell(uv)$ is
perfect.  For $u\in R_a$ put $z_u=\ell(u\lambda)$.  By
\eqref{eq:lang-hayes}, $z_u^q=\ell(uF(\lambda))=z_{tu}-Tz_u$, that is,
$z_{tu}=C_T(z_u)$.  So $u\mapsto z_u$ is an $A_T$-linear map $R_a\to C[a]$,
with $t$ acting as $T$.  If $z_u=0$ then $\ell(vu\lambda)=0$ for all $v$, so
$u\lambda=0$ and $u=0$.  Comparing cardinalities ($C_a$ is separable, its
linear coefficient being $a(T)\ne0$, so $\#C[a]=q^d$), $R_a\cong C[a]$, and
$K_0(C[a])=K_0(\lambda)$.

\emph{Step 2: Frobenius.}  The solutions of~\eqref{eq:lang-hayes} form a
torsor under $H_a(\Fq)=R_a^\times$, finite \'etale over
$\operatorname{Spec}A_T[1/a]$.  So $K_0(C[a])$ is unramified at every monic
irreducible $P\nmid a$, and $\mathrm{Frob}_P(\lambda)=\lambda c$ for some
$c\in R_a^\times$.  Reducing at a place over $P$ (of degree $e$), the
Frobenius acts as $F^e$, and $F^e(\lambda)=\prod_{i<e}(t-T^{q^i})\lambda
\equiv P(t)\lambda$.  Hence $c=P\bmod a$ and $\mathrm{Frob}_P(z_u)=z_{Pu}=
C_P(z_u)$.  Every class of $(A_T/a)^\times$ has a monic representative prime
to $a$ (add a large multiple of $a$), whose prime factors give Frobenius
elements generating $(A_T/a)^\times$; with the injection
$\Gal(K_0(C[a])/K_0)\hookrightarrow\mathrm{Aut}_{A_T}(C[a])=(A_T/a)^\times$
this proves~(a).

\emph{Step 3: the place at infinity.}  Applying (a) to $C^{(S)}$ and $S^m$,
the group of $K_0(C^{(S)}[S^m])$ is $(\Fq[S]/S^m)^\times$, and the
Frobenius at a monic irreducible $P(T)\ne T$ of degree $e$, which
corresponds to the prime of $\Fq[S]$ generated by $S^eP(1/S)$ (whose monic
generator is $P(0)^{-1}S^eP(1/S)$), is the class of $S^eP(1/S)$ modulo
scalars.  Thus $\Gal(K_m^+/K_0)$ is a quotient of
$(\Fq[S]/S^m)^\times/\Fq^\times\cong1+S\Fq[S]\bmod S^m$, and the Frobenius
at $P$ is the class of $S^eP(1/S)$.

\emph{Step 4: exhaustion.}  Let $L/K_0$ be finite abelian.  By
Proposition~\ref{prop:modulus}, after enlarging the modulus, which
preserves its conclusion, there are a monic $a$ divisible by $T$ and an
$m\ge1$ such that, with $U=\operatorname{Spec}A_T[1/a]$, the map
$\mathrm{Frob}_L$ on $\Div(U)$ kills $\divv(g)$ whenever $g\equiv1\bmod a$
and $\ord_\infty(g-1)\ge m$.  Let $M=\mathbb F_{q^{m'}}K_0(C[a])K_m^+$, with
$m'$ a multiple of the order of $\mathrm{Frob}_L(D_0)$ for a fixed degree-one
$D_0\in\Div(U)$ and of the exponents of $(A_T/a)^\times$ and of
$(\Fq[S]/S^m)^\times/\Fq^\times$.  The extension $M$ is abelian and
unramified over $U$, and for $E=\sum n_PP\in\Div(U)$ with $f_E=\prod
P^{n_P}$ and $d=\deg E$ its Frobenius is
\begin{equation}\label{eq:symbols}
  \bigl(d\bmod m',\ f_E\bmod a,\ S^df_E(1/S)\bmod (S^m,\Fq^\times)\bigr).
\end{equation}
Let $E$ have trivial symbol~\eqref{eq:symbols}; then $d=m'r$.  The divisor
$E'=E-m'rD_0$ has degree zero and trivial symbol, because $m'$ kills the
two finite groups.  Its function $f_{E'}$ satisfies $\divv(f_{E'})=E'$,
$f_{E'}\equiv1\bmod a$, and $f_{E'}(1/S)\equiv c\bmod S^m$ with $c$ a
scalar; since every $S^{\deg P}P(1/S)$ has constant term $1$ and
$\deg E'=0$, $c=1$.  So $\mathrm{Frob}_L(E')=1$, and $\mathrm{Frob}_L(E)=
\mathrm{Frob}_L(D_0)^{m'r}=1$.  Hence $\mathrm{Frob}_L$ factors through
$\mathrm{Frob}_M$, which is onto $\Gal(M/K_0)$ by Lemma~\ref{lem:split}, and
the argument at the end of the proof of Theorem~\ref{thm:cft}(b) gives
$L\subseteq M$.  The reverse inclusion in~(b) is clear.
\end{proof}

\section{Drinfeld--Heegner points}
\label{sec:heegner}

Let $k_0=\Fq(T)$, $A_T=\Fq[T]$, and let $L/k_0$ be a separable quadratic
extension with constant field $\Fq$ and a single place $\infty_L$ over
$\infty$.  Let $\cO$ be the integral closure of $A_T$ in $L$, fix an
embedding of $L$ in the field $\Ci$ of $k_0$ at $\infty$, and let $\delta(c)$
denote the $\tau$-degree of the endomorphism attached to $c\in\cO$.  We use
Drinfeld's uniformization \cite{Dri74}, \cite[\S2.4, Theorem~2.1]{BP20}:
rank-two Drinfeld $A_T$-modules over $\Ci$ correspond, up to isomorphism, to
homothety classes of discrete rank-two $A_T$-lattices; endomorphisms are the
multipliers of the lattice; and an inclusion $\Lambda\subseteq\Lambda'$ of
finite index gives an isogeny with kernel $\Lambda'/\Lambda$.  Isomorphism
classes of rank-two Drinfeld modules over an algebraically closed field are
classified by $j=g^{q+1}/\Delta$ for $\phi_T=T+g\tau+\Delta\tau^2$: indeed
$c\phi_Tc^{-1}=T+gc^{1-q}\tau+\Delta c^{1-q^2}\tau^2$, so $\psi\cong\phi$
if and only if some $c$ has $g_\psi=c^{1-q}g_\phi$ and
$\Delta_\psi=c^{1-q^2}\Delta_\phi$; if $g_\phi\ne0$ and $j_\psi=j_\phi$, take
$c^{q-1}=g_\phi/g_\psi$, and then $c^{q^2-1}=(g_\phi/g_\psi)^{q+1}=
\Delta_\phi/\Delta_\psi$; if $j=0$, solve $c^{q^2-1}=\Delta_\phi/\Delta_\psi$.

For a fractional $\cO$-ideal $I$, embedded in $\Ci$, let $\phi_I$ be the
Drinfeld module with lattice $I$.

\begin{theorem}\label{thm:heegner}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\End(\phi_I)=\cO$, and $\phi_I\cong\phi_J$ if and only if
  $[I]=[J]$ in $\Pic(\cO)$.  The set $\mathcal P$ of isomorphism classes
  $[\phi_I]$ is finite and is a principal homogeneous space under
  $\Pic(\cO)$, with $[\mathfrak a]\cdot[\phi_I]=[\phi_{\mathfrak a^{-1}I}]$.
\item The $j$-invariants of the members of $\mathcal P$ lie in a finite
  separable extension of $L$, and for all but finitely many primes
  $\mathfrak p$ of $\cO$ the arithmetic Frobenius at $\mathfrak p$ acts on
  $\mathcal P$ by $[\phi_I]\mapsto[\phi_{\mathfrak p^{-1}I}]$.
\item The field $H=L(j(\phi):\phi\in\mathcal P)$ is abelian over $L$ with
  $\Gal(H/L)\cong\Pic(\cO)$, the Frobenius at almost every $\mathfrak p$
  mapping to $[\mathfrak p]^{-1}$.  It is the subextension of the cover of
  Theorem~\textup{\ref{thm:cft}} for $C_L$ with $D=0$ that corresponds to
  the quotient $\Pic(C_L)/\langle[\infty_L]\rangle\cong\Pic(\cO)$; in
  particular $H/L$ is unramified and $\infty_L$ splits completely in $H$.
\item Let $N\in A_T$ be nonzero and let $\mathfrak n\subseteq\cO$ be an
  ideal with $\cO/\mathfrak n\cong A_T/N$.  The pairs
  $(\phi_I,\phi_I[\mathfrak n])$ are points of $X_0(N)$ with endomorphism
  ring $\cO$, and for all but finitely many $\mathfrak p$ the Frobenius at
  $\mathfrak p$ maps $(\phi_I,\phi_I[\mathfrak n])$ to
  $(\phi_{\mathfrak p^{-1}I},\phi_{\mathfrak p^{-1}I}[\mathfrak n])$.
\end{enumerate}
\end{theorem}

\subsection{Algebraicity and rigidity}
Write $\cO=A_T[\beta]$, which is possible because $\cO/A_T$ is a
torsion-free module of rank one over the principal ideal domain $A_T$, and
let $\beta^2+u\beta+v=0$ with $u,v\in A_T$.  Every $\phi_I$ has a
\emph{normalized presentation} $\phi_T=T+g\tau+\tau^2$, obtained by
conjugating by a scalar, and its $\cO$-structure is given by an endomorphism
$\phi_\beta$ with constant coefficient $\beta$.  Let $\Sigma$ be the scheme
over $L$ of tuples $(g,\phi_\beta)$, with $\phi_\beta$ of $\tau$-degree
$\delta(\beta)$, satisfying $\phi_\beta\phi_T=\phi_T\phi_\beta$,
$\phi_\beta^2+\phi_u\phi_\beta+\phi_v=0$, and $\phi_\beta\equiv\beta$ modulo
$\tau$.  By uniformization its $\Ci$-points are the normalized presentations
of the $\phi_I$, finitely many; so $\Sigma$ is zero-dimensional.

\begin{proposition}\label{prop:rigid}
The tangent space of $\Sigma$ at every point is zero.  Hence $\Sigma$ is
finite \'etale over $L$, and its points are defined over finite separable
extensions of $L$.
\end{proposition}

\begin{proof}
Let $\Omega=\Ci$ and consider a deformation over $\Omega[\epsilon]/(\epsilon^2)$
with constant coefficients fixed; write $\delta_c$ for the first variation of
$\phi_c$, an element of $M=\Omega\{\tau\}\tau$.  Since positive powers of
$\tau$ kill $\epsilon$ on their right,
\begin{equation}\label{eq:variation}
  \delta_{cc'}=\delta_c\phi_{c'}+c\,\delta_{c'} .
\end{equation}
In particular $\delta_T=s\tau$ for some $s\in\Omega$, and the commutation
relation gives
\begin{equation}\label{eq:lin-comm}
  \delta_T\phi_\beta-\beta\delta_T=\delta_\beta\phi_T-T\delta_\beta .
\end{equation}
Let $\cO$ act on $M$ on the right through $\phi$ and $\Omega$ on the left.
As a module over $\Omega[t]$, with $t$ acting by right composition with
$\phi_T$, $M$ is free on $\tau,\tau^2$: an element of $\tau$-degree $2i+1$ or
$2i+2$ has the same leading term as a multiple of $\tau\phi_T^i$ or
$\tau^2\phi_T^i$, and the degrees separate.  The ring $R=\Omega\otimes_{\Fq}
\cO$ is a Dedekind domain, because $L$ has constant field $\Fq$ and
$\operatorname{Spec}\cO$ is smooth.  $M$ is torsion-free over $R$ (if $rm=0$
with $r\ne0$, then $N(r)m=0$ with $N(r)=r\bar r\in\Omega[t]\setminus\{0\}$),
of rank one, hence projective of rank one.  Therefore on
$W=M/(t-T)M$, a free module of rank one over $R/(t-T)\cong\Omega\times
\Omega$ (separability), the right action of $\phi_\beta$ has the two distinct
eigenvalues $\beta,\bar\beta$ with one-dimensional eigenspaces.

The element $\phi_T-T=g\tau+\tau^2$ spans the $\beta$-eigenspace of $W$:
$(\phi_T-T)\phi_\beta-\beta(\phi_T-T)=(\phi_\beta-\beta)\phi_T-T(\phi_\beta
-\beta)=(t-T)(\phi_\beta-\beta)$, and its image in $W$ has coordinates
$(g,1)\ne0$ in the basis $\tau,\tau^2$.  By~\eqref{eq:lin-comm},
$s\tau$ lies in the same eigenspace, so $(s,0)$ is proportional to $(g,1)$,
and $s=0$.  Then~\eqref{eq:lin-comm} reads $\delta_\beta\phi_T=T\delta_\beta$,
and comparing $\tau$-degrees gives $\delta_\beta=0$.  By~\eqref{eq:variation}
all $\delta_c$ vanish.
\end{proof}

\subsection{The ideal Frobenius}
For an integral ideal $\mathfrak a$ let $P_{\mathfrak a}$ be the monic
$\Fq$-linear polynomial with kernel $\phi_I[\mathfrak a]$.  Then
$P_{\mathfrak a}\phi_c=\phi'_cP_{\mathfrak a}$ for $c\in\cO$, where
$\phi'$ is the module with lattice $\mathfrak a^{-1}I$, and comparing
leading coefficients shows that $\phi'$ is again normalized.  The finitely
many normalized presentations have coefficients that are integral, with
unit leading coefficients, outside a finite set of primes.

For every nonzero $c\in\cO$ the leading coefficient $\mu(c)$ of $\phi_c$ in a normalized presentation lies in $\Fbar^\times$. Indeed $c$ satisfies $c^2-\operatorname{tr}(c)c+N(c)=0$ with $\operatorname{tr}(c),N(c)\in A_T$, so $\phi_c^2-\phi_{\operatorname{tr}(c)}\phi_c+\phi_{N(c)}=0$. Since $\infty_L$ is the only place over $\infty$, $\delta(c)=\delta(\bar c)=\deg N(c)$ and $\deg\operatorname{tr}(c)\le\delta(c)/2$; comparing the coefficients of $\tau^{2\delta(c)}$, and using that $\phi_T$ is monic, gives $\mu(c)^{1+q^{\delta(c)}}-\varepsilon\,\mu(c)^{q^{\delta(c)}}+\nu=0$ with $\varepsilon\in\Fq$ and $\nu=\mathrm{lc}(N(c))\in\Fq^\times$. So $\mu(c)$ is a nonzero element algebraic over $\Fq$, a unit at every prime.

\begin{lemma}\label{lem:ideal-frob}
Outside a finite set of primes, for $\mathfrak p$ of residue degree $d$
over $\Fq$, $P_{\mathfrak p}\equiv\tau^d\pmod{\mathfrak p}$.
\end{lemma}

\begin{proof}
Fix integral representatives of the ideal classes.  For $\mathfrak p$
outside their supports choose a representative $\mathfrak a$, prime to
$\mathfrak p$, with $\mathfrak p\mathfrak a=(b)$.  The roots of
$P_{\mathfrak p}$ are roots of $\phi_b$, whose coefficients are integral, with
leading coefficient $\mu(b)\in\Fbar^\times$ (see above), so $P_{\mathfrak p}$
is integral.  Factor
$\phi_b=c\,P'_{\mathfrak a}P_{\mathfrak p}$, where $P'_{\mathfrak a}$ is the
monic isogeny with kernel the $\mathfrak a$-torsion of the quotient module.
Leading coefficients show that $c$ is a unit, and outside a finite set the
fixed prime-to-$\mathfrak p$ isogeny $P'_{\mathfrak a}$ has unit linear
coefficient.  The linear coefficient of $\phi_b$ is $b\in\mathfrak p$, so the
linear coefficient of $P_{\mathfrak p}$ reduces to $0$.  Let $j>0$ be the
least index of a nonzero term of the reduction.  The lowest term of
$P_{\mathfrak p}\phi_c=\phi'_cP_{\mathfrak p}$ gives $\bar c^{\,q^j}=\bar c$
for every $c\in\cO$; the residues fill $\cO/\mathfrak p=\mathbb F_{q^d}$, so
$d\mid j$.  The $\tau$-degree of $P_{\mathfrak p}$ is $d$, so $j=d$ and the
reduction is $\tau^d$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:heegner}]
(a) The multipliers of $I$ form $\cO$ because $\cO$ is the maximal order,
and $cI=J$ with $c\in\Ci^\times$ forces $c\in L$.
$\Pic(\cO)=\Pic(C_L)/\langle[\infty_L]\rangle$ is finite: by Riemann--Roch
every divisor class of degree $\ge g_L$ contains an effective divisor, there
are finitely many effective divisors of a given degree on a curve over
$\Fq$, and every class modulo $[\infty_L]$ has a representative of degree in
$[g_L,g_L+\deg\infty_L)$, where $C_L$ is the smooth projective model of $L$
and $g_L$ its genus.  The action statement is the definition.

(b) By Proposition~\ref{prop:rigid} the $j$-invariants $j=g^{q+1}$ are
separable over $L$.  By Lemma~\ref{lem:ideal-frob}, $\tau^d\phi_c\equiv
\phi'_c\tau^d$, so the reduction of $\phi_{\mathfrak p^{-1}I}$ is obtained
from that of $\phi_I$ by raising coefficients to the power $q^d$, which is
the action of the Frobenius at $\mathfrak p$.  The finitely many distinct
$j$-invariants of $\mathcal P$ remain distinct modulo all but finitely many
primes of the field they generate, so the Frobenius at $\mathfrak p$ maps
$[\phi_I]$ to $[\phi_{\mathfrak p^{-1}I}]$.

(c) The Galois action on $\mathcal P$ commutes with the action of
$\Pic(\cO)$: since $\sigma$ fixes $\cO$, $\sigma(\phi_I[\mathfrak a])=
(\sigma\phi_I)[\mathfrak a]$, so $\sigma$ carries the quotient of $\phi_I$ by
$\phi_I[\mathfrak a]$ to the quotient of $\sigma\phi_I$ by
$(\sigma\phi_I)[\mathfrak a]$.  The action of $\Pic(\cO)$ is simply
transitive; so $\Gal(H/L)$ embeds in $\Pic(\cO)$ acting by translations,
by $\sigma\mapsto$ the class $[\mathfrak a]$ with $\sigma[\phi_I]=
[\phi_{\mathfrak aI}]$ for all $I$, and $H/L$ is abelian.  By (b) the image
contains the classes of almost all primes, which generate $\Pic(\cO)$
(move divisors off a finite set).  Hence $\Gal(H/L)\cong\Pic(\cO)$ with
$\mathrm{Frob}_{\mathfrak p}\mapsto[\mathfrak p]^{-1}$ for this
isomorphism.  On the other hand
$\Pic(\cO)=\Pic(C_L)/\langle[\infty_L]\rangle$ for the smooth projective model
$C_L$.  Apply Theorem~\ref{thm:cft}(a) to $C_L$ with $D=0$, so that
$U_D=C_L$, and $m=\deg(\infty_L)\cdot\#J(\Fq)$, where $J$ is the Jacobian:
then $\Pic(C_L)\cong J(\Fq)\times\mathbb Z$ by $E\mapsto([E-\deg(E)D_0],
\deg E)$, and $m[D_0]\in\langle[\infty_L]\rangle$, so
$\Pic(C_L)/\langle[\infty_L]\rangle$ is a quotient of $J(\Fq)\times\mathbb
Z/m$.  The corresponding subextension of $M_{0,m}$ is unramified, has group
$\Pic(\cO)$ and Frobenius $\mathfrak p\mapsto[\mathfrak p]$, and
$\infty_L$ splits completely in it.  Composing with inversion, it and $H$
have Frobenius maps with the same kernel on divisors prime to a finite set,
so they coincide by the argument at the end of the proof of
Theorem~\ref{thm:cft}(b).

(d) Here a point of $X_0(N)$ means an isomorphism class of pairs $(\phi,C)$ with $C\subseteq\phi[N]$ an $A_T$-submodule isomorphic to $A_T/N$; since $\mathfrak n^{-1}I/I\cong\cO/\mathfrak n\cong A_T/N$, the pair $(\phi_I,\phi_I[\mathfrak n])$ is such a point. For $\sigma$ fixing $L$, $\sigma(\phi_I[\mathfrak n])=(\sigma\phi_I)[\mathfrak n]$, and an isomorphism of Drinfeld modules with endomorphism ring $\cO$ is $\cO$-linear, so it maps $\mathfrak n$-torsion onto $\mathfrak n$-torsion. Part (b) therefore gives the claim.
In the coordinates $(j(\phi),j(\phi/C))$ the pair of $I$ is the point
$(j(\phi_I),j(\phi_{\mathfrak n^{-1}I}))$, since the quotient of $\phi_I$ by
$\phi_I[\mathfrak n]$ is $\phi_{\mathfrak n^{-1}I}$; by~(b), applied to both
coordinates, the Frobenius at $\mathfrak p$ maps it to the point of
$\mathfrak p^{-1}I$.
\end{proof}

This is the Drinfeld--Hayes theory of complex multiplication in its
maximal-order case \cite{Dri74,Hay79};
the proof uses Drinfeld's uniformization and Theorem~\ref{thm:cft}, and no
reciprocity law for complex multiplication.

\section{Dominant input projection}
\label{sec:dominant}

\begin{theorem}\label{thm:dominant}
Let $X\subseteq\mathbb A^{2n}_{\Ci}$ be an irreducible variety of dimension
$n$, with coordinates $(x,y)$, whose projection to the $x$-coordinates is
dominant.  Then the graph points $(x,e(x))\in X$ are Zariski dense in $X$.
\end{theorem}

\begin{proof}
Let $Z\subsetneq X$ be closed; we find a graph point of $X$ outside $Z$.
Since $X\to\mathbb A^n$ is dominant between varieties of the same dimension,
it is generically finite: each $y_i$ is algebraic over $\Ci(x)$, so after
inverting a nonzero $f\in\Ci[x]$ (the product of leading coefficients of
minimal equations) the coordinate ring $B_0$ of $X_f=X\cap\{f(x)\ne0\}$ is
finite over $\Ci[x,1/f]$; by generic freeness \cite[Tag~051R]{Stacks},
after enlarging $f$ it is finite free of some rank $d\ge1$.  The image of $Z$ has
closure of dimension less than $n$, so after multiplying $f$ by a polynomial
vanishing on it we may assume $X_f\cap Z=\varnothing$.  Fix a basis of $B_0$,
and let $M_i(x)$, with entries in $\Ci[x,1/f]$, be the matrix of
multiplication by $y_i$.

Let $f_{\mathrm{top}}$ be the highest homogeneous part of $f$ and choose
$\lambda\in A^n$ with $f_{\mathrm{top}}(\lambda)\ne0$, which is possible
since $A$ is infinite.  For an integer $L$ put $a=\pit\theta^L\lambda\in\pit
A^n$, choose $\rho=\rho_L\in\mathbb Q\cap[L/3,L/3+1]$ with
$\rho-\tfrac q{q-1}\notin\mathbb Z+(-\delta_0,\delta_0)$ for a fixed
$\delta_0\in(0,\tfrac12)$, and $r\in\Ci$ with $|r|=q^\rho$.  On the polydisc
$x=a+rz$, $\|z\|\le1$, the relative size of $x-a$ against $|\pit\theta^L|$
tends to $0$, so for large $L$ we have $|f(x)|=|f_{\mathrm{top}}(\lambda)|\,
|\pit\theta^L|^{\deg f}$ there, $1/f$ is analytic, and the entries of the
$M_i(a+rz)$, as elements of $\Ci\langle z\rangle$, have norm at most
$q^{C_1L}$ for a constant $C_1$.

The coefficients of $e(rz)=\sum_j r^{q^j}z^{q^j}/D_j$ have
$\log_q$-norms $\varphi(j)=q^j(\rho-j)$, and
$\varphi(j+1)-\varphi(j)=q^j\bigl((q-1)(\rho-j)-q\bigr)$.  So $\varphi$ has a
unique maximum at the index $h$ with $h-1<\rho-\tfrac q{q-1}<h$, and the
choice of $\rho$ gives $\varphi(h)-\varphi(j)\ge(q-1)\delta_0q^{h-1}$ for
$j\ne h$.  Put $S=r^{q^h}/D_h$.  Then
\[
  e(rz)/S=z^{q^h}+E(z),\qquad \|E\|\le q^{-(q-1)\delta_0q^{h-1}}<1,
\]
and $\log_q|S|=\varphi(h)\ge q^h/(q-1)$ with $h\ge L/3-2$.

Let $B=B_0\otimes_{\Ci[x,1/f]}\Ci\langle z\rangle$, by $x=a+rz$; it is finite
free of rank $d$ over $\Ci\langle z\rangle$, with the maximum norm in the
basis.  Since $a$ is a period, $e(x_i)=e(rz_i)$.  Put
$g_i=(e(rz_i)-y_i)/S\in B$.  Then
$\|m_{g_i}-z_i^{q^h}I\|\le\max(\|E\|,q^{C_1L}/|S|)<1$ for large $L$.  By
Theorem~\ref{thm:FC}(b), $B$ is finite free of rank $dq^{nh}$ over
$\Ci\langle w\rangle$ by $w_i\mapsto g_i$; the fibre over $w=0$ is a
nonzero finite $\Ci$-algebra, so it has a $\Ci$-point.  Every
$\Ci$-algebra homomorphism $\Ci\langle z\rangle\to\Ci$ is evaluation at a
point $z_0$ of the closed unit polydisc, so this gives a point of $X_f$ with
$x=a+rz_0$, $\|x-a\|\le q^\rho$ and $y_i=e(x_i)$.  It is a graph point
outside $Z$.
\end{proof}

The proof controls a finite free module over each polydisc; it makes no
claim about a compactification of the whole exponential graph.

\section{Tropical existence}
\label{sec:trop}

\subsection{Conventions}
\label{subsec:tropconv}
We use the maximum convention: on the torus $\mathbb G_m^{2n}$ with
coordinates $(X,Y)$, a point with $|X_i|=q^{u_i}$, $|Y_i|=q^{v_i}$ has
tropicalization $(u,v)\in\mathbb R^{2n}$.  For an irreducible subvariety
$V\subseteq\mathbb G_m^{2n}$ over $\Ci$ of dimension $d$, its
tropicalization $T=\Trop(V)$ is a finite rational polyhedral complex of
pure dimension $d$ with positive integer weights, balanced, equal to the
closure of the image of $V(\Ci)$
\cite[Theorem~3.3, Proposition~3.8, Theorem~13.11]{Gub13} (with the sign
convention reversed); monomial maps tropicalize to the induced linear maps,
compatibly with push-forward \cite[13.14--13.16, Theorem~13.17]{Gub13}
(see also \cite{BG84,EKL06,MS15}).
We write $\rec(T)$ for its recession fan.  For a free variety
$V\subseteq\Ga^{2n}$ no coordinate vanishes identically on $V$, so
$V\cap\mathbb G_m^{2n}$ is dense in $V$; we write $\Trop(V)$ for the
tropicalization of this open part.

Allermann and Rau define the intersection of a tropical cycle with the
divisor of a piecewise linear function
\cite[Definition~3.4, Proposition~3.7]{AR10}; for finite cycles in
$\mathbb R^{\mathsf N}$ their intersection product
\cite[Definition~9.3, Theorem~9.10]{AR10} agrees with stable intersection
\cite[Proposition~2.15]{JY16}, which is local, commutative and associative
\cite[Definition~2.4, Lemma~2.8, Theorems~2.14 and~2.16]{JY16} and, at a
transverse point, is the set-theoretic intersection, with multiplicity the
product of the weights and of the index of the sum of the lattices of the
two cells \cite[(3)]{JY16}.  The complex $H$ of
Section~\ref{subsec:skeleton} and the functions $f_i$ there have infinitely
many cells, so we use the extension of the divisor calculus to locally
finite cycles in Appendix~\ref{app:lf}.  In this section $T\cdot H$ denotes
$\divv f_1\cdots\divv f_n\cdot T$, and $S\cdot H_i$ denotes $\divv
f_i\cdot S$; cuts by tropical hyperplanes $\{\rho=\gamma\}$ are products
with $\divv\max(\rho,\gamma)$.  By Lemma~\ref{lem:lf-calculus}(f) all these
products are positive when $T$, $S$ are, and $|T\cdot H|\subseteq|T|\cap
\bigcap_iN(f_i)=|T|\cap|H|$.  The intersection statements used below
(balancing, positivity, commutativity, locality, compatibility with
translations, and the passage to limits of translates) are those of
Lemmas~\ref{lem:lf-calculus}--\ref{lem:directsum} and
Corollary~\ref{cor:limit}.

\subsection{The skeleton of the exponential}
\label{subsec:skeleton}
Let
\[
  M(u)=\max_{h\ge0}q^h(u-h),\qquad s_h=h+\tfrac{q}{q-1},\qquad
  f(u,v)=\max\{M(u),v\}.
\]

\begin{proposition}\label{prop:skeleton}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $M(u)$ is the $\log_q$ of the Gauss norm of $e$ on the disc of
  radius $q^u$.  It is continuous, strictly increasing and onto
  $\mathbb R$, $M(u)=u$ for $u\le s_0$, its breakpoints are the $s_h$, and
  $M(s_h)=q^{h+1}/(q-1)$.
\item The divisor $H_1$ of $f$ consists of the rising edges $v=M(u)$, of
  weight $1$, and the vertical edges $\{s_h\}\times(-\infty,M(s_h)]$, of
  weight $q^{h+1}-q^h$; it is balanced.  Its support is the closure of
  $\{(\log_q|x|,\log_q|e(x)|):x\ne0,\ e(x)\ne0\}$.
\item Let $H=H_1\times\dots\times H_n\subseteq\mathbb R^{2n}$, the product
  of the divisors of $f_i=f(u_i,v_i)$.  It is a locally finite, rational,
  balanced complex, with finitely many cells in any region where the $u_i$
  are bounded above.  For every bounded region $\Omega$ and every
  sufficiently large $N$, the tropicalization of the graph of the truncation
  $E_N(Z)=\sum_{h\le N}Z^{q^h}/D_h$ agrees with $H$ on $\Omega$, with weights.
\end{enumerate}
\end{proposition}

\begin{proof}
The coefficient of $Z^{q^h}$ has $\log_q$-norm $-hq^h$, which gives the first
statement of~(a).  Consecutive terms $h,h+1$ have equal norm exactly at
$u=s_h$, all of them occur on the upper envelope, and $M(s_h)=q^h(s_h-h)=
q^{h+1}/(q-1)$; the remaining assertions of~(a) follow.  For~(b): if
$\log_q|x|$ is not a breakpoint, one term dominates and $\log_q|e(x)|=
M(\log_q|x|)$; at $u=s_h$ the Newton polygon of $e(Z)-y$ has a segment of
length $q^{h+1}-q^h$ at radius $q^{s_h}$ for every $y$ with $\log_q|y|<
M(s_h)$, so that $e(Z)-y$ has $q^{h+1}-q^h$ zeros, with multiplicity, on
$|Z|=q^{s_h}$ \cite[(1.9), p.~49, and Proposition~4, p.~55]{Laz62} (see the proof of Lemma~\ref{lem:zeros}, with $m=m'$);
the roots are simple since $e'=1$.  Balancing at the vertex $(s_h,M(s_h))$
reads $-(1,q^h)+(1,q^{h+1})+(q^{h+1}-q^h)(0,-1)=0$.  For~(c), only the
breakpoints $s_h$ with $s_h$ below the bound occur, and for $N$ larger than
all those $h$ the truncation has the same Newton polygon on the corresponding
discs.
\end{proof}

\subsection{A finite test at infinity}
For a pair $(u,v)$ let $\cD=\{u=0\}\cup\{v=u\}\subseteq\mathbb R^2$, the
\emph{fast fan}, and for $1\le i\le n$ let
\[
  \cD^{(i)}=\{(u_j,v_j)_{j=1}^n:(u_i,v_i)=(0,0),\ (u_j,v_j)\in\cD\
  (j\ne i)\},
\]
a finite union of $(n-1)$-dimensional linear subspaces of
$\mathbb R^{2n}$.

\begin{lemma}\label{lem:transversal}
Let $V\subseteq\mathbb G_m^{2n}$ be irreducible and satisfy
\begin{equation}\label{eq:pair-rank}
  \dim\pr_{(X_i,Y_i)_{i\in I}}V\ge|I|\qquad(I\subseteq\{1,\dots,n\}).
\end{equation}
Then for each $i$ one can choose $\rho_i\in\{u_i,\ u_i-v_i\}$ so that
$\rho=(\rho_1,\dots,\rho_n)$ has rank $n$ on some top-dimensional cell of
$\Trop(V)$.
\end{lemma}

\begin{proof}
The field generated by the pairs $(X_i,Y_i)_{i\in I}$ is also generated by
$(X_i,X_i/Y_i)_{i\in I}$, so the algebraic matroid of the $2n$ characters
$X_i$, $X_i/Y_i$ on $V$ gives every union of $|I|$ pairs rank at least $|I|$.
By Rado's theorem \cite{Rad42}
there is an algebraically independent choice of one character from each
pair.  The resulting monomial map $V\to\mathbb G_m^n$ is dominant, so its
tropicalization $\rho$ maps $\Trop(V)$ onto $\mathbb R^n$, and some top cell
has rank $n$.
\end{proof}

\begin{theorem}\label{thm:tropA}
Let $V\subseteq\mathbb G_m^{2n}$ be irreducible of dimension $d\ge n$,
satisfying~\eqref{eq:pair-rank}, let $T=\Trop(V)$ and $m=d-n$.  If
\begin{equation}\label{eq:fastfan}
  \dim\bigl(\rec(T)\cap\cD^{(i)}\bigr)\le m\qquad(1\le i\le n),
\end{equation}
then the stable intersection $T\cdot H$ is nonzero.
\end{theorem}

For $d=n$ condition~\eqref{eq:fastfan} says that $\rec(T)\cap\cD^{(i)}=\{0\}$
for each $i$.  It is a finite polyhedral test and presupposes no
intersection.

\begin{lemma}\label{lem:LP}
Let $P$ be a polyhedron, $B$ a linear map and $\lambda$ a linear functional
with $\lambda(\xi)\le0$ for every $\xi\in\rec(P)$ with $B\xi=0$.  Then
$\lambda(z)\le C(1+\|Bz\|)$ on $P$ for a constant $C$.
\end{lemma}

\begin{proof}
The image of $P$ under $z\mapsto(Bz,\lambda(z))$ is a polyhedron with no
nonzero recession vector of the form $(0,t)$, $t>0$; so its upper envelope
over the first coordinates is finite where defined and bounded above by a
finite piecewise affine function, which is at most $C(1+\|Bz\|)$.
\end{proof}

\begin{lemma}[Descending path]\label{lem:descend}
Let $S$ be a finite positive balanced cycle of dimension $n$ in $\mathbb R^{2n}$ with
$\rec(S)\cap\cD^{(i)}=\{0\}$.  Let $1\le i\le n$, let $\rho_j\in\{u_j,u_j-v_j\}$
for $j>i$, and let $C$ be the locally finite positive balanced curve obtained from
$S\cdot H_1\cdots H_{i-1}$ by cutting with $\rho_j=\gamma_j$ $(j>i)$ at
generic levels.  If $z_i=(u_i,v_i)$ is nonconstant on some connected
component of $C$, then $C\cdot H_i\ne0$.
\end{lemma}

\begin{proof}
Suppose $C\cdot H_i=0$.  Then $f_i$ restricted to $C$ is harmonic, that is,
balanced at every vertex.  Choose $p$ in the interior of the triangle with
vertices $(1,0),(q,0),(0,1)$, which are slopes of $f$, such that
$g=f_i-\langle p,z_i\rangle$ is nonconstant on an edge of $C$ along which
$z_i$ varies.  Then $g$ is harmonic on $C$, and since $f(u,v)\ge\max(u,
q(u-1),v)$ there are $\eta>0$ and $B_1$ with
\begin{equation}\label{eq:coercive}
  g(z)\ge\eta\|z_i\|-B_1 .
\end{equation}
Start on an edge along which $g$ strictly decreases.  At each vertex,
balancing of the weighted outgoing slopes of $g$ gives another strictly
decreasing edge.  This produces a descending path, along which $\|z_i\|$ is
bounded by~\eqref{eq:coercive}.

We claim that $R=\max_{k<i}\max(0,u_k)$ is bounded along the path.  Cover
$C$ by the finitely many polyhedra obtained from the cells of $S$ by
imposing a sign on each $u_k$, $k<i$, the equation $v_k=u_k$ where $u_k\le0$
(on $H_k$, $u_k\le0<s_0$ forces the rising edge $v_k=u_k$), and the
equations $\rho_j=\gamma_j$ for $j>i$.  On each, apply
Lemma~\ref{lem:LP} with $\lambda=v_k$ and $Bz$ consisting of $z_i$ and the
$u_k$ with $u_k\ge0$.  A recession direction $\xi$ with $B\xi=0$ has
$\xi_i=0$, has $(\xi_{u_k},\xi_{v_k})$ on $\{u=0\}$ or on $\{v=u\}$ for
$k<i$, and satisfies $\rho_j(\xi)=0$, hence lies on $\cD$, for $j>i$; so
$\xi\in\rec(S)\cap\cD^{(i)}=\{0\}$.  Hence
\begin{equation}\label{eq:vbound}
  v_k\le C\bigl(1+\|z_i\|+R\bigr)\qquad(k<i)
\end{equation}
on the path.  If $R$ were unbounded, then by continuity it would take
arbitrarily large values $u_k=R$ that are not breakpoints, where $v_k=M(R)$;
then~\eqref{eq:vbound} would give $M(R)=O(1+R)$, contradicting $M(R)/R\to
\infty$.  This proves the claim.

Consequently only finitely many cells of the $H_k$ occur along the path, and
the path lies in a finite polyhedral graph, possibly with unbounded rays.  A
strictly descending path cannot repeat an edge, and it cannot run forever
along an unbounded ray on which $g$ decreases linearly, since $g$ is bounded
below by~\eqref{eq:coercive}.  This is a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tropA}]
\emph{The case $d=n$.}  Take $S=T$ and the $\rho_i$ of
Lemma~\ref{lem:transversal}, and put $S_0=S$, $S_i=S_{i-1}\cdot H_i$.  We
show by induction that $S_{i-1}$ has a cell on which
$(\rho_i,\dots,\rho_n)$ has rank $n-i+1$; for $i=1$ this is
Lemma~\ref{lem:transversal}.  Cut $S_{i-1}$ by $\rho_j=\gamma_j$ ($j>i$) at
generic levels in the image of such a cell, avoiding the images of the
countably many cells of $S_{i-1}$ and of $S_i$ on which
$(\rho_{i+1},\dots,\rho_n)$ has deficient rank; this is possible because
$S_i$ does not depend on the levels.
This gives a curve $C$ on which $\rho_i$, hence $z_i$, is nonconstant, and
Lemma~\ref{lem:descend} gives $C\cdot H_i\ne0$.  By commutativity of stable
intersection, the same levels cut $S_i$ nontrivially, so $S_i$ has a cell
of the required rank.  At the end $S_n=T\cdot H\ne0$.  This case uses about $T$ only that it is a
finite positive balanced $n$-cycle with $\rec(T)\cap\cD^{(i)}=\{0\}$ for
all $i$ and a cell on which $\rho$ has rank $n$.

\emph{The case $d=n+m$, $m>0$.}  Choose $\rho$ by
Lemma~\ref{lem:transversal} and a top cell $\sigma$ on which it has rank
$n$, and choose $m$ rational linear forms $\Lambda$ such that $(\rho,\Lambda)$
has rank $d$ on $\sigma$ and $\ker\Lambda$ meets the span of every cone of
$\rec(T)\cap\cD^{(i)}$ only in $0$; by~\eqref{eq:fastfan} these cones have
dimension at most $m$, and both conditions are open and nonempty.  Cutting
$T$ by generic levels of $\Lambda$ through $\sigma$ gives a finite
$n$-dimensional positive cycle $S$ with $\rec(S)\subseteq\rec(T)\cap\ker\Lambda$, so
$\rec(S)\cap\cD^{(i)}=\{0\}$, and with a cell on which $\rho$ has rank $n$.
The case already proved gives $S\cdot H\ne0$, and associativity gives
$T\cdot H\ne0$.
\end{proof}

\subsection{A colourful intersection theorem}
Let $W$ be a finite-dimensional real vector space with a Euclidean
structure, and let
\begin{equation}\label{eq:convexfn}
  f_i(z)=\max_{\alpha\in B_i}\bigl(\langle\alpha,z\rangle+c_{i,\alpha}\bigr),
  \qquad1\le i\le s,
\end{equation}
be finite-valued convex functions, locally the maximum of finitely many
affine functions, with locally finite domains of linearity; the slope sets
$B_i$ may be countably infinite, and we keep only slopes that are attained.
Let $D_i=\spn(B_i-B_i)$ and let $P_i$ be the orthogonal projection onto
$D_i$.

For real slopes we call \emph{stable support} of $\divv(f_1)\cdots\divv(f_s)$
the set of limits, as small generic translations of the arguments of the
$f_i$ tend to $0$, of common points of non-differentiability of the
translated functions at which the spaces $\spn(\partial f_i-\partial f_i)$
are in direct sum; with integral slopes it is the support of the product of
divisors of Appendix~\ref{app:lf}.

\begin{theorem}\label{thm:colourful}
If $\dim\sum_{i\in I}D_i\ge|I|$ for every $I\subseteq\{1,\dots,s\}$, then
$\divv(f_1)\cdots\divv(f_s)$ has nonempty stable support.  With integral
slopes this is the integer-weighted stable intersection.
\end{theorem}

\begin{proof}
\emph{Tilts.}  Choose $p_i$ in the relative interior of a polytope spanned
by finitely many elements of $B_i$ with affine span $\aff(B_i)$.  For each
$I$ and each choice $\alpha_i\in B_i$ ($i\in I$), linear dependence of
$(\alpha_i-p_i)_{i\in I}$ is a proper algebraic condition on the $p_i$: as
$p_i$ varies, $\alpha_i-p_i$ runs through a nonempty open subset of $D_i$,
and by the hypothesis and Rado's theorem for vector spaces the $D_i$ have
an independent transversal.  There are countably many conditions, so we may
choose the $p_i$ with
\begin{equation}\label{eq:tilt}
  \{\alpha_i-p_i:i\in I\}\ \text{linearly independent for all $I$ and all
  $\alpha_i\in B_i$.}
\end{equation}
Put $g_i(z)=f_i(z)-\langle p_i,z\rangle$.  It depends only on $P_iz$, and by
the choice of $p_i$ there are $a_i>0$ and $b_i$ with
$g_i(z)\ge a_i\|P_iz\|-b_i$.

\emph{Bounded minimizers.}  For weights $t_i>0$ with $\sum t_i=1$ the function
$\sum t_ig_i$ is coercive on $\Sigma=\sum_iD_i$, because $z\mapsto(P_iz)_i$
is injective there, and depends only on the component in $\Sigma$; so it has
minimizers in $\Sigma$.  We claim that all minimizers in $\Sigma$, for all
positive weights and all sufficiently small translations of the arguments
of the $f_i$, lie in one bounded set.  Otherwise take an unbounded sequence
$z_\nu$ and pass to a subsequence on which each $\|P_iz_\nu\|$ is bounded
($i\in I'$) or tends to infinity ($i\in J'$); $J'\ne\varnothing$ by
injectivity.  A bounded right inverse of $z\mapsto(P_iz)_{i\in I'}$ gives
bounded $z'_\nu$ with $P_iz'_\nu=P_iz_\nu$ for $i\in I'$, so the colours in
$I'$ take the same values, while $g_j(z_\nu)>g_j(z'_\nu)$ for $j\in J'$
eventually, uniformly in small translations.  So $z'_\nu$ improves the
objective for every positive weight vector, a contradiction.

\emph{General position.}  Translate the $f_i$ by small generic vectors.  For
a fixed collection of cells, one from each domain-of-linearity complex,
failure of the spaces $N_i=\spn(\partial f_i(z)-\partial f_i(z))$ to be in
direct sum at a common point is a linear dependence $\sum\nu_i=0$ with
$\nu_i\in N_i$ not all zero, and it imposes a nontrivial affine condition on
the translation vectors.  There are countably many collections, so after a
generic small translation the $N_i$ are in direct sum at every common point.
Fix such a translation.

\emph{Uniqueness of certificates.}  An optimizer $z$ for weights $t$ has a
certificate $\sum_it_i(\beta_i-p_i)=0$ with $\beta_i\in\partial f_i(z)$.  If
two certificates exist for the same weights $t_i\ge0$, at optimizers $z$ and
$z'$, then summing the supporting inequalities
$g_i(z')\ge g_i(z)+\langle\beta_i-p_i,z'-z\rangle$ with weights $t_i$ gives an
equality, so each inequality with $t_i>0$ is an equality and $\beta_i\in
\partial f_i(z')$; subtracting the two certificates at $z'$ and using the
direct sum gives equal $\beta_i$ for all $i$ with $t_i>0$.  Certificates at
weights on the boundary of the simplex are defined as limits; they exist by
the bounded-minimizer step and local finiteness.

\emph{The simplex argument.}  Suppose the translated functions have no
common point of non-differentiability.  Then at every optimizer for positive
weights some $f_i$ is differentiable.  Let $D'_i$ be the closure in the
closed simplex of the set of positive $t$ admitting an optimizer at which
$f_i$ is differentiable.  These closed sets cover the simplex, and for
$t\in D'_i$ there is a certificate whose $i$-th subgradient is a single slope
$\alpha_i\in B_i$ (limits of such certificates, with finitely many slopes
visible on the bounded set of minimizers).  By the following form of the
KKM lemma there is $t$ with $t\in D'_i$ whenever $t_i>0$: thicken the $D'_i$
by $1/N$, take a subordinate partition of unity $(\varphi_i)$, apply
Brouwer's fixed-point theorem to $t\mapsto(\varphi_i(t))_i$, and let
$N\to\infty$.  By uniqueness, a single certificate at $t$ has
$\beta_i=\alpha_i\in B_i$ for every $i$ with $t_i>0$, so $\sum_{t_i>0}t_i
(\alpha_i-p_i)=0$, contradicting~\eqref{eq:tilt}.

\emph{Conclusion.}  Hence, for every sufficiently small generic
translation, the translated functions have a common point of
non-differentiability in the bounded set of minimizers, and the spaces $N_i$
are in direct sum there.  With integral slopes, take $W=\mathbb R^{\mathsf
N}$ with the lattice $\mathbb Z^{\mathsf N}$: by
Corollary~\ref{cor:limit}(a) such a point lies in the support of the product
of the divisors of the translated functions.  Choose generic translations
$w^\nu\to0$ (the excluded set is a countable union of proper affine
subspaces) and such points $x_\nu$; they lie in one bounded set, so a
subsequence converges to some $x$, and Corollary~\ref{cor:limit}(b) gives
$x\in|\divv f_1\cdots\divv f_s\cdot[\mathbb R^{\mathsf N}]|$, which is
therefore nonempty.  For real slopes, the stable support is by definition
the set of such limit points, and it is nonempty by the same compactness.
\end{proof}

\begin{theorem}\label{thm:tropB}
Let $V\subseteq\mathbb G_m^{2n}$ be irreducible of dimension $d$,
satisfying~\eqref{eq:pair-rank}, and suppose that $T=\Trop(V)$ is, as a
support, the stable intersection of $c=2n-d$ tropical hypersurfaces.  Then
$T\cdot H\ne0$.
\end{theorem}

\begin{proof}
Let $F_1,\dots,F_c$ be the tropical polynomials, so that
$S=\divv F_1\cdots\divv F_c\cdot[\mathbb R^{2n}]$ satisfies $|S|=|T|$; let
$D_{F,j}$ be the span of the differences of the slopes of $F_j$, and let the
$n$ exponential colours be $f_i$, with $D_{E,i}=\mathbb Re_{u_i}+\mathbb
Re_{v_i}$; the three slopes $(1,0),(q,0),(0,1)$ of $f$ already give the
coercivity used in Theorem~\ref{thm:colourful}.  We verify its hypothesis
for the $c+n$ colours.  Let $J$ be a set of hypersurface colours and $I$ a
set of exponential colours.

\emph{A cell seen by the colours in $I$.}  By~\eqref{eq:pair-rank} and the
projection theorem of
Section~\ref{subsec:tropconv}, the projection of $T$ to the coordinates
$(u_i,v_i)_{i\in I}$ is the tropicalization of the closure of the
projection of $V$, of dimension at least $|I|$; it is the finite union of
the images of the cells of $T$, so some top cell $\sigma$ of $T$ projects to
the pairs in $I$ with rank at least $|I|$.

\emph{Active normals.}  Choose $p\in\operatorname{relint}\sigma$ off the
finitely many proper faces of the domains of linearity of the restrictions
$F_j|_\sigma$, so that every $F_j$ is affine on $\sigma$ near $p$.  Let
$A_j\subset\mathbb Z^{2n}$ be the set of slopes of $F_j$ active at $p$,
$L_j(z)=\max_{\alpha\in A_j}\langle\alpha,z\rangle$, so that $F_j(p+z)=
F_j(p)+L_j(z)$ for small $z$, and $D_j=\spn(A_j-A_j)\subseteq D_{F,j}$.

(i) \emph{Each $D_j$ annihilates $T\sigma$.}  For small $w\in T\sigma$ we
have $F_j(p+w)=F_j(p)+L_j(w)$ and $F_j(p+w)=F_j(p)+\lambda_j(w)$ with
$\lambda_j$ linear on $T\sigma$.  So $\max_{\alpha\in A_j}\langle\alpha,w
\rangle=\lambda_j(w)$ for all $w\in T\sigma$, by homogeneity, and applying
this to $-w$ gives $\min_{\alpha\in A_j}\langle\alpha,w\rangle=
\lambda_j(w)$.  Hence all $\alpha\in A_j$ agree on $T\sigma$.

(ii) \emph{$\dim\sum_{j\in J'}D_j\ge|J'|$ for every set $J'$ of hypersurface
colours.}  Suppose not, for some $J'$, and let $U'$ be the common kernel of
$\sum_{j\in J'}D_j$, a subspace of dimension greater than $2n-|J'|$.  For
$j\in J'$ and $\alpha_j\in A_j$, $L_j(z-u)=L_j(z)-\langle\alpha_j,u\rangle$
for $u\in U'$, so by Lemma~\ref{lem:lf-calculus}(c),(e) the cycle
$P'=\prod_{j\in J'}\divv L_j\cdot[\mathbb R^{2n}]$, of dimension
$2n-|J'|$, is invariant under translation by $U'$.  Its support, a finite
union of polyhedra of dimension $2n-|J'|$, contains no translate of $U'$, so
$P'=0$.  By Lemma~\ref{lem:lf-calculus}(a),(d), the star of $S$ at $p$ is
$\prod_{j\notin J'}\divv L_j\cdot P'=0$.  But $p\in|T|=|S|$, and near $p$
the support of $S$ is $p+|\operatorname{Star}_p(S)|$; so the star is
nonzero, a contradiction.

(iii) By~(ii) and Rado's theorem for linear matroids \cite{Rad42} there are
linearly independent $\nu_1,\dots,\nu_c$ with $\nu_j\in D_j$, active normals
of the $F_j$ at $p$, and by~(i) they annihilate the tangent space of
$\sigma$.  (Only~(i) and~(ii) are used below.)

\emph{The hypothesis of Theorem~\ref{thm:colourful}.}  Let
$\Omega=\sum_{j\in J}D_{F,j}+\sum_{i\in I}D_{E,i}$ and let
$\mathrm{res}\colon\Omega\to(T\sigma)^*$ be restriction.  Its kernel
contains $\sum_{j\in J}D_j$, of dimension at least $|J|$ by~(i) and~(ii).
Its image contains the restrictions of the coordinate forms $u_i,v_i$
($i\in I$), which span a space of dimension equal to the rank of the
projection of $T\sigma$ to the pairs in $I$, at least $|I|$.  Hence
$\dim\Omega\ge|J|+|I|$.

For a positive cycle $C$ and a convex function $f$, the support of
$C\cdot\divv(f)$ depends only on the support of $C$, by the criterion of
Lemma~\ref{lem:lf-calculus}(f).  Applying this to the $n$
exponential colours in turn, Theorem~\ref{thm:colourful} and associativity
give $T\cdot H\ne0$.
\end{proof}

The hypothesis of Theorem~\ref{thm:tropB} concerns the tropical variety
itself: a tropicalization need not be the stable intersection of the
tropical hypersurfaces of a set of defining equations.

\subsection{Lifting}
\begin{proposition}\label{prop:lift}
Let $V\subseteq\mathbb G_m^{2n}$ be irreducible of dimension $d\ge n$, and let
$w\in\mathbb Q^{2n}$ be a point of $\Trop(V)\cap H$ at which a relatively
open patch of top cells of $\Trop(V)$ and $H$ meet transversally, in the
expected dimension $d-n$.  Then there is $(x,y)\in V(\Ci)$ with
$y_i=e(x_i)$ for all $i$ and tropicalization $w$.
\end{proposition}

\begin{proof}
We read the hypothesis as follows: there are top cells $\sigma$ of
$\Trop(V)$ and $\tau$ of $H$ with $w\in\operatorname{relint}\sigma\cap
\operatorname{relint}\tau$ and $T\sigma+T\tau=\mathbb R^{2n}$.  Then near
$w$ the sets $\Trop(V)$, $H$ and $\Trop(V)\cap H$ are $\sigma$, $\tau$ and
$w+(T\sigma\cap T\tau)$, of dimension $d-n$ (a cell through a relative
interior point of a top cell is that cell).  Osserman and Payne use the
valuation $-\log|\cdot|$, so their tropicalization is the negative of ours;
this changes nothing below.  We use from \cite{OP13}: Theorem~1.1 (if
$\Trop(X)$ and $\Trop(X')$ meet properly at $w$, that is, if their
intersection has codimension $\operatorname{codim}X+\operatorname{codim}X'$
near $w$, then $w\in\Trop(X\cap X')$), and, from \cite[\S2.2]{OP13}, that
the tropicalization of a pure $r$-dimensional subscheme of the torus is a
polyhedral set of pure dimension $r$ and that its rational points are
exactly the tropicalizations of its $\Ci$-points.

First let $d=n$, so $w$ is an isolated transverse point.  By
Proposition~\ref{prop:skeleton}(c), for large $N$ the tropicalization of
the graph $\Gamma_N$ of $E_N$ agrees with $H$ near $w$, with weights.
Then $\Trop(V)$ and $\Trop(\Gamma_N)$ meet at $w$ in the isolated point
$w$, that is, properly, so $w\in\Trop(V\cap\Gamma_N)$ by
\cite[Thm.~1.1]{OP13}; as $w$ is rational, \cite[\S2.2(3)]{OP13} gives
points $P_N\in(V\cap\Gamma_N)(\Ci)$ with tropicalization $w$.
Since $w$
is rational, after rescaling the coordinates by scalars of norms $q^{w_j}$
the fibre $\mathcal A_w$ of tropicalization over $w$ in the Berkovich
analytification is the spectrum of the affinoid algebra
$\Ci\langle Z_1^{\pm1},\dots,Z_{2n}^{\pm1}\rangle$, which is compact,
being a closed subset of $\prod_f[0,\|f\|]$ (Tychonoff); see \cite{Ber90}.
On $\mathcal A_w$, $\sup|E_N(X_i)-e(X_i)|\to0$.  The closed sets
$\mathcal A_w\cap V^{\mathrm{an}}\cap\{\max_i|Y_i-e(X_i)|\le\epsilon\}$ are
nonempty, because they contain $P_N$ for large $N$, and decrease with
$\epsilon$; their intersection is nonempty, and it is the Berkovich spectrum
of the quotient of the affinoid algebra of $V\cap\mathcal A_w$ by the ideal
generated by the $Y_i-e(X_i)$.  That quotient is therefore a nonzero
strictly affinoid algebra over the algebraically closed field $\Ci$, so it
has a $\Ci$-point: its residue fields at maximal ideals are finite over
$\Ci$ \cite[\S4.2]{Nic08}, hence equal to $\Ci$,
which is the required point.

Now let $d>n$ and put $m=d-n$ and $\Lambda_0=T\sigma\cap T\tau$, a rational
subspace of dimension $m$.  \emph{Choice of the slice.}  Since
$\Lambda_0\cap\mathbb Z^{2n}$ is saturated, restriction maps the character
lattice $\mathbb Z^{2n}$ onto the dual of $\Lambda_0\cap\mathbb Z^{2n}$,
with kernel the saturated lattice of characters vanishing on $\Lambda_0$.
Choose $a_1,\dots,a_m\in\mathbb Z^{2n}$ mapping to a basis of that dual;
together with a basis of the kernel they form a basis of $\mathbb Z^{2n}$.
Choose $c_k\in\Ci^\times$ with $\log_q|c_k|=\langle a_k,w\rangle$, which is
possible as $w$ is rational, and let $W=\{Z^{a_1}=c_1,\dots,Z^{a_m}=c_m\}$.
In the monomial coordinates given by the basis, $W\cong\{c\}\times\mathbb
G_m^{2n-m}$, so $W$ is irreducible of dimension $2n-m$, and its
tropicalization is the affine subspace $\Lambda=\{\xi:\langle a_k,\xi\rangle
=\langle a_k,w\rangle\ \forall k\}$ (the image of $W(\Ci)$ is dense in it,
the value group being $\mathbb Q$).

\emph{Slicing $V$.}  The forms $a_k$ are independent on $\Lambda_0\subseteq
T\sigma$, so $T\sigma\cap T\Lambda$ has dimension $d-m=n$, and near $w$
\[
  \Trop(V)\cap\Trop(W)=w+(T\sigma\cap T\Lambda),
\]
of codimension $n=(2n-d)+m=\operatorname{codim}V+\operatorname{codim}W$.  By
\cite[Thm.~1.1]{OP13}, $w\in\Trop(V\cap W)$.  Every irreducible component
$Y$ of $V\cap W$ has dimension at least $d-m=n$, since $V\cap W$ is cut out
in $V$ by the $m$ equations $Z^{a_k}=c_k$ (Krull's principal ideal theorem),
and $\Trop(V\cap W)$ is the union of the $\Trop(Y)$.  Choose $Y$ with
$w\in\Trop(Y)$.  As $Y\subseteq V\cap W$, near $w$ the set $\Trop(Y)$ lies
in $w+(T\sigma\cap T\Lambda)$, of dimension $n$; as $\Trop(Y)$ is pure of
dimension $\dim Y$ and contains $w$, $\dim Y=n$.

\emph{Reduction to $d=n$.}  Since the $a_k$ are independent on $\Lambda_0$,
$T\sigma\cap T\Lambda\cap T\tau=\Lambda_0\cap T\Lambda=0$; so near $w$,
\[
  \Trop(Y)\cap H\subseteq\bigl(w+(T\sigma\cap T\Lambda)\bigr)\cap(w+T\tau)
  =\{w\},
\]
and $w$ lies in both.  Thus $Y\subseteq V$ is irreducible of dimension $n$,
and $\Trop(Y)$ meets $H$, hence $\Trop(\Gamma_N)$ for large $N$
(Proposition~\ref{prop:skeleton}(c)), properly at the isolated point $w$.
The argument of the case $d=n$ applies to $Y$ verbatim: it uses only this
proper isolated meeting, through \cite[Thm.~1.1]{OP13}, and the compactness
of the fibre $\mathcal A_w$.  It gives $(x,y)\in Y(\Ci)\subseteq V(\Ci)$
with $y_i=e(x_i)$ for all $i$ and tropicalization $w$.
\end{proof}

The compactness is used after the tropical intersection has been confined
to a single affinoid fibre; bounded sets of $\Ci$-points are not compact.
The transversality hypothesis is used: positive stable intersection alone
is not claimed to lift.  For analytic tropical intersection theory in
general see Rabinoff \cite{Rab12}; the argument above needs only the
algebraic lifting theorem and the compactness of one affinoid fibre.

\begin{corollary}\label{cor:weak}
Let $V\subseteq\Ga^{2n}$ be free and rotund, of dimension $d\ge n$.  Suppose
that cells of $\Trop(V)$ and of $H$ that meet do so in the expected
dimension, with spanning tangent spaces, and that either
\eqref{eq:fastfan} holds or $\Trop(V)$ is, as a support, a stable
intersection of $2n-d$ tropical hypersurfaces.  Then $\Trop(V)\cap H\ne
\varnothing$, the stable intersection $\Trop(V)\cdot H$ is positive, and
$V$ has a graph point in the torus.
\end{corollary}

\begin{proof}
Rotundity gives~\eqref{eq:pair-rank}.  By Theorem~\ref{thm:tropA} or
Theorem~\ref{thm:tropB}, $\Trop(V)\cdot H\ne0$; by the transversality
assumption it is supported on transverse meetings of top cells, which
contain rational points, and Proposition~\ref{prop:lift} gives the graph
point.
\end{proof}

\section{The moving Frobenius scale}
\label{sec:moving}

\subsection{Valued ultralimits}
Let $\Omega$ be a complete algebraically closed non-archimedean field of
characteristic $p$ containing $k$; its absolute value need not be the one
at $\infty$.  Fix a nonprincipal ultrafilter $\cU$ on the positive integers,
write $Q=q^N$, and let
\[
  \cM=\{(x_N):\sup_N|x_N|<\infty\}\big/\{(x_N):\lim_{\cU}|x_N|=0\},
\]
with the norm $|[x_N]|=\lim_{\cU}|x_N|$.  It is an algebraically closed
valued field (inverses and roots of monic polynomials with bounded
coefficients are bounded), with valuation ring $\cO$; the diagonal embeds
$\Omega$ in $\cM$.  A subfield on which the norm is trivial maps injectively
to the residue field; it is a \emph{coefficient field} if that map is onto.
A trivially valued perfect subfield extends to a coefficient field: lift a
transcendence basis of the residue field over its image and take the
relative algebraic closure, which is trivially valued because valuations
extending the trivial one to an algebraic extension are trivial.  Below,
$K\subseteq\cM$ is a coefficient field such that
\begin{equation}\label{eq:star}
  t:=[\theta^{1/Q}]\in K,\quad K\supseteq K_{\mathrm{diag}}\ \text{a coefficient
  field of the diagonal }\Omega,\quad t\ \text{transcendental over }
  K_{\mathrm{diag}}.
\end{equation}
We identify the residue field of $\cM$ with $K$.  Sections~\ref{sec:height}
and~\ref{sec:strong} verify~\eqref{eq:star} in the applications.

\subsection{A Galois group in the normalized coefficients}
Let $H_N(T)=\prod_{i=0}^N(1-\theta^{q^{i-N}}T)^{-1}$; each coefficient is
bounded independently of $N$, and we let $H(T)\in\cM[[T]]$ be the
coefficientwise ultralimit.  Writing $(1)$ for the coefficientwise $q$-th
power, $H^{(1)}/H=(1-tT)/(1-\theta^qT)$.  Choose $G\in\Omega[[T]]$ with
constant term $1$ and $G^{(1)}=(1-\theta^qT)^{-1}G$; its coefficients are
found recursively by solving Artin--Schreier equations in $\Omega$.  Then
\begin{equation}\label{eq:B}
  H=GB,\qquad B^{(1)}=(1-tT)B,\qquad B=\sum_jb_jT^j,\quad b_0=1,\quad
  b_j^q-b_j=-tb_{j-1}.
\end{equation}
The $b_j$ are algebraic over $\Fq(t)\subseteq K$, hence lie in $K$.

\begin{lemma}\label{lem:galois}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The Galois group of the extension of $K_{\mathrm{diag}}(t)$ generated
  by the $b_j$ acts on $B$ by multiplication by the full group
  $1+T\Fq[[T]]$.
\item For every finite subset $\Lambda\subseteq K$ there is $m_0$ such that
  for every $m\ge m_0$ and $c\in\Fq$ there is an automorphism $\gamma$ of $K$
  fixing $\Lambda$ and $K_{\mathrm{diag}}(t)$ with $\gamma(B)=(1+cT^m)B$.
\item Such a $\gamma$ extends to an isometric automorphism of the
  compositum $K\Omega\subseteq\cM$ fixing $\Omega$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Two solutions of~\eqref{eq:B} with constant term $1$ have quotient fixed
by coefficientwise Frobenius, so the image lies in $1+T\Fq[[T]]$.  With the
valuation of $K_{\mathrm{diag}}(t)$ at $t=\infty$, $v(t)=-1$, the relations
give $-v(b_j)=q^{-1}+\dots+q^{-j}$, of reduced denominator $q^j$; so the
extension through level $j$ has degree at least $q^j$, and the $j$
equations give at most $q^j$.  Since the truncated group also has order
$q^j$, all its translates of $B\bmod T^{j+1}$ occur, and the extensions are
normal.  Pass to the inverse limit.

(b) The field $E=K_{\mathrm{diag}}(t)(\Lambda)$ is finitely generated, so the
relative algebraic closure of $K_{\mathrm{diag}}(t)$ in $E$ is finite over
it, and its intersection with the Galois tower of~(a) is finite.  Hence the
subgroup of $1+T\Fq[[T]]$ fixing that intersection is open and contains all
$1+cT^m$ for $m\ge m_0$.  As the tower is Galois, it is linearly disjoint
from $E$ over the intersection, so such an element extends to an
automorphism of the tower composed with $E$, say $E'$, fixing $E$, and then,
fixing a transcendence basis $S$ of $K$ over $E'$ and extending to its
algebraic closure $K$ (the image of an embedding of $K$ into $K$ over
$E'(S)$ is algebraically closed and algebraic over $E'(S)$, hence is $K$), to
an automorphism of the algebraically closed field $K$.

(c) Here $K_{\mathrm{diag}}\subseteq\Omega$ is trivially valued and maps
onto the residue field $\overline\Omega$ of $\Omega$.  As $K$ is a trivially
valued coefficient field, reduction is a field isomorphism of $K$ onto the
residue field of $\cM$, carrying $K_{\mathrm{diag}}$ onto $\overline\Omega$.
Hence elements $\kappa_1,\dots,\kappa_r$ of $K$ that are linearly
independent over $K_{\mathrm{diag}}$ have residues linearly independent
over $\overline\Omega$, and for $c_i\in\Omega$
\begin{equation}\label{eq:disjoint-norm}
  \Bigl|\sum_ic_i\kappa_i\Bigr|=\max_i|c_i| :\tag{$\dagger$}
\end{equation}
if $c_{i_0}\ne0$ has maximal norm, the residue of $\sum_i(c_i/c_{i_0})
\kappa_i$ is $\sum_i\overline{(c_i/c_{i_0})}\,\overline{\kappa_i}$, whose
$i_0$-th coefficient is $1$, so it is nonzero.  In particular $K$ and
$\Omega$ are linearly disjoint over $K_{\mathrm{diag}}$: a
$K_{\mathrm{diag}}$-basis of $K$ stays linearly independent over $\Omega$,
so multiplication $K\otimes_{K_{\mathrm{diag}}}\Omega\to\cM$ is injective,
with image the ring $K[\Omega]$ of finite sums $\sum_i\kappa_ic_i$.  Since
$\gamma$ is a field automorphism of $K$ fixing $K_{\mathrm{diag}}$, the map
$\gamma\otimes\mathrm{id}_\Omega$ is a ring automorphism $\tilde\gamma$ of
$K[\Omega]$ fixing $\Omega$, with inverse $\gamma^{-1}\otimes
\mathrm{id}_\Omega$.  It is isometric: write $x\in K[\Omega]$ as
$\sum_ic_i\kappa_i$ with $\kappa_i$ independent over $K_{\mathrm{diag}}$;
then $\tilde\gamma(x)=\sum_ic_i\gamma(\kappa_i)$ with the $\gamma(\kappa_i)$
again independent, and~\eqref{eq:disjoint-norm} gives $|\tilde\gamma(x)|=
\max_i|c_i|=|x|$.  The compositum $K\Omega\subseteq\cM$ is the fraction
field of the domain $K[\Omega]$, and $\tilde\gamma(x/y)=\tilde\gamma(x)/
\tilde\gamma(y)$ is a well-defined field automorphism of it fixing $\Omega$,
isometric because the norm is multiplicative.
\end{proof}

\subsection{Observations at a moving scale}
Fix $u=(u_1,\dots,u_l)\in\Omega^l$ and integers $a_{ij,N}\in A$
($1\le i\le n$, $1\le j\le l$) with $\deg a_{ij,N}\le N$.  For $\ell\ge0$ let
$A_\ell\in\Mat_{n\times l}(\Fq)$ be the ultralimit of the matrix of
coefficients of $\theta^{N-\ell}$ (it is constant on a set in $\cU$).  For
$r\ge0$ let $a^{[r]}_{ij,N}$ be obtained by deleting the $r$ lowest
coefficients and dividing by $\theta^r$, and put
\[
  w_r=\Bigl[\Bigl(\sum_jC_{a^{[r]}_{ij,N}}(u_j)\Bigr)_i^{1/Q}\Bigr]\in\cM^n .
\]
These are bounded.  Since $C_\theta=\theta+\tau$,
\begin{equation}\label{eq:wrec}
  w_{r-1}\equiv t\,w_r+w_r^{\,q}\pmod{\cO^n},
\end{equation}
so if $\rho=\|w_0\|>1$ then $\|w_r\|=\rho^{q^{-r}}>1$ for all $r$, and the
residue of $w_r/c_r$, for $c_r$ of norm $\|w_r\|$ with $c_{r-1}=c_r^q$, is
the coordinatewise $q^{-r}$-th power of the residue of $w_0/c_0$.

Let $H_{N,h}=\prod_{i=0}^{N-h}(1-\theta^{q^{i-N}}T)^{-1}$, with ultralimit
$H_h=H\prod_{i=0}^{h-1}(1-\theta^{q^{-i}}T)$, and let $h_{j,h}=[T^j]H_h$.  By
induction on $C_\theta C_{\theta^a}$,
\begin{equation}\label{eq:iterate}
  C_{\theta^a}(U)=\sum_{j=0}^ah_j(\theta,\theta^q,\dots,\theta^{q^{a-j}})\,
  U^{q^{a-j}},
\end{equation}
with $h_j$ the complete homogeneous symmetric polynomial of degree $j$.
Taking $Q$-th roots, the coefficient of $u^{q^{-(r+\ell+j)}}$ coming from the
$\theta^{N-\ell}$-part of $a^{[r]}$ is $A_\ell h_{j,r+\ell+j}$.  Put
\begin{equation}\label{eq:pJ}
  p^{(r)}_J=\sum_{\ell+j\le J}A_\ell\,h_{j,r+\ell+j}\,u^{q^{-(r+\ell+j)}}
  \in(K\Omega)^n .
\end{equation}

\begin{lemma}\label{lem:approx}
There is $B_0\ge1$, depending only on $u$ and $\theta$, with
\begin{equation}\label{eq:approx}
  \|w_r-p^{(r)}_J\|\le B_0^{\,\sup_{s>J}(1+s)q^{-s}},
\end{equation}
and for $\gamma$ as in Lemma~\textup{\ref{lem:galois}(b)} with
$\gamma(B)=(1+cT^m)B$, extended by Lemma~\textup{\ref{lem:galois}(c)},
\begin{equation}\label{eq:translate}
  \gamma\,p^{(r)}_J=p^{(r)}_J+c\,p^{(r+m)}_{J-m}\qquad(J\ge m).
\end{equation}
\end{lemma}

\begin{proof}
A term of index $(\ell,j)$ has norm at most $\max(1,|\theta|)^{j/q^{r+\ell+j}}
\max(1,\|u\|)^{1/q^{r+\ell+j}}$, and the ultrametric inequality bounds the
tail by its largest term; this gives~\eqref{eq:approx}.  The factor $G$ and
the finitely many diagonal factors relating $H_h$ to $H$ are fixed by
$\gamma$, so $\gamma$ multiplies every $H_h$ by $1+cT^m$, that is,
$\gamma h_{j,h}=h_{j,h}+c\,h_{j-m,h}$.  Substituting in~\eqref{eq:pJ} and
reindexing $j'=j-m$ gives~\eqref{eq:translate}.
\end{proof}

The bound in~\eqref{eq:approx} tends to $1$, not to $0$, as $J\to\infty$; the
arguments below use only that it is eventually less than any fixed
number greater than $1$.

\subsection{The angular obstruction}
\begin{lemma}\label{lem:angular}
Suppose $\|w_0\|=\rho>1$ and $w'_0\in w_0+\cO^n$.  Let $P_1,\dots,P_s\in K[Y]$
have positive degrees and satisfy $|P_i(w'_0)|\le1$.  Then their highest
homogeneous parts $G_1,\dots,G_s$ do not satisfy~\eqref{eq:J}.
\end{lemma}

\begin{proof}
Choose $j$ with $|w_{0,j}|=\rho$ and let $b=\res(w'_0/w_{0,j})=\res(w_0/
w_{0,j})\in K^n$.  Dividing $P_i(w'_0)$ by $w_{0,j}^{\deg P_i}$ and reducing
gives $G_i(b)=0$.  Choose $m$ so large that Lemma~\ref{lem:galois}(b) gives
$\gamma$ fixing all coefficients of the $P_i$, with $c=1$, and put
$\delta=\rho^{q^{-m}}=\|w_m\|>1$.  Choose $J$ such that the bounds
in~\eqref{eq:approx} for $p=p^{(0)}_J$ and $h=p^{(m)}_{J-m}$ are at most
some $\eta$ with $1\le\eta<\delta$.  Then $\|p-w'_0\|\le\eta$, and Taylor
expansion with $|P_i(w'_0)|\le1$ gives $|P_i(p)|\le\eta\rho^{e-1}$, where
$e=\deg P_i$.  Since $\gamma$ is an isometry fixing the coefficients,
\eqref{eq:translate} gives $|P_i(p+h)|\le\eta\rho^{e-1}$.  Expand
$P_i(p+h)-P_i(p)$ by Hasse derivatives and divide by $w_{0,j}^{e-1}
w_{0,j}^{q^{-m}}$, of norm $\rho^{e-1}\delta$.  The left side has norm at
most $\eta/\delta<1$; lower-degree parts of $P_i$ contribute at most
$1/\rho$ after normalization, and terms of order $k\ge2$ in $h$ at most
$(\delta/\rho)^{k-1}$.  By the remark after~\eqref{eq:wrec}, the normalized
residue of $h$ is $b^{q^{-m}}$.  Hence
\begin{equation}\label{eq:dG}
  dG_i(b)\bigl(b^{q^{-m}}\bigr)=0\qquad\text{for all large }m\text{ and all }i.
\end{equation}
The spans $W_M$ of $\{b^{q^{-m}}:m\ge M\}$ decrease and stabilize at some
$W$ with $F(W)=W$ for the coordinatewise Frobenius $F$ (a bijection of
$K^n$, $K$ being perfect); so $W$ is defined over $\Fq$, since $F$ carries
the reduced row echelon basis of $W$ to that of $F(W)=W$, which is unique,
and hence fixes its entries; and $W$ contains $b$; also every $\Fq$-rational space containing
$b$ contains all $b^{q^{-m}}$.  Thus $W=L_b$, and~\eqref{eq:dG} says that
every $dG_i(b)$ vanishes on $L_b$, contrary to~\eqref{eq:J}.
\end{proof}

\subsection{Principal parts}
Let $\Phi(Y)=tY+Y^q$ over $K$, and for $a\in A$ let $\Phi_a$ be the
corresponding Carlitz action with $\theta$ replaced by $t$.  Note that
$\Phi_a(z^{1/Q})=C_a(z)^{1/Q}$.

\begin{proposition}\label{prop:principal}
Assume that
\begin{equation}\label{eq:escape}
  \textstyle\sum_i\Phi_{a_i}(w_{0,i})\notin\cO\qquad\text{for every nonzero }
  a\in A^n .
\end{equation}
Then no nonconstant $P\in K[Y]$ has a zero in $w_r+\cO^n$ for any $r\ge0$;
equivalently, $|P(w_0)|>1$ for every nonconstant $P\in K[Y]$.
\end{proposition}

\begin{proof}
\emph{Two facts on closed balls.}  (i) If $Q_0\in K[Y]$ is nonconstant and
$|Q_0(x)|\le1$, then $Q_0$ has a zero in $x+\cO^n$: choose $v\in K^n$ on
which the highest form of $Q_0$ does not vanish; $Q_0(x+Tv)$ has leading
coefficient of norm $1$ and constant term of norm at most $1$, so it has a
root of norm at most $1$.  (ii) Write $Q_0(x+Z)=\sum_\nu d_\nu Z^\nu$.  Then
$Q_0$ has a zero in $x+\cO^n$ if and only if $|d_0|\le\max_{\nu\ne0}|d_\nu|$:
necessity is clear; for sufficiency choose a direction $c\in\cO^n$ whose
residue avoids cancellation among the terms of maximal norm in the relevant
degree, and apply the Newton polygon to $Q_0(x+cT)$.  The same holds for
balls of radius $\eta>1$ with factors $\eta^{|\nu|}$, and these conditions
are closed as $\eta\downarrow1$.

By (ii), \eqref{eq:approx} and~\eqref{eq:translate}, if $P$ has a zero in
$w_r+\cO^n$ then for every large $m$ and every $c\in\Fq$ it has a zero in
$w_r+cw_{r+m}+\cO^n$: the ball criterion at the centre $p^{(r)}_J$ of radius
$\eta$ is transported by $\gamma$ to the centre $p^{(r)}_J+cp^{(r+m)}_{J-m}$,
and we let $J\to\infty$ and $\eta\downarrow1$.

Suppose the proposition fails, and among the nonconstant $P\in K[Y]$ with a
zero in some $w_r+\cO^n$ choose one of minimal degree $D$, with a zero $x$.
By the previous paragraph there are zeros $x+\Delta_m$ with $\Delta_m\equiv
w_{r+m}\pmod{\cO^n}$ and $\|\Delta_m\|=\rho^{q^{-r-m}}\to1$; here
$\rho=\|w_0\|>1$ by~\eqref{eq:escape} with $a$ a unit vector.  Write
$P(x+Z)-P(x)=\sum_{\nu\ne0}d_\nu Z^\nu$.  If $M=\max_{\nu\ne0}|d_\nu|>1$,
divide by a coefficient of norm $M$ and reduce: the result $Q_0\in K[Z]$ is
nonzero without constant term, of degree less than $D$ (the degree-$D$
coefficients of $P$ have norm at most $1$), and $|Q_0(\Delta_m)|\le\eta'
\|\Delta_m\|^D<1$ for some $\eta'<1$ and large $m$; by (i), $Q_0$ has a zero
in $w_{r+m}+\cO^n$, contradicting minimality.  So every positive-order Hasse
derivative of $P$ has norm at most $1$ at $x$, and by (i) and minimality
each is constant.  Hence $P=b+A_P$ with $A_P(X)=\sum_{i,j}b_{ij}X_i^{p^j}$
additive: a polynomial all of whose Hasse derivatives of positive order are constant is a constant plus an additive polynomial (a monomial $Y^\mu$ with two nonzero exponents has the nonconstant derivative $D^{(\mu_ie_i)}$, and $\binom kj\equiv0\bmod p$ for all $0<j<k$ forces $k=p^a$).

Subtracting the equations at $x$ and at the zeros in
$w_r+cw_{r+m}+\cO^n$ shows that $A_P(cw_s)\in\cO$ for all $c\in\Fq$ and all
large $s$.  Splitting the exponents $p^j$ by their class modulo
$[\Fq:\Fp]$ and using the linear independence of the maps $c\mapsto c^{p^a}$
on $\Fq$, and then taking a fixed $p$-power root (which preserves $\cO$),
we obtain a nonzero row $\mathbf B=(\mathbf B_1,\dots,\mathbf B_n)$ of
$q$-additive polynomials over $K$ with $\mathbf B(w_s)\in\cO$ for all large
$s$.  The set $\mathcal R$ of such rows is stable under left multiplication
by $K\{\tau\}$ and, by~\eqref{eq:wrec}, under right composition with
$\Phi$.  Choose $\mathbf B\in\mathcal R\setminus\{0\}$ with the fewest
nonzero components and, among those, with $\mathbf B_1\ne0$ of least
$\tau$-degree.  Division gives $\mathbf B_1\Phi=D_0\mathbf B_1+R$ with
$\deg R<\deg\mathbf B_1$, and $\mathbf B\Phi-D_0\mathbf B\in\mathcal R$ has
smaller support or smaller first degree, so it is $0$.  Some component of
$\mathbf B$ has nonzero $\tau^0$-coefficient (otherwise divide on the left by
$\tau$).  Comparing linear coefficients and degrees gives $D_0=t+\alpha\tau$
with $\alpha\ne0$, and after scaling the row commutes with $\Phi$ componentwise.
The centralizer of $\Phi=t+\tau$ in $K\{\tau\}$ is $\Fq[\Phi]$ (the leading
coefficient of a commuting element is fixed by the $q$-th power; subtract
the corresponding power of $\Phi$ and induct).  So
$\mathbf B=(\Phi_{a_1},\dots,\Phi_{a_n})$ with $0\ne a\in A^n$ and
$\sum_i\Phi_{a_i}(w_{s,i})\in\cO$ for large $s$; applying $\Phi^s$
and~\eqref{eq:wrec} gives $\sum_i\Phi_{a_i}(w_{0,i})\in\cO$,
contradicting~\eqref{eq:escape}.  The equivalence with $|P(w_0)|>1$ is fact
(i).
\end{proof}

\section{An arithmetic obstruction}
\label{sec:height}

Let $F/k$ be finitely generated, with fixed generators over $\Fq$.  For
$z\in F$ let $\comp(z)$ be the least $L$ such that $z=P(g)/R(g)$ with
polynomials $P,R$ over $\Fq$ of degree at most $L$ in the generators $g$.

\begin{theorem}\label{thm:heightA}
Let $u_1,\dots,u_l\in F$ be $A$-linearly independent modulo Carlitz torsion,
and fix $n$, $D$, $s$ and a finite set $\Xi\subseteq F^n$.  There is $C_0$
such that the following holds.  Let $a_{ij}\in A$, let
$y_i=\sum_jC_{a_{ij}}(u_j)+\xi_i$ with $\xi\in\Xi$, and let $P_1,\dots,P_s\in
F[Y_1,\dots,Y_n]$ have degrees at most $D$ and highest homogeneous parts
satisfying~\eqref{eq:J}, with $P_i(y)=0$ for all $i$.  Then
\[
  q^{\max_{i,j}\deg a_{ij}}\le C_0\Bigl(1+\max_{i,\nu}\comp\bigl(
  \mathrm{coeff}_{Y^\nu}P_i\bigr)\Bigr),
\]
where zero entries $a_{ij}$ are ignored in the maximum.
\end{theorem}

\subsection{Canonical heights}
Choose a normal projective model of $F$ over its finite constant field and a
polarization, and let $v$ run over the prime divisors, with degrees $n_v$
and normalized absolute values $|\cdot|_v$.  For $z\in F$ let
\[
  \lambda_v(z)=\lim_{j\to\infty}q^{-j}\log^+|C_{\theta^j}(z)|_v,\qquad
  \widehat h(z)=\sum_vn_v\lambda_v(z).
\]
At each $v$, $\log^+|\theta z+z^q|_v-q\log^+|z|_v$ is bounded, and is $0$ if
$|\theta|_v\le1$; summing the telescoping differences shows that the limit
exists, that $\lambda_v(z)=\log^+|z|_v+O_v(1)$ with zero error where
$|\theta|_v\le1$, that $\lambda_v(C_az)=q^{\deg a}\lambda_v(z)$ for $a\ne0$,
and that $\lambda_v(z+z')\le\max(\lambda_v(z),\lambda_v(z'))$.  For the
scaling law: since $C_a$ commutes with $C_{\theta^j}$ and, by the
ultrametric inequality, $\log^+|C_a(w)|_v=q^{\deg a}\log^+|w|_v+O_{v,a}(1)$,
we get $\lambda_v(C_az)=\lim_jq^{-j}\log^+|C_a(C_{\theta^j}z)|_v
=q^{\deg a}\lambda_v(z)$.  When the residue field of $v$ is finite,
$-\lambda_v$ is, up to a positive factor, the canonical local function of
Poonen \cite[\S3, Propositions~1--3 and Corollary~1]{Poo95}.  Let $S$ be
the finite set of poles of $\theta,u_1,\dots,u_l$.  Elements of $F$ whose
poles lie in $S$ and whose height is bounded form a finite set, since
functions with poles bounded by a fixed divisor form a finite-dimensional
vector space over the finite constant field.  If $\widehat h(z)=0$ and the
poles of $z$ lie in $S$, the iterates $C_{\theta^j}(z)$ form a finite set, so
$z$ is torsion.

\begin{lemma}\label{lem:normcomp}
There is $c>0$ with $\widehat h\bigl(\sum_jC_{a_j}(u_j)\bigr)\ge c\max_j
|a_j|_\infty$ for every $a\in A^l$.
\end{lemma}

\begin{proof}
Put $\mathcal N(a)=\widehat h(\sum_jC_{a_j}(u_j))$.  It is subadditive,
satisfies $\mathcal N(ba)=|b|_\infty\mathcal N(a)$, and $\mathcal N(a)\le
C\max_j|a_j|_\infty$; so $\mathcal N(a/b)=\mathcal N(a)/|b|_\infty$ defines a
seminorm on $k^l$, which extends by continuity to $\ki^l$.  If $\mathcal
N(v)=0$ with $v\ne0$, the polynomial parts $a^{(j)}$ of the coordinates of
$\theta^jv$ are infinitely many distinct rows with $\mathcal N(a^{(j)})$
bounded; their images are distinct by independence, have poles in $S$, and
have bounded height, which is impossible.  So $\mathcal N$ is a norm on
$\ki^l$, bounded below on the compact unit sphere.
\end{proof}

\subsection{Low-complexity coefficients}
Fix a prime divisor $v$ of $F$, a uniformizer $z$, and $d_1,\dots,d_a\in F$
lifting a transcendence basis of the residue field $\kappa_v$ over
$\mathbb F_{q'}$, the algebraic closure of $\Fq$ in $F$ (the residue field is
algebraic over $\mathbb F_{q'}(\bar d)$ because its constant field is
algebraic over $\mathbb F_{q'}$).  Then $F$ is finite over
$F_*=\mathbb F_{q'}(z,d_1,\dots,d_a)$, and $v$ restricts to the $z$-adic
valuation of $F_*$.  Let $\Omega$ be the completion of an algebraic closure
of $F_v$, and form $\cM$ as in Section~\ref{sec:moving}.

\begin{lemma}\label{lem:lowcomp}
Let $f_N\in F^\times$ with $\comp(f_N)=L_N=o(Q)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $|v(f_N)|=O(L_N+1)$.
\item For finitely many such sequences $f_{\nu,N}$, indexed by distinct
  multi-indices $\nu$, the valuation of $\sum_\nu d^{Q\nu}f_{\nu,N}$ equals
  the least valuation of its nonzero summands, for all large $N$.
\item The subfield of $\cM$ generated by the elements $[f_N^{1/Q}]$ of this
  kind, by $t=[\theta^{1/Q}]$, and by the diagonal algebraic closure
  $K_{\mathrm{diag}}$ of $\mathbb F_{q'}(d_1,\dots,d_a)$ is trivially valued;
  $K_{\mathrm{diag}}$ is a coefficient field of $\Omega$; and $t$ is
  transcendental over $K_{\mathrm{diag}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In a fixed basis of $F/F_*$, multiplication by an element of complexity
$L$ has a matrix whose entries are rational functions in $(z,d)$ of degree
$O(L+1)$.  Its characteristic polynomial, with denominators cleared, has
bounded degree in the unknown and coefficients in $\mathbb F_{q'}[z,d]$ of
degree $O(L+1)$, whose $z$-adic valuations are therefore $O(L+1)$ when
nonzero; the Newton polygon gives~(a).  Substituting $f=z^{v(f)}f'$, dividing
by the least $z$-power and reducing shows that the residue $r$ of
$z^{-v(f_N)}f_N$ is a root of a nonzero polynomial of bounded degree with
coefficients in $\mathbb F_{q'}[\bar d]$ of degree $O(L_N+1)$.

(b) Suppose the summands of least valuation $\mu$ cancel; then
$\sum_\nu\bar d^{Q\nu}r_\nu=0$, where the $r_\nu$ are the nonzero residues
of $z^{-\mu}f_{\nu,N}$.  By~(a) each $r_\nu$ is a root of a polynomial
$\varrho_\nu\in\mathbb F_{q'}[\bar d][X]$ of bounded degree, with
coefficients of degree $O(L_N+1)$; remove a power of $X$ so that $0$ is not
a root.  Let $F_0=\mathbb F_{q'}(\bar d)$, let $\mathcal R=\bigotimes_\nu
F_0[X_\nu]/(\varrho_\nu)$, and let
\[
  \Psi(U)=c\,N_{\mathcal R/F_0}\Bigl(\sum_\nu U^\nu X_\nu\Bigr)\in F_0[U],
\]
the norm form of $\mathcal R$, with $c$ a power of $\prod_\nu
\mathrm{lead}(\varrho_\nu)$ chosen to clear denominators.  In the monomial
basis of $\mathcal R$ multiplication by $X_\nu$ is given by a companion
matrix, so $\Psi\in\mathbb F_{q'}[\bar d][U]$ has bounded $U$-degree and
coefficients of degree $O(L_N+1)$.  Over an algebraic closure, $\Psi$ is up
to the constant $c$ the product of $\sum_\nu U^\nu\zeta_\nu$ over all tuples
$(\zeta_\nu)$ of roots of the $\varrho_\nu$, counted with multiplicity; every
factor is nonzero, and the factor with $\zeta_\nu=r_\nu$ vanishes at
$U=\bar d^{\,Q}$.  So $\Psi\ne0$ and $\Psi(\bar d^{\,Q})=0$.  For large $N$
the degree $O(L_N+1)$ is less than $Q$, so the monomials of the terms
$\psi_\mu(\bar d)\bar d^{\,Q\mu}$ of $\Psi(\bar d^{\,Q})$ lie in the disjoint
boxes $Q\mu+[0,Q)^a$, and the algebraic independence of the $\bar d_i$
forces $\Psi=0$, a contradiction.

(c) Let $g$ be a polynomial in the diagonal $d_i$ and finitely many chosen
roots $[f_{k,N}^{1/Q}]$.  Then $g^Q$ is a sum as in~(b), after collecting
equal multi-indices, of elements of complexity $o(Q)$; if it is nonzero on a
set in $\cU$ its valuation is $o(Q)$ by (a) and (b), so $|g|=1$.  Hence the
ring generated is trivially valued, and so is its fraction field, together
with $t$ ($\theta$ has bounded complexity) and with $K_{\mathrm{diag}}$,
which is algebraic over it.  The residue field of $\Omega$ is the algebraic
closure of that of $F_v$, which is algebraic over $\mathbb F_{q'}(\bar d)$,
so $K_{\mathrm{diag}}$ is a coefficient field of $\Omega$.  If $t$ were
algebraic over $K_{\mathrm{diag}}$, a nonzero relation $\sum_\mu c_\mu(d)t^\mu=0$
with $c_\mu\in\mathbb F_{q'}[d]$ would, after raising to the $Q$-th power,
give a sum as in~(b) whose coefficients are fixed nonzero polynomials in the
transcendental $\theta$, of bounded valuation; it cannot tend to $0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:heightA}}
If all $a_{ij}$ vanish there is nothing to prove.  Replacing $P_i$ by $P_i(Y+\xi)$ changes the complexity of the coefficients
by at most a bounded factor and a bounded additive amount, and leaves
highest forms unchanged, so we may take $\xi=0$.  Suppose the
theorem fails.  Then there are data with $N=\max\deg a_{ij}\to\infty$ and
$L_N=1+\max\comp(\mathrm{coeff}\,P_{i,N})=o(q^N)$.  By
Lemma~\ref{lem:normcomp} some $y_{i,N}$ has $\widehat h(y_{i,N})\ge cq^N$;
only the places of $S$ contribute, so on a subsequence a fixed $v\in S$ has
$\max_i\log^+|y_{i,N}|_v\gg q^N$, while $\log^+|y_{i,N}|_v=O(q^N)$ always.
Form $\cM$ over the completed algebraic closure $\Omega$ of $F_v$ with an
ultrafilter on this subsequence, and let $w_0=[y_N^{1/Q}]$, the moving-scale
observation of Section~\ref{sec:moving}; then $\|w_0\|>1$.  On a set in
$\cU$ the degrees and the patterns of vanishing coefficients of the
$P_{i,N}$ are constant.  Let $P_i^*$ be the polynomial whose coefficients
are the classes of the $Q$-th roots of those of $P_{i,N}$.  By
Lemma~\ref{lem:lowcomp}(c) these coefficients, $t$ and $K_{\mathrm{diag}}$
generate a trivially valued field; its perfect closure in $\cM$, purely
inseparable over it and hence still trivially valued, extends to a
coefficient field $K$ (Section~\ref{sec:moving}), so that~\eqref{eq:star}
holds.  Since $Q$-th roots commute with field
operations, $P_i^*(w_0)=[P_{i,N}(y_N)^{1/Q}]=0$.

It remains to see that the highest forms of the $P_i^*$
satisfy~\eqref{eq:J}.  For fixed degrees and vanishing patterns,
\eqref{eq:J} is a finite Boolean combination of existential conditions on
the coefficients with parameters in $\Fq$ (one for each of the finitely many
$\Fq$-rational subspaces).  It holds for the $P_{i,N}$ over $\overline F$, so
by \L o\'s's theorem it holds for their classes in the ultraproduct
$\prod_{\cU}\overline F$, and, applying the ultraproduct of the
automorphisms $c\mapsto c^{1/Q}$, for the classes of the rooted
coefficients.  The map from the field generated by these classes to $\cM$,
induced by taking limits, is a field embedding, because by
Lemma~\ref{lem:lowcomp}(c) every nonzero element maps to an element of norm
$1$; it extends to an embedding of the algebraic closure of this field in
$\prod_\cU\overline F$ into $\cM$, and, by model completeness of
algebraically closed fields, \eqref{eq:J} holds in the first algebraic
closure because it holds in $\prod_\cU\overline F$, and passes along the
extended embedding to $\cM$ and to $K$.  So the
$P_i^*$ satisfy~\eqref{eq:J}, and $P_i^*(w_0)=0$ with $\|w_0\|>1$
contradicts Lemma~\ref{lem:angular}.
\qed

\section{Bounded denominators}
\label{sec:kummer}

Let $F/k$ be finitely generated, $u_1,\dots,u_l\in F$ independent modulo
torsion, $F_{\mathrm{tor}}$ the field obtained by adjoining all Carlitz
torsion, and $H\subseteq\Ahat^{\,l}$ the closed image of the action of
$\Gal(\overline F/F_{\mathrm{tor}})$ on compatible systems of division
points of the $u_j$ (computed with fixed compatible systems of generators
$\zeta_a$ of $C[a]$ over $A/a$ and of division points of the $u_j$).

\begin{lemma}\label{lem:kummer}
There is a nonzero $b\in A$ with $b\Ahat^{\,l}\subseteq H$.
\end{lemma}

\begin{proof}
The image $\mathcal U$ of the cyclotomic action is open by~\ref{C2}, and $H$
is stable under multiplication by $\mathcal U$.  The differences of
elements of $\mathcal U$ contain $b_1\Ahat$ for some $b_1\ne0$: take a
principal congruence subgroup of suitable level, enlarged to include the
finitely many primes with residue field of size $2$, and note that locally
outside the level every element is a difference of two units when the
residue field has more than two elements.  Hence $b_1H_0\subseteq H$ for the
closed $\Ahat$-span $H_0$ of $H$.  Choose $g\in\mathcal U$ with $g-1$
generating $b_2\Ahat$; for a cocycle $f$ of the abelian group $\mathcal U$
the identity $(g-1)f(h)=(h-1)f(g)$ shows that $b_2$ kills the first
cohomology with finite torsion coefficients.  The saturation of the
$A$-span of the $u_j$ modulo torsion has finite index: if $C_a(z)=
\sum_jC_{c_j}(u_j)$ plus torsion, reduce $z$ by $A$-combinations of the
$u_j$ until $\deg c_j<\deg a$; the reduced $z$ has bounded canonical height
and poles in a fixed finite set, so it lies in a finite set.  Let $b_3$
annihilate the saturation quotient.  If $c\in(A/a)^l$ annihilates
$H_0\bmod a$, an $a$-division point of $\sum C_{c_j}(u_j)$ lies in
$F_{\mathrm{tor}}$; the cohomological bound gives an $F$-rational
$a$-division point of its $b_2$-multiple, and then $a\mid b_2b_3c_j$ for all
$j$.  By duality of finite $A/a$-modules, $b_2b_3(A/a)^l\subseteq H_0\bmod a$
for every $a$, so $b_2b_3\Ahat^{\,l}\subseteq H_0$, and $b=b_1b_2b_3$ works.
\end{proof}

\begin{lemma}\label{lem:torsorbit}
Fix $n$, $D$ and an open subgroup $\mathcal U\subseteq\Ahat^\times$.  Let
$W\subseteq\Ga^n$ be defined by polynomials of degree at most $D$ whose
highest forms have no common nonzero $\Fq$-rational zero.  If $W$ contains a
translate of $\{[a]\xi:a\in\mathcal U\}$ for a torsion point $\xi\in\Ga^n$,
then the order of $\xi$ has norm bounded in terms of $n$, $D$ and
$\mathcal U$ only.  If $W$ contains a translate of an $A$-submodule of
torsion, its exponent is bounded in the same way.
\end{lemma}

\begin{proof}
Suppose not, with orders tending to infinity; absorb the translations into
the equations, which does not change their highest forms.  By diagonal
extraction over the countably many rows $a\in A^n$, we may assume that for
each row either $C_a(\xi)$ is a fixed torsion point or its order tends to
infinity; the rows of the first kind form a saturated submodule.  After a
unimodular change of coordinates over $A$ it is spanned by the first
coordinates, and after passing to an open subgroup these coordinates are
fixed; in the remaining $s>0$ coordinates every nonzero row has order
tending to infinity.  Identify the closure of the torsion with
$(\ki/A)^s$ by~\ref{C1}; its characters are indexed by $A^s$, via the
coefficient of $\theta^{-1}$ and a nontrivial character of $\Fq$.  The
normalized counting measures on the orbits converge weakly to Haar measure:
on a fixed nonzero character the average is that of a primitive additive
character of $A/a$ over a congruence-open subgroup of units, with the
conductor tending to infinity (averaging over the cosets of a principal
congruence subgroup contained in the group, we may take the group to be a
product of local groups); it factors over primes, vanishing at primes
outside the level for exponent at least $2$, of absolute value
$1/(|\mathfrak p|-1)$ for exponent $1$, and vanishing at primes in the level
for large conductor exponent.  The support of Haar measure is Zariski dense
in the $s$ free coordinates.  The polynomials in these coordinates obtained
from the equations have bounded degree $D'$; choose finitely many points of
the support at which evaluation of polynomials of degree at most $D'$ is
injective, a nonzero-determinant condition that is open, and use weak
convergence to find such points on every late orbit.  So each restricted
equation vanishes identically, and $W$ contains a translate of a
positive-dimensional Carlitz submodule, hence a curve $T\mapsto
\beta+(C_{c_1}(T),\dots,C_{c_n}(T))$ with some $c_i\ne0$.  Its direction at
infinity is the nonzero $\Fq$-vector of leading coefficients of the $c_i$ of
maximal degree, and every highest form vanishes there, a contradiction.  For
a torsion submodule of unbounded exponent, apply this to elements of
unbounded order with $\mathcal U=\Ahat^\times$.
\end{proof}

\begin{proposition}\label{prop:denominators}
Let $y\in\overline F^{\,n}$ have coordinates in the divisible hull, including
torsion, of the module generated by the $u_j$, and let $y$ lie on a variety
$W$ defined over $F$ by polynomials of degree at most $D$ whose highest forms
satisfy~\eqref{eq:J-rational}.  Then there are a nonzero $b\in A$, fixed
$b$-division points $v_j$ of the $u_j$ and a finite set $\mathcal T$ of
torsion vectors, depending only on $F$, $u$, $n$ and $D$, with
\[
  y_i=\sum_jC_{a_{ij}}(v_j)+\xi_i,\qquad a_{ij}\in A,\quad\xi\in\mathcal T .
\]
\end{proposition}

\begin{proof}
Write the non-torsion coefficient matrix of $y$ as $(a_{ij}/a)$ over $k$.
Since $W$ is defined over $F$, the conjugates of $y$ over $F_{\mathrm{tor}}$
lie on $W$; by Lemma~\ref{lem:kummer} their differences from $y$ include
the torsion submodule obtained by applying the coefficient matrix to
$b\Ahat^{\,l}$.  If some entry had reduced denominator of unbounded norm,
this submodule would have unbounded exponent, contrary to
Lemma~\ref{lem:torsorbit}.  After clearing the resulting bounded
denominators and fixing division points $v_j$ (a fixed finite extension of
$F$), the remaining torsion vector has a Galois orbit under an open
cyclotomic group, so Lemma~\ref{lem:torsorbit} bounds its order, and there
are finitely many possibilities.
\end{proof}

\section{Strong exponential closedness}
\label{sec:strong}

\subsection{Standing hypotheses}
\label{subsec:standing}
In this section $X\subseteq\Ga^n$ is an irreducible variety over $\Ci$ of
dimension $d\ge1$, $V\subseteq X\times\Ga^n$ is an irreducible variety of
dimension $n$, dominant over $X$, and $P_1,\dots,P_s$ are polynomials in $Y$
whose coefficients are regular functions on an open subset of $X$; $X_{\rm
bad}\subseteq X$ is finite.  We assume:
\begin{enumerate}[label=(S\arabic*),leftmargin=*]
\item\label{S1} $a\cdot x$ is nonconstant on $X$ for every nonzero $a\in
  A^n$, and $X$ contains no affine line whose direction lies in $k^n$;
\item\label{S2} for $x\in X\setminus X_{\rm bad}$ the coefficients are
  regular at $x$, the fibre is $V_x=\{y:P_i(x,y)=0\ \forall i\}$, the highest
  $Y$-forms $G_{i,x}$ of the $P_i(x,\cdot)$ have constant degrees and
  satisfy~\eqref{eq:J}, and their common zero set $Z_x$ satisfies
  $\dim(Z_x\cap L)\le\max(0,\dim L-d)$ for every $\Fq$-rational linear
  subspace $L$.
\end{enumerate}
A field of definition of these data is a subfield of $\Ci$ over which $X$,
$V$, the $P_i$ and $X_{\rm bad}$ are defined.

\begin{lemma}[Finite strong hull]\label{lem:hull}
Assume Hypothesis~\ref{hyp:SP}, and let $F_0$ be a finitely generated field.
There are $k$-linearly independent $d_0=\pit,d_1,\dots,d_l\in\Ci$ and a
finitely generated field $F\supseteq F_0(d,e(d))$, algebraic over
$k(d,e(d))$, such that, with $\mathsf D=\sum_jkd_j$,
\begin{equation}\label{eq:hull}
  \trdeg_FF\bigl(x,e(x)\bigr)\ge\dim_k\bigl((\mathsf D+\textstyle\sum_ikx_i)/
  \mathsf D\bigr)\qquad(x\in\Ci^n).
\end{equation}
Moreover $e(d_1),\dots,e(d_l)$ are $A$-independent modulo torsion.
\end{lemma}

\begin{proof}
For a finite tuple $b$ put $\delta(b)=\trdeg_kk(b,e(b))-\dim_k(\sum kb_i)$,
a nonnegative integer by Hypothesis~\ref{hyp:SP}.  Let $b_0$ consist of
$\pit$ and generators of $F_0$, choose an extension $b$ of $b_0$ minimizing
$\delta$, and let $d$ be a $k$-basis of $\sum kb_i$ containing $\pit$; by the
Carlitz division equations $\delta(d)=\delta(b)$ and $k(b,e(b))$ is
algebraic over $k(d,e(d))$.  Put $F=k(b,e(b),e(d))$; it is finitely
generated, contains $F_0(d,e(d))$, and is algebraic over $k(b,e(b))$ and
over $k(d,e(d))$.  Minimality of $\delta$ under the extension of $b$ by $x$
gives~\eqref{eq:hull} with $k(b,e(b))$ in place of $F$, and the transcendence
degree does not change under the algebraic extension $F/k(b,e(b))$.  A relation
$\sum_jC_{a_j}(e(d_j))=$ torsion with $a\ne0$ would give $\sum a_jd_j\in
k\pit+A\pit$, a $k$-linear relation among $d_0,\dots,d_l$.
\end{proof}

\begin{lemma}[Reduction to full dependence]\label{lem:reduce}
Assume Hypothesis~\ref{hyp:SP} and \ref{S1}--\ref{S2}, and let $F,\mathsf D$
be as in Lemma~\textup{\ref{lem:hull}} for a finitely generated field of
definition $F_0$.  Every graph point $(x,e(x))\in V$ with $x\notin X_{\rm
bad}$ either is generic in $V$ over $F$ or satisfies $x\in\mathsf D^n$.
\end{lemma}

\begin{proof}
Let $r=n-\dim_k((\mathsf D+\sum kx_i)/\mathsf D)$.  If $r=0$, \eqref{eq:hull}
gives $\trdeg_FF(x,e(x))\ge n=\dim V$.  Let $1\le r<n$, and choose an
$r\times n$ matrix $M$ over $A$ of rank $r$ with $Mx\in\mathsf D^r$.  Row
operations over $A$ preserve this; if the leading coefficient vectors of the
rows (the coefficients of the top power of $\theta$ in each row) are
$\Fq$-dependent, adding $\theta$-power multiples of other rows to a row of
maximal degree among those in the dependence lowers the sum of the row
degrees, and no row becomes zero.  So we may assume these vectors
$\ell_1,\dots,\ell_r\in\Fq^n$ are independent; then the highest form of the
$k$-th Carlitz observation $C_{M_k}(y)$ is $\ell_k(y)^{q^{e_k}}$.  By~\ref{S1}
the set $X\cap\{Mx'=Mx\}$ has dimension $h\le\min(d-1,n-r-1)$: it is a proper
subset of $X$, and if a component had dimension $n-r$ it would be a
$k$-rational affine space inside $X$.  Since $Mx\in\mathsf D^r\subseteq F^r$,
$\trdeg_FF(x)\le h$.  The output $y=e(x)$ lies on
$W=V_x\cap\{C_My'=e(Mx)\}$, whose cone at infinity lies in $Z_x\cap L$ with
$L=\{\ell_1=\dots=\ell_r=0\}$ of dimension $n-r$, and $e(Mx)$ is algebraic
over $F$.  An affine variety of positive dimension has the same dimension as
its cone at infinity, so by~\ref{S2} $\dim W\le\max(0,n-r-d)$.  Hence
$\trdeg_FF(x,y)\le h+\max(0,n-d-r)<n-r$ (use $h\le d-1$ if $r\le n-d$ and
$h\le n-r-1$ otherwise), contradicting~\eqref{eq:hull}.  So $r=n$, that is,
$x\in\mathsf D^n$.
\end{proof}

\begin{lemma}[The non-period part]\label{lem:nonperiod}
In the situation of Lemma~\textup{\ref{lem:reduce}} there are elements
$d'_1,\dots,d'_l\in\mathsf D$, a finite set $\mathcal T'\subseteq(k\pit)^n$
and constants $C'$, $B$ such that every graph point $(x,e(x))\in V$ with
$x\in\mathsf D^n\setminus X_{\rm bad}$ and $\|x\|\le R$ has the form
\[
  x_i=\sum_ja_{ij}d'_j+c_i+\pit b_i,\qquad a_{ij},b_i\in A,\quad
  c\in\mathcal T',\quad\deg a_{ij}\le C'+\log_q(2+\log^+R).
\]
In particular, for $R\ge2$, the vectors $x-\pit b$ occurring take
$O((2+\log R)^B)$ values, each of norm $O(\log R)$.
\end{lemma}

\begin{proof}
For $x\in\mathsf D^n$ the coordinates of $y=e(x)$ lie in the divisible hull,
including torsion, of the module generated by $u_j=e(d_j)$, $1\le j\le l$,
which are independent modulo torsion; and $y\in V_x$, a variety defined over
$F$ (as $x\in F^n$) by polynomials of bounded degree whose highest forms
satisfy~\eqref{eq:J}, hence~\eqref{eq:J-rational}.  Proposition~\ref{prop:denominators}
gives $b_0\in A$, division points $v_j$ and a finite set $\mathcal T$ with
$y_i=\sum_jC_{a_{ij}}(v_j)+\xi_i$.  Choose $d'_j$ with $e(d'_j)=v_j$; then
$b_0d'_j-d_j\in\pit A$, so $d'_j\in\mathsf D$; choose $c_i\in k\pit$ with
$e(c_i)=\xi_i$.  Then $x_i-\sum_ja_{ij}d'_j-c_i\in\ker e=\pit A$.  Let
$N=\max\deg a_{ij}$.  If $\|x\|\le R$, the ultrametric inequality gives
$\deg b_i\le O(1)+\max(N,\log_q^+R)$, whatever cancellation occurs among the
other terms.  Over the finitely generated field $F'=F(v,\mathcal T,\pit)$,
with fixed generators, the coefficients of the polynomials $P_i(x,Y+\xi)$
therefore have complexity $O(1+N+\log^+R)$, and their highest forms
satisfy~\eqref{eq:J}.  Theorem~\ref{thm:heightA}, applied to $v$ and the
translates by $\mathcal T$, gives $q^N\le C(1+N+\log^+R)$, hence the bound
on $N$; the number of matrices $(a_{ij})$ of degree at most $N$ is
$q^{nl(N+1)}=O((2+\log R)^{nl})$.
\end{proof}

\begin{lemma}[Lattice points]\label{lem:lattice}
Let $X\subseteq\Ci^n$ be irreducible of dimension $d\ge1$, containing no
affine line with direction in $k^n$, and let $C\ge1$.  Uniformly for $c\in
\Ci^n$ with $\|c\|\le CR$,
\[
  \#\{x\in X\cap(c+\pit A^n):\|x\|\le R\}\ll_{X,C}R^{d-1/4}\qquad(R\ge2).
\]
\end{lemma}

\begin{proof}
\emph{Reduction to curves.}  Choose $d-1$ linear forms over $A$ cutting the
projective set of directions at infinity of $X$, of dimension at most $d-1$,
successively down to dimension at most $0$; then every fibre of their joint
map $\ell$ on $X$ has dimension at most $1$.  On $X\cap(c+\pit A^n)$ the
values $\ell(x)\in\ell(c)+\pit A^{d-1}$ of norm $O(R)$ take $O(R^{d-1})$
values, and each fibre has boundedly many components of bounded degree, none
of them a line with direction in $k^n$.  A line with direction outside
$k^n$ contains at most one point of $c+\pit A^n$.  So it suffices to show
that an irreducible nonlinear curve $Y$ of bounded degree has
$O(R^{3/4})$ points of $c+\pit A^n$ of norm at most $R$, uniformly.

\emph{Plane curves.}  Write $x=c+\pit\xi$ with $\xi\in A^n$, $\|\xi\|\le C'R$.
Choose coordinates $\xi_1$, nonconstant on the curve, and $\xi_2$, not affine
linear in $\xi_1$ on it; the projection to $(\xi_1,\xi_2)$ maps the curve
with fibres of bounded size onto an irreducible plane curve $C'$ of degree
$\Delta\ge2$, $\Delta$ bounded.  Suppose $C'$ has more than $\Delta^2$ points in
$A^2$ of norm $O(R)$.  By B\'ezout every curve of degree at most $\Delta$
through them contains $C'$, so the equation of $C'$ spans the kernel of the
evaluation matrix of the monomials of degree at most $\Delta$ at these points;
that matrix has entries in $A$, so by Cramer's rule $C'$ has an equation
$f\in A[X_1,X_2]$, absolutely irreducible, with coefficients of degree
$O(1+\log R)$.  Some partial derivative $g=\partial_jf$ is nonzero: otherwise every monomial
of $f$ would be a monomial in $X_1^p,X_2^p$, and $f$ would be a $p$-th power
in $\Ci[X_1,X_2]$, contrary to irreducibility.  As $\deg_{X_j}g<
\deg_{X_j}f$, $f$ does not divide $g$; as $f$ is irreducible, $f$ and $g$
have no common factor of positive degree in $k[X_1,X_2]$.

\emph{A coprimality certificate.}  Write $\mathcal P_e$ for the polynomials
of total degree at most $e$ over a field $\mathbb K$.  For $\phi,\gamma\in
\mathbb K[X_1,X_2]$ of total degrees at most $\Delta$ and $\Delta-1$
consider
\[
  \Phi_{\phi,\gamma}\colon\mathcal P_{\Delta-2}\times\mathcal P_{\Delta-1}
  \longrightarrow\mathcal P_{2\Delta-2},\qquad(G,H)\longmapsto G\phi-
  H\gamma ,
\]
from a space of dimension $\Delta^2$.  (a) If $\phi$ and $\gamma$ are
nonzero with no common factor of positive degree, and $\deg\phi=\Delta$,
then $\Phi_{\phi,\gamma}$ is injective: if $G\phi=H\gamma$ with
$(G,H)\ne0$, then $H\ne0$ (otherwise $G\phi=0$), and $\phi$ divides
$H\gamma$, hence $H$, so $\deg H\ge\Delta$, which is impossible.  (b)
Conversely, if $\Phi_{\phi,\gamma}$ is injective, then $\phi$ and $\gamma$
are nonzero with no common factor of positive degree: if $\phi=0$ or
$\gamma=0$, a pair $(G,0)$ or $(0,H)$ lies in the kernel (recall
$\Delta\ge2$); and if $\phi=\chi\phi'$, $\gamma=\chi\gamma'$ with
$\deg\chi\ge1$, then $(\gamma',\phi')\ne0$ lies in the kernel, as
$\deg\gamma'\le\Delta-2$ and $\deg\phi'\le\Delta-1$.

By~(a) over $k$, $\Phi_{f,g}$ is injective.  Its matrix in the monomial
bases has entries in $A$, coefficients of $f$ and integer multiples of
them, of degree $O(1+\log R)$, so some $\Delta^2\times\Delta^2$ minor
$\mu\in A$ is nonzero, of degree $O_\Delta(1+\log R)$.  If the prime $P$
does not divide $\mu$, the matrix of $\Phi_{\bar f,\bar g}$ over
$\overline{A/P}$, for the reductions $\bar f=f\bmod P$ and $\bar g=
\partial_j\bar f$, has the nonzero minor $\mu\bmod P$; so $\Phi_{\bar f,
\bar g}$ is injective, and by~(b) $\bar f$ and $\partial_j\bar f$ have no
common factor over $\overline{A/P}$.  Their projective closures then have
no common component, and B\'ezout's theorem \cite[Thm.~6.37]{Mil24}, in which
every common point counts with multiplicity at least $1$, shows that $\bar
f$ and $\partial_j\bar f$ have at most $\Delta(\Delta-1)$ common zeros in
$\overline{A/P}{}^2$.

A nonzero top coefficient $c_{\rm top}\in A$ of $f$ also has degree
$O(1+\log R)$.  The number of monic irreducible $P\in A$ of degree $s$ is at
least $q^s/(2s)$ for large $s$, which exceeds the number $O_\Delta(1)$ of
those dividing $\mu c_{\rm top}$ (at most $\deg(\mu c_{\rm top})/s$); so there
is such a $P$, dividing neither $\mu$ nor $c_{\rm top}$, with $s=\lceil
\frac34\log_qR\rceil+s_0$.  Then $\bar f$ has degree $\Delta$ and at most
$\Delta|P|$ zeros over $A/P$, and its singular zeros, where $\bar f$,
$\partial_1\bar f$ and $\partial_2\bar f$ vanish, are common zeros of $\bar
f$ and $\partial_j\bar f$; there are at most $\Delta(\Delta-1)$ of them.

\emph{Smooth classes.}  Let three points $\xi^{(1)},\xi^{(2)},\xi^{(3)}$ of
$C'(A)$ reduce to one smooth zero of $f\bmod P$, say with $\partial_2f$ a
unit there.  By Hensel's lemma over the $P$-adic completion, $\xi_2=
\varphi(\xi_1)$ on that residue class for a power series $\varphi$ with
integral coefficients in $X_1-\xi^{(1)}_1$.  Subtracting from the third
column of $\bigl(1,\xi^{(i)}_1,\xi^{(i)}_2\bigr)_{i}$ the constant and linear
terms of $\varphi$ leaves $\psi(t_i)$ with $t_i=\xi^{(i)}_1-\xi^{(1)}_1\in PA_P$
and $\psi\in T^2A_P[[T]]$, so the determinant is $t_2\psi(t_3)-t_3\psi(t_2)$,
divisible by $P^3$.  It lies in $A$ and has degree at most $2\log_qR+O(1)$,
while $\deg P^3\ge\frac94\log_qR$; so it vanishes for large $R$.  Hence the
points of the class are collinear, and there are at most $\Delta$ of them,
since $C'$ is not a line.

\emph{Count.}  A residue class modulo $P$ contains at most $1+qC'R/|P|$
elements of $A$ of norm at most $C'R$, so each of the at most
$\Delta(\Delta-1)$ singular classes contains $O((1+R/|P|)^2)=O(R^{1/2})$
points $\xi$ with $\|\xi\|\le C'R$, and each of the at most $\Delta|P|=
O(R^{3/4})$ smooth classes contains at most $\Delta$ points.
\end{proof}

This is the determinant method of Bombieri--Pila and Heath-Brown
\cite{BP89,HB02} in an elementary function-field form; the exponent $3/4$
is not optimized.

\begin{proposition}[Few non-generic graph points]\label{prop:fewbad}
Assume Hypothesis~\ref{hyp:SP} and \ref{S1}--\ref{S2}.  For every finitely
generated field of definition $F_0$ there is $B$ such that the number of
graph points $(x,e(x))\in V$ with $\|x\|\le R$ that are not generic in $V$
over $F_0$ is $O\bigl(R^{d-1/4}(2+\log R)^B\bigr)$ for $R\ge2$.
\end{proposition}

\begin{proof}
A point generic over $F\supseteq F_0$ is generic over $F_0$.  The inputs in
$X_{\rm bad}$ give at most $|X_{\rm bad}|$ graph points.  By
Lemmas~\ref{lem:reduce} and~\ref{lem:nonperiod} the other non-generic
points have $x\in X\cap(c'+\pit A^n)$ for $O((2+\log R)^B)$ vectors $c'$ of
norm $O(\log R)$, and Lemma~\ref{lem:lattice} bounds each contribution by
$O(R^{d-1/4})$.
\end{proof}

\subsection{Graph points on input curves}
\begin{proposition}\label{prop:curvegrowth}
Let $\mathsf L=\Ci(X)$ be the function field of an irreducible curve, and let
$f_1,\dots,f_n\in\mathsf L$ be linearly independent over $k$ modulo
constants.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The analytic functions $e(f_1),\dots,e(f_n)$, on the smooth open part
  where the $f_i$ are regular, are algebraically independent over
  $\mathsf L$.
\item For every $P\in\mathsf L[Y_1,\dots,Y_n]\setminus\mathsf L$ there are a
  pole of $f$, with local parameter $h^{-1}$, and radii $H_N\to\infty$ with
  $\log\|P(f,e(f))\|_{|h|=H_N}\ge c\,H_N^{\epsilon}$ for some $c,\epsilon>0$.
\item If $P\in\mathsf L[Y]\setminus\mathsf L$ and its highest $Y$-form satisfies~\eqref{eq:J} over
  $\overline{\mathsf L}$, then at any pole at which the largest pole order
  $e$ of the $f_i$ is attained, $\log\|P(f,e(f))\|_{|h|=H_N}\ge c\,H_N^e$
  along a sequence $H_N\to\infty$.
\end{enumerate}
\end{proposition}

\begin{proof}
Pass to the smooth projective model, fix a pole with local parameter
$s=h^{-1}$, so that the $f_i$ are Laurent series in $h$ on an exterior
annulus.  Let $T$ be an element of the completed algebraic closure $\Omega$
of $\Ci(T)$, with $|T|=q^\tau$ for an irrational $\tau$; $\Omega$ has residue
field $\Fbar$, and evaluation at $h_N=\theta^{N/e}T$ computes the Gauss norm
on $|h|=|h_N|$, because distinct Laurent exponents have distinct weighted
values.  We use $\log^+|e(z)|\ll1+|z|$, which follows from
$|D_j|=q^{jq^j}$.

(c) Let $a\in\Ci^n$ be the vector of coefficients of $h^e$, and
$u=e(aT^e)\in\Omega^n$.  Then $f_i(h_N)=\theta^Na_iT^e+O(|h_N|^{e-1})$, so
$[e(f(h_N))^{1/Q}]\equiv[C_{\theta^N}(u)^{1/Q}]\pmod{\cO^n}$ in the
ultralimit $\cM$ over $\Omega$; this is the moving-scale observation with
$a_{ij,N}=\theta^N\delta_{ij}$.  For $a_i\ne0$ the number $\log_q|a_iT^e|$ is
irrational, so $e(\theta^Na_iT^e)$ has a unique dominant term, of
$\log_q$-norm at least $c_aq^N$; hence $\|w_0\|>1$.  The coefficients of $P$
and every nonzero rational function of them are nonzero rational functions
on $X$, of $\log$-norm $O(N+1)$ at $h_N$, so $c\mapsto[c(h_N)^{1/Q}]$ embeds
the field they generate, with $t$, as a trivially valued subfield of $\cM$;
with $K_{\mathrm{diag}}=\Fbar$, \eqref{eq:star} holds after passing to the
perfect closure, still trivially valued, and extending to a coefficient
field.  This embedding carries~\eqref{eq:J} over, by extension
to algebraic closures.  If $\log\|P(f,e(f))\|_{|h|=|h_N|}<\epsilon q^N$ for
every $\epsilon>0$ and all large $N$, the rooted polynomial would satisfy
$|P^*(w'_0)|\le1$ at $w'_0=[e(f(h_N))^{1/Q}]$, contrary to
Lemma~\ref{lem:angular}.  As $|h_N|^e\asymp q^N$, this is~(c).

(a) and (b), by induction on $n$.  Choose a pole, its largest order $e$ and
the leading vector $a$.  The $A$-kernel of $a$ is saturated; a matrix in
$\GL_n(A)$ transforms $f$ into a tuple whose first $l>0$ entries have
$k$-independent leading coefficients at order $e$ and whose other entries
have smaller order.  The outputs transform by an invertible polynomial map,
so we may assume this form.  Write $P$ as a polynomial in $Y_1,\dots,Y_l$
whose coefficients are polynomials in $Y_{l+1},\dots,Y_n$ over $\mathsf L$.
By induction applied to $f_{l+1},\dots,f_n$, nonzero elements of
$\mathsf L(Y_{l+1},\dots,Y_n)$ evaluated at $e(f_{l+1}),\dots,e(f_n)$ are
nonzero analytic functions, of $\log$-norm $o(q^N)$ at $h_N$ in absolute
value: at most $O(|h_N|^{e-1})$ from above by the growth bound, and at least
$-O(N+1)$ from below by a single Laurent term.  So their rooted values
generate a trivially valued field, and~\eqref{eq:star} holds with
$K_{\mathrm{diag}}=\Fbar$, after passing to the perfect closure and
extending to a coefficient field.  For $0\ne\alpha\in A^l$,
$\sum_i\Phi_{\alpha_i}(w_{0,i})=[e(\theta^Nz)^{1/Q}]$ with
$z=\sum_i\alpha_ia_iT^e\ne0$ of irrational $\log$-norm, which escapes $\cO$;
so~\eqref{eq:escape} holds.  If $P$ involves $Y_1,\dots,Y_l$, the rooted
polynomial $P^*$ is nonconstant with coefficients in $K$ and has a zero in
$w_0+\cO^l$ if $P(f,e(f))=0$, contrary to Proposition~\ref{prop:principal};
moreover, by fact~(i) in the proof of Proposition~\ref{prop:principal},
$|P^*|>1$ on all of $w_0+\cO^l$, in particular at the point $w'_0\in
w_0+\cO^l$ of rooted values of $e(f_1),\dots,e(f_l)$ at $h_N$, which gives $\log\|P(f,e(f))\|_{|h_N|}\gg q^N\asymp|h_N|^e$ along a
subsequence.  If $P$ does not involve them, apply the
induction hypothesis.  This proves (a) and (b).
\end{proof}

\begin{lemma}\label{lem:zeros}
Let $X$ be an irreducible curve whose coordinate functions are $k$-linearly
independent modulo constants, let $V\subseteq X\times\Ga^n$ be a hypersurface
over $X$ with generic equation $P(x,Y)=0$, and let $X_{\rm bad}$ be the
finite set of inputs where $V_x\ne\{P(x,\cdot)=0\}$ or the coefficients are
not regular.  Suppose that $P(x,Y+c)$ satisfies~\textup{(b)} of
Proposition~\textup{\ref{prop:curvegrowth}} for every constant $c\in\Ci^n$.
Then $V$ has infinitely many graph points.  If moreover $P$ satisfies
\textup{(c)} at a pole of order $e$, then along a sequence $R_N\to\infty$ there
are $\gg R_N$ distinct graph points with $\|x\|\le R_N$.
\end{lemma}

\begin{proof}
Let $g(h)=P(x(h),e(x(h)))$ on the exterior annulus at the pole, which we
take free of poles of the coefficients.  On every closed annulus
$r_1\le|h|\le r_2$ in it, $g$ is a convergent Laurent series, and its
$\log$-Gauss norm is a convex piecewise linear function of $\log|h|$, whose
right and left slopes at $\log r$ are the largest and the smallest index of
a term of maximal norm on $|h|=r$; the number of zeros of $g$, with
multiplicity, in the annulus equals the right slope at $\log r_2$ minus the
left slope at $\log r_1$ \cite[(1.9), p.~49, and Proposition~4,
p.~55]{Laz62}.  (In Lazard's additive notation, with $v=-\log|\cdot|$, the
annulus is $m\le v(h)\le m'$ with $m=-\log r_2$ and $m'=-\log r_1$, and
Proposition~4 writes $g=Pg^*$ with $g^*$ a unit of the ring of Laurent
series convergent on the annulus and $P$ a polynomial of degree
$N(g,m)-n(g,m')$, unique up to a constant factor; for a polynomial, $N(\cdot,m)-n(\cdot,m')$ is the number of its roots in the annulus, with multiplicity; it is additive under products and vanishes on units by Proposition~4(1); so all $\deg P=N(g,m)-n(g,m')$ roots of $P$ lie in the annulus, and, as $g^*$ has no zeros there, they are the zeros of $g$ in the annulus, with multiplicity.)
By the growth bound, $\log\|g\|_{|h|=H}\le C_1H^e+O(\log H)$.  Under~(c) there
are $H_N$ with $\log\|g\|_{|h|=H_N}\ge c_1H_N^e$; choosing $\beta\in(0,1)$ with
$C_1\beta^e<c_1/2$ and comparing radii $\beta H_N$ and $H_N$ shows that the
slope at $H_N$ is $\gg H_N^e$, so there are $\gg H_N^e$ zeros with multiplicity
with $|h|\le H_N$, whose inputs have norm $O(H_N^e)$.  Under~(b) alone the
slopes are unbounded and there are infinitely many zeros.

The multiplicities are bounded.  On a smooth chart with a local parameter,
the Taylor coefficients of $P(x',y+e(x'-x))$ at $x'=x$ are polynomials in
$y$ and regular functions of $x$, because the coefficient of $t^M$ in
$e(\sum_m\delta_mt^m)$ is the finite sum $\sum_{q^j\mid M}\delta_{M/q^j}^{q^j}/D_j$.
They do not all vanish at any $(x,y)$: otherwise $P(x',e(x')+c)$ with
$c=y-e(x)$ would vanish near $x$, hence identically, contrary to the
hypothesis.  The closed sets where the first $j$ coefficients vanish
decrease, and by noetherianity they are empty for some $j$, on each of
finitely many charts.  So the order of every zero of $g$ is bounded, and the
zeros give $\gg H_N^e$, respectively infinitely many, distinct points of the
smooth model, hence, outside finitely many points, distinct inputs; away
from $X_{\rm bad}$ each gives a graph point of $V$.
\end{proof}

\subsection{Input curves}
\begin{theorem}\label{thm:B}
Let $n\ge2$, let $X\subseteq\Ga^n$ be an irreducible curve over $\Ci$ with
$a\cdot x$ nonconstant on $X$ for every nonzero $a\in A^n$, and let
$V\subseteq X\times\Ga^n$ be irreducible of dimension $n$ and dominant over
$X$, with generic equation $P(x,Y)=0$, $P\in\Ci(X)[Y]$, whose highest
$Y$-form satisfies~\eqref{eq:J} over $\overline{\Ci(X)}$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $V$ has infinitely many graph points; along a sequence $R\to\infty$
  there are at least $cR$ distinct graph points with $\|x\|\le R$, where
  $\|\cdot\|$ is the maximum norm.
\item Assume Hypothesis~\ref{hyp:SP}.  For every finitely generated field
  $F_0$ over which $X$ and $V$ are defined, the number of graph points with
  $\|x\|\le R$ that are not generic in $V$ over $F_0$ is
  $O\bigl(R^{3/4}(2+\log R)^B\bigr)$ for $R\ge2$, for some $B$.
\item Under Hypothesis~\ref{hyp:SP}, $V$ has a graph point generic over
  $F_0$.
\end{enumerate}
\end{theorem}

\begin{proof}
The translates $P(x,Y+c)$ have the same highest form, so
Proposition~\ref{prop:curvegrowth}(c) applies to each of them, and
Lemma~\ref{lem:zeros} gives~(1) along $R_N\asymp H_N^e$.  For (2) we check
\ref{S1}--\ref{S2} with $d=1$ and $s=1$ (we may take the generic equation
$P$ over $F_0(X)$: another generic equation differs from it by a factor in
$\Ci(X)^\times$, which does not affect~\eqref{eq:J}).  A line with direction $v\in k^n$
inside $X$ would make $a\cdot x$ constant on $X$ for a nonzero $a\perp v$,
which exists as $n\ge2$.  Let $X_{\rm bad}$ be the set of inputs where $X$ is
singular, a coefficient of $P$ has a pole, the $Y$-degree or the
condition~\eqref{eq:J} for the highest form $G_x$ fails, or
$V_x\ne\{P(x,\cdot)=0\}$; it is constructible and misses the generic point,
hence finite.  For an $\Fq$-rational $L$ of dimension at least $1$, $L$
contains nonzero $\Fq$-points, where $G_x\ne0$ by~\eqref{eq:J-rational}; so
$\dim(Z_x\cap L)\le\dim L-1$.  Proposition~\ref{prop:fewbad} gives~(2), and
(3) follows from (1) and (2) along the sequence of~(1).
\end{proof}

For $n=1$ condition~\eqref{eq:J} is vacuous, and conclusions~(2) and~(3)
fail.  Let $X=\Ga$, which is free, and $V=\Ga\times\{0\}$, irreducible of
dimension $1$ and dominant over $X$, with generic equation $Y=0$, whose
highest form $Y$ has no nonzero zero.  By~\ref{C1} its graph points are the
$(\pit a,0)$, $a\in A$, and there are $\gg R$ of them with $|x|\le R$.  All
are rational over the finitely generated field $F_0=k(\pit)$, over which
$V$ is defined, so none is generic in $V$ over $F_0$.  In the proof it is
\ref{S1} that fails: $X$ is itself a line with direction $1\in k$.

\subsection{Higher-dimensional input}
\begin{lemma}\label{lem:koszul}
Let $f_1,\dots,f_n$ lie in the unit ball of $\Ci\langle Z_1,\dots,Z_n
\rangle$, with reductions homogeneous of degrees $a_1,\dots,a_n$ whose only
common zero over $\Fbar$ is $0$.  Then $\Ci\langle Z\rangle/(f_1,\dots,f_n)$
has dimension $\prod_ia_i$ over $\Ci$.
\end{lemma}

\begin{proof}
The reductions $\bar f_i$ form a homogeneous regular sequence in
$\Fbar[Z]$, and the quotient has Hilbert series
$\prod_i(1-T^{a_i})/(1-T)^n$, hence dimension $\prod a_i$; choose a graded
complement $\mathcal B$ with a monomial basis.  Regard the $\bar f_i$ as
polynomials over $\Fbar\subseteq\Ci$.  Their Koszul complex is exact in
positive degrees, and in each homogeneous degree, with the standard shifted
grading, it has a contraction onto $H_0$ defined over $\Fbar$, of norm at
most $1$ in the monomial Gauss bases; the direct sum extends to the
completed complex over $\Ci\langle Z\rangle$.  Write $d_1,d_2$ for its first
differentials, $h_0,h_1$ for the contraction, $i,p$ for the inclusion of and
projection to $\mathcal B$, so that $d_1h_0+ip=1$, $h_0d_1+d_2h_1=1$ and
$h_0i=0$.  The Koszul maps $d'_1,d'_2$ of the $f_i$ differ from $d_1,d_2$ by
operators of norm at most some $\eta<1$.  Then $d'_1h_0+ip$ is invertible, so
$i(\mathcal B)$ generates the quotient.  If $i(b)=d'_1v$, put
$v'=v-d'_2h_1v$; then $d'_1v'=d'_1v$ and $v'=h_0(d_1-d'_1)v+(d_2-d'_2)h_1v$, so
$\|v'\|\le\eta\|v\|$; iterating, $i(b)=0$.
\end{proof}

\begin{theorem}\label{thm:C}
Let $1\le d<n$ and $m=n-d$, and let $V\subseteq\Ga^n\times\Ga^n$ be cut out by
\[
  H_1(x)=\dots=H_m(x)=0,\qquad P_i(x,Y)=G_i(Y)+P_i^{<}(x,Y)=0\quad(1\le i\le d),
\]
where $X=\{H=0\}$ is irreducible of dimension $d$, satisfies~\ref{S1} and
$V$ is irreducible of dimension $n$ and dominant over $X$; $G_i$ is
homogeneous of degree $e_i>0$ and $P_i^{<}$ has smaller $Y$-degree; the
$G_i$ satisfy~\eqref{eq:J}; with $Z=\{G_1=\dots=G_d=0\}$,
$\dim(Z\cap L)\le\max(0,\dim L-d)$ for every $\Fq$-rational linear subspace
$L$; and for infinitely many $N$ the coefficientwise normalized reductions
of the top homogeneous parts $\bar H^{\mathrm{top}}_j(z)$ and of
$\bar G_i(z_1^{q^N},\dots,z_n^{q^N})$ have no common nonzero zero over
$\Fbar$.  Assume Hypothesis~\ref{hyp:SP}.  Then for every finitely generated
field $F_0$ of definition, $V$ has a graph point generic over $F_0$.  More
precisely, along a sequence of radii $R\to\infty$ there are $\gg R^d$
distinct graph points with $\|x\|\le R$, and the number of those not generic
over $F_0$ is $O(R^{d-1/4}(2+\log R)^B)$ for $R\ge2$.
\end{theorem}

\begin{proof}
\emph{The shell.}  Fix a rational $s$ with $\frac1{q-1}<s<\frac q{q-1}$, and
$r_N\in\Ci$ with $|r_N|=R_N=q^{N+s}$; put $Q=q^N$.  On the closed unit
polydisc the terms of $e(r_Nz)$ have $\log_q$-norms $q^j(N+s-j)$, uniquely
maximal at $j=N$ with value $sQ$; with $b_N=r_N^Q/D_N$ the reduction of
$b_N^{-1}e(r_Nz_i)$ is $z_i^Q$.  Divide $H_j(r_Nz)$ by $r_N^{\deg H_j}$ and a
largest top coefficient, and $P_i(r_Nz,e(r_Nz))$ by $b_N^{e_i}$ and a largest
coefficient of $G_i$: the terms of lower $Y$-degree are negligible, since
their input coefficients grow polynomially in $R_N$ while $|b_N|=q^{sQ}$.
The reductions are $\bar H^{\mathrm{top}}_j(z)$ and $\bar G_i(z^Q)$, so for
the $N$ of the hypothesis Lemma~\ref{lem:koszul} gives an intersection of
length $\prod_j\deg H_j\prod_ie_i\,Q^d$ in the polydisc $\|x\|\le R_N$.  The
same holds for every fixed translate $y\mapsto y+b$ of the graph, for all
large $N$ of the sequence.

\emph{Bounded local length.}  Hence the system $H_j(x+T)$, $P_i(x+T,
y+e(T))$ has finite local length at every $(x,y)\in V$, taking $b=y-e(x)$.
Length at most $M$ is equivalent to the quotient truncated by $(T)^{M+1}$
having dimension at most $M$, an open condition in $(x,y)$, since the
truncated equations have coefficients regular in $(x,y)$; by
quasi-compactness the length is bounded on $V$.  So the shell intersections
consist of $\gg Q^d\asymp R_N^d$ distinct graph points.

\emph{Genericity.}  Hypotheses~\ref{S1}--\ref{S2} hold with $X_{\rm bad}=
\varnothing$, because the highest forms $G_i$ do not depend on $x$.
Proposition~\ref{prop:fewbad} bounds the non-generic points, and comparison
with $\gg R_N^d$ proves the theorem.
\end{proof}

\subsection{Genericity over the algebraic numbers}
\begin{lemma}\label{lem:shortrow}
For $n$ and $D$ there is $B'$ such that if $\mathfrak M\subseteq A^n$ is a
saturated submodule of rank $r<n$ and a nonzero polynomial of degree at
most $D$ vanishes on $H_{\mathfrak M}=\{y:C_a(y)=0\ \forall a\in\mathfrak M\}$,
then $\mathfrak M$ contains a nonzero row of degree at most $B'$.
\end{lemma}

\begin{proof}
After a unimodular change of coordinates $\mathfrak M=A^r\times0$, so
$H_{\mathfrak M}$ is connected of dimension $n-r$, and a character of the
torsion closure $(\ki/A)^n$ of~\ref{C1}, indexed by $c\in A^n$, is trivial on
the torsion closure of $H_{\mathfrak M}$ exactly when $c\in\mathfrak M$.
Suppose modules $\mathfrak M_\nu$ violate the lemma with shortest rows of
degree tending to infinity.  The Haar measures on the torsion closures of
the $H_{\mathfrak M_\nu}$ then have Fourier coefficients tending to those of
Haar measure on $(\ki/A)^n$, so they converge weakly to it.  As in the proof
of Lemma~\ref{lem:torsorbit}, finitely many points of the Zariski dense
support with nonzero evaluation determinant for polynomials of degree at
most $D$, and their neighbourhoods, meet every late $H_{\mathfrak M_\nu}$;
so no nonzero polynomial of degree at most $D$ vanishes on it, a
contradiction.
\end{proof}

\begin{theorem}\label{thm:D}
Let $V\subseteq\Ga^n\times\Ga^n$ be an irreducible free variety of critical
dimension defined over $\kbar$ whose projection to the inputs has closure a
curve.  Assume Hypothesis~\ref{hyp:SP}.  Then $V$ has a graph point generic
in $V$ over $\kbar$.
\end{theorem}

\begin{proof}
Let $X$ be the input curve; $V\subseteq X\times\Ga^n$ is a hypersurface over
$X$ with generic equation $P(x,Y)=0$, $P\notin\Ci(X)$, and the coordinates
of $X$ are $k$-independent modulo constants by freeness.  By
Proposition~\ref{prop:curvegrowth}(a), $P(x,Y+c)\ne0$ after substituting
$e(f)$ for every constant $c$, and by~(b) each such translate has the growth
of~(b); Lemma~\ref{lem:zeros} gives infinitely many graph points.  It
suffices to show that the non-generic ones have inputs in a finite set.

The number $\pit$ is transcendental over $k$ \cite{Wad41} (this is also the
case $z_1=\pit$ of Hypothesis~\ref{hyp:SP}), and $\delta(\pit)=0$; so, by
Hypothesis~\ref{hyp:SP} applied to $(\pit,x_1,\dots,x_n)$, for every graph
point
\begin{equation}\label{eq:hullD}
  \trdeg_{\kbar(\pit)}\kbar(\pit)(x,e(x))\ge\dim_k\bigl((k\pit+\textstyle
  \sum kx_i)/k\pit\bigr).
\end{equation}
If the right side is $n$ the point is generic.  Otherwise let $r\ge1$ be the
rank of the module of relations $a\cdot x\in k\pit$.  One nonconstant linear
observation has finite fibres on $X$, so $x$ is algebraic over $\kbar(\pit)$.

Suppose some relation has value $a\cdot x=c\pit$ with $c\ne0$.  Then
$\pit\in\kbar(x)$ and $x$ is generic on $X$ over $\kbar$.  A second
independent relation would give, after eliminating $\pit$, a nonzero
$k$-linear relation vanishing at the generic point $x$, hence on $X$,
contrary to freeness; so $r=1$, and we may take $a$ primitive.  Then
$C_a(e(x))=e(c\pit)=\zeta$ is torsion, and $e(x)$ lies on the coset
$W=\{C_a(y)=\zeta\}$, irreducible of dimension $n-1$ and defined over $\kbar$.
By~\eqref{eq:hullD}, $e(x)$ is generic in $W$ over $\kbar(x)$, so $W\subseteq
V_x$; since $x$ is generic on $X$, $X\times W\subseteq V$, and equality holds
by dimension.  Then $C_a(y)$ is constant on $V$, contrary to freeness.

So every relation has value $0$.  Then $x$ lies in the finite set
$X\cap\{a\cdot x=0\}$ and is algebraic over $\kbar$, and the relation module
$\mathfrak M=\{a:a\cdot x=0\}$ is saturated of rank $r$.  The output lies in
$H_{\mathfrak M}$ and, by~\eqref{eq:hullD}, is generic in it over
$\kbar(\pit)$; so for $x$ outside the finitely many inputs where
$P(x,\cdot)$ degenerates, the nonzero polynomial $P(x,\cdot)$ vanishes on
$H_{\mathfrak M}$.  If $r=n$ then $x=0$.  Otherwise Lemma~\ref{lem:shortrow}
gives a nonzero $a\in\mathfrak M$ of degree at most $B'$, and $a\cdot x=0$.
There are finitely many such rows, each with finitely many zeros on $X$.
\end{proof}

The proof uses that the strong span here is the one-dimensional span of
$\pit$; it gives genericity over $\kbar$ only.

\section{The dense form of existential closedness}
\label{sec:dense}

\begin{definition}\label{def:datum}
Let $K_0$ be a field with $k\subseteq K_0\subseteq\Ci$, finitely generated
over $k$, and let $x,y\in\Ci^n$, $n\ge0$.
\begin{enumerate}[label=(\roman*)]
\item $(x,y)$ is \emph{generic} over $K_0$ if $\trdeg_{K_0}K_0(x,y)=n$.
\item $(x,y)$ is \emph{free} over $K_0$ if for every nonzero $a\in A^n$
  neither $a\cdot x$ nor $C_a(y)$ is algebraic over $K_0$.
\item $(x,y)$ is \emph{rotund} over $K_0$ if $\rk_kM\le\trdeg_{K_0}
  K_0(Mx,C_My)$ for every $n\times n$ matrix $M$ over $A$.
\item $(z,w)\in\Ci^n\times\Ci^n$ lies on the \emph{locus} of $(x,y)$ over
  $K_0$ if every polynomial over $K_0$ vanishing at $(x,y)$ vanishes at
  $(z,w)$.
\end{enumerate}
We say that $(\Ci,e)$ satisfies \emph{existential closedness} if for every
such $K_0$ and $n$ and every generic, free and rotund datum $(x,y)$ over
$K_0$ there is $z\in\Ci^n$ with $(z,e(z))$ on the locus of $(x,y)$ over
$K_0$; and the \emph{dense form} if moreover, for every polynomial $f$ over
$K_0$ in $2n$ variables with $f(x,y)\ne0$, such a $z$ can be chosen with
$f(z,e(z))\ne0$.
\end{definition}

\begin{theorem}\label{thm:dense}
If $(\Ci,e)$ satisfies existential closedness, then it satisfies the dense
form.
\end{theorem}

\begin{proof}
Fix $K_0$, $n$, a generic free rotund datum $(x,y)$ and $f$ with
$g=f(x,y)\ne0$.  Let $L_0=K_0(x,y)$ and let $L$ be the algebraic closure of
$K_0$ in $\Ci$, a $k$-subspace.  The proof uses no property of $e$ other
than the hypothesis.

\emph{Case A: $g$ is algebraic over $K_0$.}  Existential closedness gives
$z$ with $(z,e(z))$ on the locus.  Let $\mu$ be the minimal polynomial of
$g$ over $K_0$; its constant term is nonzero since $g\ne0$.  The polynomial
$\mu(f)$ vanishes at $(x,y)$, hence at $(z,e(z))$, so $\mu(f(z,e(z)))=0$,
and $f(z,e(z))\ne0$.

\emph{Case B: $g$ is transcendental over $K_0$.}  Let $W=\sum_ikx_i$.  There
is $N$ with $1\le N\le n+1$ and $g^{-N}\notin L+W$: otherwise the images of
$g^{-1},\dots,g^{-(n+1)}$ in the $k$-space $(L+W)/L$, of dimension at most
$n$, would satisfy a nontrivial relation $\sum_Nc_Ng^{-N}=\ell\in L$, and
multiplying by $g^{n+1}$ would make $g$ algebraic over $L$, hence over
$K_0$.  Since $K_0$ is finitely generated over the countable field $k$,
$L_0$ is countable, while $\Ci$ is uncountable; choose $w\in\Ci$
transcendental over $L_0$.  Put $u=g^{-N}$, $x'=(x,u)$, $y'=(y,w)$.

\emph{Genericity.}  $K_0(x',y')=L_0(w)$, so $\trdeg_{K_0}=n+1$.

\emph{Freeness.}  Let $0\ne a'=(a,b)\in A^{n+1}$.  If $b=0$, freeness of
$(x,y)$ applies.  If $b\ne0$, then $C_{a'}(y')=C_a(y)+C_b(w)$ is a
nonconstant polynomial in $w$ over $L_0$, so it is transcendental over
$L_0\supseteq K_0$; and if $a\cdot x+bu$ were algebraic over $K_0$, it would
lie in $L$, giving $u\in L+W$, which is false.

\emph{Rotundity.}  Let $M'=[M\mid c]$ be an $(n+1)\times(n+1)$ matrix over
$A$ with last column $c$, of rank $r$ over $k$; write $\sigma_i=M_i\cdot x$
and $\tau_i=C_{M_i}(y)$ for the rows $M_i$ of $M$, so that the $i$-th
observations of $(x',y')$ are $s_i=\sigma_i+c_iu$ and $t_i=\tau_i+C_{c_i}(w)$,
and let $E=K_0(s,t)$.  If $c=0$, the $n+1$ rows of $M$ in $k^n$ are
dependent; deleting a row $i_0$ in the span of the others leaves an $n\times
n$ matrix $N_0$ of rank $r$ whose observations are among the $s_i,t_i$, and
rotundity of $(x,y)$ gives $r\le\trdeg_{K_0}E$.  If $c\ne0$, choose $i_0$ with
$c_{i_0}\ne0$ and let $N$ be the $n\times n$ matrix with rows
$c_{i_0}M_i-c_iM_{i_0}$, $i\ne i_0$.  Its observations are
$c_{i_0}s_i-c_is_{i_0}$ and $C_{c_{i_0}}(t_i)-C_{c_i}(t_{i_0})$, because the
terms in $u$ and in $w$ cancel ($C_{c_{i_0}c_i}=C_{c_ic_{i_0}}$); they lie in
$E\cap L_0$.  Each row $(M_i,c_i)$, $i\ne i_0$, is a $k$-combination of
$(c_{i_0}M_i-c_iM_{i_0},0)$ and $(M_{i_0},c_{i_0})$, so $r\le\rk_kN+1$.
Rotundity of $(x,y)$ gives $\rk_kN\le\trdeg_{K_0}F''$ for the field $F''$
generated by the observations of $N$.  The element $t_{i_0}=\tau_{i_0}+
C_{c_{i_0}}(w)\in E$ is transcendental over $L_0\supseteq F''$, so
$\trdeg_{K_0}E\ge\trdeg_{K_0}F''+1\ge r$.

\emph{Conclusion.}  Existential closedness gives $z'\in\Ci^{n+1}$ with
$(z',e(z'))$ on the locus of $(x',y')$ over $K_0$.  Let $z$ be its first $n$
coordinates.  Polynomials in $(x,y)$ alone show that $(z,e(z))$ is on the
locus of $(x,y)$, and $X_{n+1}f^N-1$ vanishes at $(x',y')$, so
$z'_{n+1}f(z,e(z))^N=1$ and $f(z,e(z))\ne0$.
\end{proof}

\appendix
\section{Intersection calculus for locally finite cycles}
\label{app:lf}
Allermann and Rau \cite{AR10} define the intersection of a tropical cycle
with the divisor of a piecewise linear function; their cycles are finite
complexes \cite[Def.~5.1]{AR10}, while the complex $H$ and the functions
$f_i$ of Section~\ref{sec:trop} have infinitely many cells.  Their
constructions and proofs are pointwise (\cite[Constr.~6.4 and the proof of
Prop.~6.7]{AR10}), and we record what we use for locally finite complexes.

Fix $\mathbb R^{\mathsf N}$ with the lattice $\mathbb Z^{\mathsf N}$; in this
appendix the letter $k$ denotes a dimension.  A
\emph{rational polyhedron} is a finite intersection of half-spaces
$\{\langle a,z\rangle\le\beta\}$ with $a\in\mathbb Z^{\mathsf N}$ and
$\beta\in\mathbb R$ \cite[5.13]{AR10}.  A \emph{locally finite $k$-cycle}
$C$ is a collection of rational polyhedra (\emph{cells}), closed under faces,
any two meeting in a common face, every bounded set meeting only finitely
many, each contained in a $k$-dimensional one, with integer weights
$\omega(\sigma)$ on the $k$-cells, \emph{balanced}: for every
$(k-1)$-cell $\tau$, $\sum_{\sigma>\tau}\omega(\sigma)v_{\sigma/\tau}$ lies in
the tangent space $T\tau$, where $v_{\sigma/\tau}\in\mathbb Z^{\mathsf N}\cap
T\sigma$ represents the primitive generator of $(\mathbb Z^{\mathsf N}\cap
T\sigma)/(\mathbb Z^{\mathsf N}\cap T\tau)$ pointing into $\sigma$.  Cycles
with a common refinement carrying the same weights are identified, and cells
of weight $0$ are dropped.  The \emph{support} $|C|$ is the union of the
$k$-cells of nonzero weight, and $C$ is \emph{positive} if all those weights
are positive.  A finite cycle is a tropical cycle in
$\mathbb R^{\mathsf N}$ in the sense of \cite[\S\S5, 9]{AR10}; $[\mathbb
R^{\mathsf N}]$ is $\mathbb R^{\mathsf N}$ with weight $1$.  If $y\in
\operatorname{relint}\sigma$ for a $k$-cell $\sigma$, every cell containing
$y$ contains $\sigma$ (it meets $\sigma$ in a face of $\sigma$ through a
relative interior point) and so equals $\sigma$; hence $|C|\cap B(y,r)=
\sigma\cap B(y,r)$ for small $r>0$.

A \emph{rational function} on $C$ is a continuous function that, on each
cell of some locally finite refinement, is the restriction of an integral
affine function $\langle\alpha,z\rangle+\beta$ ($\alpha\in\mathbb
Z^{\mathsf N}$, $\beta\in\mathbb R$).  A function $\varphi$ on $\mathbb
R^{\mathsf N}$ is a \emph{convex rational function} if it is the supremum of
a family of integral affine functions such that every point has a
neighbourhood on which $\varphi$ is the maximum of finitely many members of
the family.  For such $\varphi$ and $x\in\mathbb R^{\mathsf N}$ let
$A_x(\varphi)\subset\mathbb Z^{\mathsf N}$ be the finite set of slopes of
the members attaining $\varphi(x)$, and $L_{x,\varphi}(z)=\max_{\alpha\in
A_x(\varphi)}\langle\alpha,z\rangle$; then $\varphi(x+z)=\varphi(x)+
L_{x,\varphi}(z)$ for small $z$, since the other members near $x$ are
strictly smaller at $x$.  The set $N(\varphi)$ of points with
$|A_x(\varphi)|\ge2$ is closed, and off $N(\varphi)$ the function $\varphi$
is locally affine.  The functions $f_i(z)=f(u_i,v_i)$ of Section~\ref{subsec:skeleton}, tropical
polynomials, and $\max(\ell,\beta)$ for integral linear $\ell$ are convex
rational functions; $N(f_i)$ is the preimage of $|H_1|$ in the $i$-th
factor, by Proposition~\ref{prop:skeleton}(b).

For $\varphi$ affine on the cells of $C$ (after refinement) the cycle
$\varphi\cdot C=\divv(\varphi)\cdot C$ is the $(k-1)$-skeleton with weights
\begin{equation}\label{eq:ARweight}
  \omega_{\varphi\cdot C}(\tau)=\sum_{\sigma>\tau}\omega(\sigma)\,
  \varphi_\sigma(v_{\sigma/\tau})-\varphi_\tau\Bigl(\sum_{\sigma>\tau}
  \omega(\sigma)v_{\sigma/\tau}\Bigr)
\end{equation}
\cite[Def.~3.4 and Constr.~6.4]{AR10}, where $\varphi_\sigma$ is the linear
part of $\varphi$ on $\sigma$; we write $\varphi_1\cdots\varphi_r\cdot C=
\varphi_1\cdot(\varphi_2\cdots\varphi_r\cdot C)$.  For $x\in\mathbb
R^{\mathsf N}$, the \emph{star} $\operatorname{Star}_x(C)$ is the finite
fan of the cones $\mathbb R_{\ge0}(\sigma-x)$, $x\in\sigma$, with the
weights of $C$, and $\varphi_x(w)=\lim_{t\downarrow0}(\varphi(x+tw)-
\varphi(x))/t$ is the local linearization, a rational function on it in the
sense of \cite[Def.~3.1]{AR10}.

\begin{lemma}\label{lem:lf-calculus}
Let $C$ be a locally finite $k$-cycle and $\varphi,\psi$ rational functions
on it.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\varphi\cdot C$ is well defined and locally finite, and
  $\operatorname{Star}_x(\varphi\cdot C)=\varphi_x\cdot\operatorname{Star}_x
  (C)$ for every $x$.  In particular, on an open set $U$, $\varphi\cdot C$
  depends only on $C$ and $\varphi$ on $U$.
\item $\varphi\cdot C$ is balanced.
\item $(\varphi+\psi)\cdot C=\varphi\cdot C+\psi\cdot C$, $\varphi\cdot
  (C+C')=\varphi\cdot C+\varphi\cdot C'$, and $\varphi\cdot C=0$ if
  $\varphi$ is the restriction of an affine function.
\item $\varphi\cdot(\psi\cdot C)=\psi\cdot(\varphi\cdot C)$.
\item For $\lambda>0$, $b\in\mathbb R^{\mathsf N}$ and $A(z)=\lambda z+b$,
  $A(\varphi\cdot C)=(\lambda\,\varphi\circ A^{-1})\cdot A(C)$.
\item Let $C$ be positive and $\varphi$ a convex rational function (its restriction to $|C|$ is a rational function on $C$).  Then
  $\varphi\cdot C$ is positive.  For a $(k-1)$-cell $\tau$ of a refinement
  on which $\varphi$ is affine and $y\in\operatorname{relint}\tau$, the weight
  $\omega_{\varphi\cdot C}(\tau)$ is positive if and only if, for every
  $r>0$, $\varphi$ restricted to $|C|\cap B(y,r)$ is not the restriction of
  an affine function.  Consequently $|\varphi\cdot C|\subseteq|C|\cap
  N(\varphi)$; and if $\sigma$ is a $k$-cell, $y\in
  \operatorname{relint}\sigma$, and $\varphi$ is not affine on $\sigma\cap
  B(y,r)$ for $r$ small enough that $|C|\cap B(y,r)=\sigma\cap B(y,r)$, then
  $\varphi\cdot C\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Near a bounded set only finitely many cells occur, so the sums
in~\eqref{eq:ARweight} are finite and the refinements can be taken locally
finite.  For a $(k-1)$-cell $\tau\ni x$, the cones $\mathbb
R_{\ge0}(\sigma-x)\supseteq\mathbb R_{\ge0}(\tau-x)$ of
$\operatorname{Star}_x(C)$ have the weights $\omega(\sigma)$, the spans
$T\sigma\supseteq T\tau$, hence the normal vectors $v_{\sigma/\tau}$, and
$\varphi_x$ has the linear parts $\varphi_\sigma,\varphi_\tau$ on them.  So
\eqref{eq:ARweight} at $\tau$ is the weight of $\varphi_x\cdot
\operatorname{Star}_x(C)$ at $\mathbb R_{\ge0}(\tau-x)$ \cite[Def.~3.4]{AR10},
and independence of the choices is \cite[Rem.~3.5]{AR10} for the stars.
(b) Let $\rho$ be a $(k-2)$-cell and $x\in\operatorname{relint}\rho$.  The
balancing condition of $\varphi\cdot C$ at $\rho$ is, cell for cell, the
balancing condition of the fan $\operatorname{Star}_x(\varphi\cdot C)$ at
its cone $T\rho$, and this fan is $\varphi_x\cdot\operatorname{Star}_x(C)$
by~(a), which is balanced by \cite[Prop.~3.7(a)]{AR10}.  (c) The right side
of~\eqref{eq:ARweight} is additive in $\varphi$ and in the weights, and
vanishes when all $\varphi_\sigma,\varphi_\tau$ are restrictions of one
linear form $\lambda$, being then $\lambda(\sum\omega v)-\lambda(\sum\omega
v)$ \cite[Rem.~3.6]{AR10}; this holds also when $\lambda$ is not integral.
(d) At a $(k-2)$-cell $\rho$ and $x\in\operatorname{relint}\rho$, both sides
have, by~(a) applied twice, the weights at $T\rho$ of $\varphi_x\cdot
(\psi_x\cdot\operatorname{Star}_x C)$ and $\psi_x\cdot(\varphi_x\cdot
\operatorname{Star}_x C)$, which agree by \cite[Prop.~3.7(b)]{AR10}; this is
the argument of \cite[Prop.~6.7]{AR10}.  (e) $A$ maps rational polyhedra to
rational polyhedra with the same tangent spaces and lattices, and
$\lambda\varphi\circ A^{-1}$ has linear part $\varphi_\sigma$ on
$A(\sigma)$, so~\eqref{eq:ARweight} is unchanged.

(f) Let $y\in\operatorname{relint}\tau$ and let $l(z)=\langle\alpha,z\rangle+
\beta$ be a member of the family attaining $\varphi(y)$; then $\varphi\ge l$
everywhere.  The function $\varphi-l$ is affine and nonnegative on $\tau$
and vanishes at the relative interior point $y$, so it vanishes on $\tau$.
By~(c) we may replace $\varphi$ by $\varphi-l$ in~\eqref{eq:ARweight}; then
the second term vanishes and, choosing each $v_{\sigma/\tau}$ so that
$y+tv_{\sigma/\tau}\in\sigma$ for small $t>0$ (the value does not depend on
the representative, as $(\varphi-l)_\sigma$ vanishes on $T\tau$),
\[
  \omega_{\varphi\cdot C}(\tau)=\sum_{\sigma>\tau}\omega(\sigma)\,
  (\varphi-l)_\sigma(v_{\sigma/\tau}),\qquad (\varphi-l)_\sigma
  (v_{\sigma/\tau})=\lim_{t\downarrow0}\tfrac1t(\varphi-l)(y+t
  v_{\sigma/\tau})\ge0 .
\]
So the weight is $\ge0$, and it is $0$ if and only if $\varphi=l$ on every
$\sigma>\tau$ of positive weight, that is, on $|C|\cap B(y,r)$ for small
$r$, since near $y$ the set $|C|$ is the union of these $\sigma$.  If
$\varphi$ agrees on $|C|\cap B(y,r)$ with any affine $l'$, subtracting $l'$
instead shows that the weight is $0$.  This proves the criterion.  If the
weight of $\tau$ is positive, some $\sigma>\tau$ has positive weight, so
$\tau\subseteq|C|$, and $\varphi$ is not locally affine at the points of
$\operatorname{relint}\tau$, which therefore lie in the closed set
$N(\varphi)$.
For the last assertion, $\varphi$ is convex and piecewise affine on the open piece
$\sigma\cap B(y,r)$ of the affine space $y+T\sigma$, with finitely many
pieces, and not affine there.  Join interior points of two pieces carrying
different affine functions by a segment avoiding the faces of codimension
at least $2$ of the pieces (move the end points slightly); the affine
function changes at some crossing point, which lies in the relative
interior of a $(k-1)$-face $\tau'$, and $\varphi$ is not affine on $|C|$
near it.  By the criterion $\omega_{\varphi\cdot C}(\tau')>0$.
\end{proof}

\begin{lemma}\label{lem:cut-degree}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $D$ be a finite $1$-cycle and $h$ a rational function on it,
  affine on its cells, refined so that every $1$-cell has a vertex, and put $\deg(h\cdot D)=\sum_v\omega_{h\cdot D}(v)$.
  Then $\deg(h\cdot D)=\sum_r\omega(r)h_r(u_r)$, the sum over the unbounded
  $1$-cells $r$, with $u_r$ the primitive vector of $r$ pointing to infinity.
  In particular $\deg(h\cdot D)=0$ if $h$ is bounded on $|D|$.
\item If $C$ is a finite positive $k$-cycle, $C\ne0$, $k\ge1$, there is
  $h=\max(\ell,\beta)$, with $\ell$ an integral linear form and
  $\beta\in\mathbb R$, such that $h\cdot C$ is positive and nonzero.  Hence
  there are such $h_1,\dots,h_k$ with $\deg(h_1\cdots h_k\cdot C)>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At a vertex $v$ the second term of~\eqref{eq:ARweight} vanishes, as
$Tv=0$, so $\omega_{h\cdot D}(v)=\sum_{e\ni v}\omega(e)h_e(u_{e/v})$ with
$u_{e/v}$ the primitive vector of $e$ at $v$.  In the sum over $v$, a bounded
edge contributes $\omega(e)(h_e(u)+h_e(-u))=0$, an unbounded one
$\omega(r)h_r(u_r)$; an affine function bounded on a ray is constant on it.
(b) Let $\sigma$ be a $k$-cell, $y\in\operatorname{relint}\sigma$, $\ell$
integral and nonconstant on $T\sigma$, and $\beta=\ell(y)$.  Then $h$ is
convex and not affine on $\sigma\cap B(y,r)$ for any $r>0$, so $h\cdot C$
is positive and nonzero by Lemma~\ref{lem:lf-calculus}(f).  Repeat $k$
times; a positive nonzero $0$-cycle has positive degree.
\end{proof}

\begin{lemma}\label{lem:translate}
Let $L_i(z)=\max_{\alpha\in A_i}\langle\alpha,z\rangle$ with $A_i\subset
\mathbb Z^{\mathsf N}$ finite and nonempty $(1\le i\le s)$, and for
$w=(w_1,\dots,w_s)\in(\mathbb R^{\mathsf N})^s$ put
\[
  Q(w)=\divv L_1(\cdot-w_1)\cdots\divv L_s(\cdot-w_s)\cdot[\mathbb
  R^{\mathsf N}] .
\]
Then $Q(w)\ne0$ if and only if $Q(0)\ne0$.
\end{lemma}

\begin{proof}
Both are finite positive cycles of dimension $k=\mathsf N-s$, by
Lemma~\ref{lem:lf-calculus}(f) (both are $0$ if $s>\mathsf N$).  The
argument below uses only that the $L_i$ are maxima of affine functions with
slopes in $A_i$, so by symmetry (replace $L_i$ by $L_i(\cdot-w_i)$ and $w$ by $-w$) it suffices to
show that $Q(w)\ne0$ implies $Q(0)\ne0$.  Choose $h_1,\dots,h_k$ for $Q(w)$
by Lemma~\ref{lem:cut-degree}(b).  The functions $b_j=L_j(\cdot-w_j)-L_j$
are rational and bounded, by $\max_{\alpha\in A_j}|\langle\alpha,w_j
\rangle|$.  By Lemma~\ref{lem:lf-calculus}(c),
\[
  Q(w)-Q(0)=\sum_{j=1}^s\divv L_1(\cdot-w_1)\cdots\divv L_{j-1}(\cdot-
  w_{j-1})\cdot\divv b_j\cdot\divv L_{j+1}\cdots\divv L_s\cdot[\mathbb
  R^{\mathsf N}],
\]
and by Lemma~\ref{lem:lf-calculus}(d) the product of $h_1\cdots h_k$ with
the $j$-th term is $\divv b_j\cdot E_j$ for a finite $1$-cycle $E_j$.  By
Lemma~\ref{lem:cut-degree}(a) each $\deg(\divv b_j\cdot E_j)$ vanishes, so
$\deg(h_1\cdots h_k\cdot Q(0))=\deg(h_1\cdots h_k\cdot Q(w))>0$, and
$Q(0)\ne0$.
\end{proof}

\begin{lemma}\label{lem:directsum}
In Lemma~\textup{\ref{lem:translate}} suppose moreover $|A_i|\ge2$ and that
the spaces $N_i=\spn(A_i-A_i)$ of linear forms are in direct sum.  Then
$Q(0)\ne0$, and $0\in|Q(0)|$.
\end{lemma}

\begin{proof}
Let $P_0=[\mathbb R^{\mathsf N}]$ and $P_m=\divv L_m\cdot P_{m-1}$; by
Lemma~\ref{lem:lf-calculus}(d), $P_s=Q(0)$.  Suppose $P_{m-1}\ne0$; it is
positive.  Let $U$ be the common kernel of $N_1+\dots+N_{m-1}$.  For $i<m$,
$u\in U$ and $\alpha_i\in A_i$ we have $L_i(z-u)=L_i(z)-\langle\alpha_i,u
\rangle$, so by Lemma~\ref{lem:lf-calculus}(c),(e) the cycle $P_{m-1}$, and
hence $|P_{m-1}|$, is invariant under translation by $U$.  Take a cell
$\sigma$ of $P_{m-1}$ of top dimension and $y\in\operatorname{relint}
\sigma$; then $y+U\subseteq|P_{m-1}|$.  The restrictions to $U$ of the
$\alpha\in A_m$ are pairwise distinct, since $\alpha-\alpha'$ vanishing on
$U$ lies in $(N_1+\dots+N_{m-1})\cap N_m=0$.  So $u\mapsto L_m(y+u)$ is a
maximum of at least two affine functions on $U$ with distinct slopes, and it
is not affine: an affine function equal to the maximum majorizes every
member, which forces every slope to equal its slope.  A piecewise affine
function that is locally affine on the connected space $U$ is affine, so
$L_m$ is not affine on $(y'+U)\cap B(y',r)$ for some $y'=y+u_0$ and every
$r>0$.  By invariance, $y'$ lies in the relative interior of the top cell
$\sigma+u_0$ of $P_{m-1}$, and $(y'+U)\cap B(y',r)\subseteq(\sigma+u_0)\cap
B(y',r)$ for small $r$; so Lemma~\ref{lem:lf-calculus}(f) gives $P_m\ne0$.
Finally $Q(0)$ is invariant under the homotheties $z\mapsto\lambda z$,
$\lambda>0$, by Lemma~\ref{lem:lf-calculus}(e), as the $L_i$ are
homogeneous; its nonempty closed support is a cone, which contains $0$.
\end{proof}

\begin{corollary}\label{cor:limit}
Let $\varphi_1,\dots,\varphi_s$ be convex rational functions on
$\mathbb R^{\mathsf N}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $x\in\bigcap_iN(\varphi_i)$ and the spaces $\spn(A_x(\varphi_i)-
  A_x(\varphi_i))$ are in direct sum, then $x\in|\divv\varphi_1\cdots\divv
  \varphi_s\cdot[\mathbb R^{\mathsf N}]|$.
\item Let $w^\nu=(w^\nu_1,\dots,w^\nu_s)\to0$ and $x_\nu\to x$ with
  $x_\nu\in|\divv\varphi_1(\cdot-w^\nu_1)\cdots\divv\varphi_s(\cdot-w^\nu_s)
  \cdot[\mathbb R^{\mathsf N}]|$.  Then $x\in|\divv\varphi_1\cdots\divv
  \varphi_s\cdot[\mathbb R^{\mathsf N}]|$.
\end{enumerate}
\end{corollary}

\begin{proof}
Let $L_i=L_{x,\varphi_i}$ and $r>0$ with $\varphi_i(x+z)=\varphi_i(x)+
L_i(z)$ for $|z|<r$.  By Lemma~\ref{lem:lf-calculus}(a),(c),(e), on
$B(x,r)$ the cycle $\divv\varphi_1\cdots\divv\varphi_s\cdot[\mathbb
R^{\mathsf N}]$ agrees with $x+Q(0)$, in the notation of
Lemma~\ref{lem:translate}.  (a) follows from Lemma~\ref{lem:directsum}.
(b) For large $\nu$, $|w^\nu_i|<r/2$ and $|x_\nu-x|<r/2$, and for $y\in
B(x,r/2)$ we have $\varphi_i(y-w^\nu_i)=\varphi_i(x)+L_i(y-x-w^\nu_i)$; so
on $B(x,r/2)$ the translated product agrees with $x+Q(w^\nu)$, and
$x_\nu-x\in|Q(w^\nu)|$.  Thus $Q(w^\nu)\ne0$, hence $Q(0)\ne0$ by
Lemma~\ref{lem:translate}, and $0\in|Q(0)|$, $Q(0)$ being a fan cycle.  So
$x$ lies in the support.
\end{proof}

\begin{remark}\label{rem:stable-compare}
For tropical polynomials $F_1,\dots,F_c$ on $\mathbb R^{\mathsf N}$ we call
$\divv F_1\cdots\divv F_c\cdot[\mathbb R^{\mathsf N}]$ the \emph{stable
intersection} of the tropical hypersurfaces $N(F_j)$.  Its support is the
set of limits of intersections of small generic translates.  (i) Let
$x_\nu\to x$ with $x_\nu\in\bigcap_j(N(F_j)+w^\nu_j)$ and $w^\nu\to0$, the
translates being generic in the sense that at every common point the
spaces $\spn(A-A)$ of active slopes are in direct sum (this excludes
countably many proper affine subspaces of translation vectors, as in the
proof of Theorem~\ref{thm:colourful}).  Then $x$ lies in the support, by
Corollary~\ref{cor:limit}(a) for the translates and
Corollary~\ref{cor:limit}(b).  (ii) Conversely, if $x$ lies in the support,
then $Q(0)\ne0$ for the local fan functions at $x$; for any $w$,
Lemma~\ref{lem:translate} gives a point $z\in|Q(w)|$, and $tz\in|Q(tw)|$
for $t>0$ by homogeneity and Lemma~\ref{lem:lf-calculus}(e); for small $t$
the point $x+tz$ lies in $\bigcap_j(N(F_j)+tw_j)$ by
Lemma~\ref{lem:lf-calculus}(f), and it tends to $x$.
\end{remark}

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.

\end{document}